\documentclass[11pt,letterpaper]{article}

\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage{microtype}
\usepackage[letterpaper,margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc}
\usepackage{xurl}
\usepackage{hyperref}

\definecolor{primary}{RGB}{24,58,108}
\definecolor{accent}{RGB}{44,104,158}
\definecolor{warmaccent}{RGB}{122,72,24}
\definecolor{calloutbg}{RGB}{241,245,251}
\definecolor{originbg}{RGB}{252,248,240}
\definecolor{noteboxbg}{RGB}{248,249,250}
\definecolor{bordergray}{RGB}{200,210,224}
\definecolor{layer1bg}{RGB}{236,243,252}
\definecolor{layer2bg}{RGB}{240,248,242}
\definecolor{layer3bg}{RGB}{252,245,236}

\hypersetup{
  colorlinks=true,
  linkcolor=primary,
  citecolor=primary,
  urlcolor=primary,
  pdftitle={Global Algebraic, Height, and CM Obstructions for Finite-Field Discrete Logarithms Beyond the Quadratic Degree Threshold},
  pdfauthor={Anonymous}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Gm}{\mathbb{G}_{\mathrm{m}}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\fa}{\mathfrak{a}}
\newcommand{\fb}{\mathfrak{b}}
\newcommand{\fd}{\mathfrak{d}}
\newcommand{\ff}{\mathfrak{f}}
\newcommand{\fl}{\mathfrak{l}}
\newcommand{\fm}{\mathfrak{M}}
\newcommand{\fq}{\mathfrak{q}}

\newcommand{\fA}{\mathfrak{A}}
\newcommand{\fB}{\mathfrak{B}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\red}{\operatorname{red}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\intuition}[2]{%
  \vspace{5pt}\noindent\colorbox{calloutbg}{%
    \parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
      \vspace{4pt}\textbf{\color{primary}#1.}\hspace{0.5em}#2\vspace{4pt}%
    }%
  }\vspace{5pt}%
}

\newcommand{\origin}[2]{%
  \vspace{5pt}\noindent\colorbox{originbg}{%
    \parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
      \vspace{4pt}\textbf{\color{warmaccent}#1.}\hspace{0.5em}#2\vspace{4pt}%
    }%
  }\vspace{5pt}%
}

\newcommand{\takeaway}[2]{%
  \vspace{5pt}\noindent\colorbox{noteboxbg}{%
    \parbox{\dimexpr\linewidth-2\fboxsep\relax}{%
      \vspace{4pt}\textbf{\color{accent}#1:}\hspace{0.5em}#2\vspace{4pt}%
    }%
  }\vspace{5pt}%
}

\title{\bfseries\Large Global Algebraic, Height, and CM Obstructions\\ for Finite-Field Discrete Logarithms\\ Beyond the $n \asymp (\ln p / \ln\ln p)^2$ Threshold}
\author{Anonymous}
\date{December 27, 2026}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
The companion work~\cite{UniformDlog2026} establishes a uniform unconditional Las Vegas algorithm solving discrete logarithms in $\F_{p^n}^\times$ (for every odd prime $p$ and degree $n \ge 1$) in expected bit-time
\[
  \exp\Bigl(O\bigl((\ln Q)^{1/3}(\ln\ln Q)^{2/3}\bigr)\Bigr), \qquad Q = p^n.
\]
Throughout the regime $1 \le n = o((\ln p/\ln\ln p)^2)$, this bound is $p^{o(1)}$, whereas right above the threshold $n \asymp (\ln p/\ln\ln p)^2$ the $L_Q[1/3]$ scale crosses $p$ and loses sub-power complexity in $p$. A natural question is whether this wall is merely an artifact of tree-structured descent or fixed-distribution number fields, or whether deeper global algebraic, Diophantine, and lattice barriers block $p^{o(1)}$ relation generation across broad families of number-field algorithms.

We prove a unified three-layer hierarchy of unconditional lower bounds and impossibility theorems that systematically remove algorithmic and sampling assumptions one by one:
\begin{enumerate}
  \item \textbf{Layer I (Global Post-Hoc Matrix Elimination, Full Specialization, and Fermat-Quotient Independence in Common-Root Number Fields).} Dropping descent trees, depth limits, monicity, and coefficient bounds, we prove that even if an algorithm inspects all coefficients and factorizations of up to $\exp(\kappa T)$ sampled degree-$d$ common-root fields $K_i = \Q(\beta_i)$ and chooses arbitrary rational functions, powers, rational scalars $r \in \Q^\times$, $S$-units, and $M$-th powers post hoc, all non-cyclotomic polynomials of degree $\le c_5\sqrt{n\ln(nL)/L}$ and $\ell_1$-norm $\le p^{C_4}$ remain multiplicatively free across $n = (\ln p)^{a_0+o(1)}$ ($2 < a_0 < 19$). Combining this with Siegel--Walfisz primes, Weil character sums, and Hermite interpolation removes even the cyclotomic and $X$ exceptions, leaving only formal identities in $\Q(X)^\times/\Q^\times$. Furthermore, a purely classical mod-$\ell^2$ Fermat-quotient lift---using \emph{no} zero-free strip or smoothness counting---proves that even after explicitly planting $v = \lfloor cz/\ln z\rfloor$ units $\beta - 2j$ into $K$, every post-hoc subset of $\le (1-\epsilon)(d-v)$ columns from a dictionary of size $\exp(c_\epsilon z)$ remains multiplicatively independent modulo $\Q^\times \mu(K)(K^\times)^N$.
  \item \textbf{Layer II (Sampling-Free Projective Contact, High-Dimensional Lehmer, and Pure Finite-Place CM Obstructions).} Dropping random field sampling entirely---allowing input-tailored arbitrary fields, rational maps, Frobenius shifts, and post-hoc element selection---we prove: (i) a projective-coordinate contact bound $n\ln p \le k E_2$ and $n\ln p \le k E_\infty + \frac{D}{2}\ln D$ ($k \le 9D/t$) via a self-contained linear Kneser lemma, limiting reachable primes above $e^Y$ from any non-exceptional matching box of joint height $H$ to $\frac{H}{Y}\exp O(H/L + H^2/x)$; (ii) a self-contained proof of a high-dimensional Lehmer lower bound $h(\alpha) \ge c_r/(\delta(\alpha)\ln^{C_r}(3d))$, showing that inside \emph{any} single degree-$d$ field $K$, all elements of individual height $B_K(z) = d\,h(z) < c_r d^{1-1/r}\ln^{-C_r}(3d)$ generate a group of torsion-free rank $t < r$ hitting at most $2tB/Y$ places above $e^Y$ (with a matching $B = O(n\ln Y)$ tightness construction showing the exponent $1$ on $d$ cannot be raised by prime counts alone); and (iii) pure finite-place ideal-mass bounds $W_K(z) = \sum_\fl |\ord_\fl z|\ln N\fl$ in arbitrary and abelian CM fields (allowing arbitrary unit multiples and archimedean imbalances), proving via an elementary Amoroso--Dvornicich argument ($c_0 = \ln(3/2)/4$) that in any abelian CM field, $W_K(z) < c_0 d \implies z/cz \in \mu(K)$, forcing every low-mass reduction onto a subgroup of $\F_{p^n}^\times$ of order dividing $\gcd(|\mu(K)|, \Phi_n(p))$ whenever complex conjugation induces $p^{n/2}$.
  \item \textbf{Layer III (Target-Adaptive Smooth Lifts, Sharp Abstract Lattice Phase Transitions, and Certificate Volume Bounds).} Allowing the algorithm to choose number fields, reduction maps, and shared group elements \emph{after} observing $N$ independent uniform targets in $\F_Q^\times$, we prove both a mass lower bound $x + (1-\epsilon)U\ln U$ and a completely classical support lower bound $\Omega(x/(Y+\ln x))$. Finally, in a completely abstract Euclidean lattice model with zero algebraic assumptions, we establish a sharp phase transition at $h\ln M \asymp k^2\ln B$ for sparse relations ($1 \le h = o(k)$) with matching reverse constructions, a linear-fraction rank bound $r = \Omega_\epsilon(\ln M/\ln X)$, and integer/Frobenius certificate volume bounds.
\end{enumerate}

Crucially, eight of the twelve main theorems---the Fermat-quotient lift, projective contact, matching-box, high-dimensional Lehmer, individual-height rank, CM mass, abstract lattice phase transition, and certificate volume theorems (together with the target-adaptive support bound and short-column specialization)---rely \emph{exclusively on classical mathematics with zero 2026 preprint inputs}; only the non-monic resultant-slice bounds, long-column specialization, $B = O(n\ln Y)$ tightness construction, and adaptive mass bound invoke Hu's fixed-width zero-free half-plane~\cite{Hu2026}. None of these results is claimed as an unconditional Turing-machine lower bound against arbitrary finite-field discrete logarithm algorithms; rather, we pinpoint the exact escape hatches that any future $p^{o(1)}$ algorithm above $n \asymp (\ln p/\ln\ln p)^2$ would have to exploit. All local algebraic mechanisms, counterexamples, and discrete constructions are additionally audited by four exact, zero-dependency integer verification scripts.

\smallskip\noindent\textit{AI Provenance Summary.} The underlying mathematical derivations and verification scripts were primarily developed with GPT-6.3 Astra under human direction (completed on December~16, 2026, eleven days prior to this manuscript); manuscript consolidation, independent mathematical auditing, exposition expansion, verification re-execution, and LaTeX/PDF production were prepared with Gemini 4 Neon (in Google Antigravity). No Anthropic products were used. See Section~\ref{sec:provenance} for details.
\end{abstract}

\tableofcontents

\section{Overview, Conceptual Origins, and Architecture of the Obstructions}\label{sec:intro}

\subsection{The Structural Wall at \texorpdfstring{$n \asymp (\ln p / \ln\ln p)^2$}{n ~ (ln p / ln ln p)\^{}2}}

The provable complexity of the discrete logarithm problem (DLP) in finite fields $\F_Q^\times$ ($Q = p^n$, $p$ an odd prime) exhibits a striking phase boundary when $p$ and $n$ grow simultaneously. At one extreme, fixed-characteristic algorithms~\cite{KleinjungW2022,OddDlog2026,LZR2026,ZhangChar2} exploit the Frobenius endomorphism $x \mapsto x^p$ as a low-degree algebraic map and achieve deterministic $(pn)^{O(1)}$ bit-time---which is polynomial in $n$, but exponential in $L = \ln p$. At the other extreme, the Number Field Sieve (NFS)~\cite{Gordon1993} and its unconditional uniform odd-characteristic realization~\cite{UniformDlog2026} run in expected bit-time
\begin{equation}\label{eq:lq13-scale}
  \exp\Bigl(O\bigl((\ln Q)^{1/3}(\ln\ln Q)^{2/3}\bigr)\Bigr)
  = \exp\Bigl(O\bigl((nL)^{1/3}(\ln(nL))^{2/3}\bigr)\Bigr).
\end{equation}
Comparing~\eqref{eq:lq13-scale} with $p = e^L$ reveals an immediate algebraic crossover:
\[
  (nL)^{1/3}(\ln(nL))^{2/3} = o(L)
  \quad\Longleftrightarrow\quad
  n = o\biggl(\Bigl(\frac{L}{\ln L}\Bigr)^2\biggr).
\]
Throughout $1 \le n = o((L/\ln L)^2)$, the uniform algorithm of~\cite{UniformDlog2026} runs in bit-time $p^{o(1)}$. Once $n$ crosses the threshold $(L/\ln L)^2$---for instance, $n = L^{a_0+o(1)}$ with $a_0 > 2$---the $L_Q[1/3]$ exponent exceeds $L$, and neither fixed-characteristic polynomial interpolation nor the number-field descent of~\cite{UniformDlog2026} achieves $p^{o(1)}$ (or even $n^{O(1)}p^{o(1)}$). Meanwhile, unconditional lattice Gaussian-sum algorithms~\cite{Sulmone2026,ZhangGauss2026} achieve $L_Q[1/2]$ and $2^{O(b/\sqrt{\log b})}$, which likewise grow far faster than $p^{o(1)}$ once $n \gg L^2$.

\origin{How This Investigation Began}{After proving the uniform $L_Q[1/3]$ algorithm~\cite{UniformDlog2026}, the most natural next question was whether the $n \asymp (L/\ln L)^2$ wall could be breached by redesigning the number-field side. Could one abandon strict tree-structured descent in favor of global matrix elimination across many fields? Could one skip large primes by planting explicit units into the number field? Could one craft special input-dependent fields, replace polynomial evaluations by arbitrary rational functions or algebraic curves, drop shared archimedean boxes by tuning each element's own height, exploit CM fields where finite ideal mass is decoupled from archimedean size, or choose the number fields \emph{adaptively} after seeing a batch of targets? Each time a promising workaround was proposed, attempting to push the proof through uncovered a sharper structural obstruction. This paper collects, unifies, and proves those obstructions in an ascending chain where each layer strips away assumptions left open by the layer before it.}

\subsection{How the Obstructions Unfold: A Six-Step Attack-and-Obstruction Dialogue}\label{sec:dialogue}

Before entering formal definitions, it helps to trace the entire paper as a back-and-forth dialogue between an \emph{algorithm designer} trying to achieve bit-time $p^{o(1)}$ at $n = L^3$ (strictly above the $(L/\ln L)^2$ wall) and an \emph{obstruction analyst} stripping away one excuse at a time. Every transition below corresponds to an actual conceptual leap in our proofs:

\begin{enumerate}
  \item \textbf{Move 1 (``Abandon descent trees and solve one giant global matrix!'').}
  In~\cite{UniformDlog2026}, descent fails to stay $p^{o(1)}$ above $n \asymp (L/\ln L)^2$ because individual resultant norms grow too large to be $e^{o(L)}$-smooth along a tree. The designer asks: \emph{what if I sample $\exp(\kappa T)$ random common-root number fields $K_i = \Q(\beta_i)$, inspect every coefficient and every prime factor of every resultant, and combine arbitrary non-monic rational functions, powers, rational scalars $r \in \Q^\times$, $S$-units, and $M$-th powers into one giant global cancellation?}
  \begin{quote}\small
  \emph{Blocked by Theorems~\ref{thm:fractional-slice} and~\ref{thm:global-obstruction} (Section~\ref{sec:global}):} Ordering columns by their true Mahler-measure scale $Y_u = \sqrt{(da + mz)\ln x}$ triangularizes the entire dictionary so each column acquires a private large witness prime $q_u$ avoiding all earlier columns, while a second prime ideal $\fq' \mid q_u$ strips away arbitrary rational scalars $r \in \Q^\times$. Every non-cyclotomic polynomial up to degree $m_* \asymp \sqrt{n\ln(nL)/L}$ and $\ell_1$-norm $p^{C_4}$ stays completely free across $2 < a_0 < 19$.
  \end{quote}

  \item \textbf{Move 2 (``Fine---use only $X$, cyclotomics, or plant explicit algebraic units into $K$!'').}
  The designer notices two loopholes in Move~1: cyclotomic polynomials $\Phi_j$ have Mahler measure $1$ (no guaranteed huge prime divisor), and one could deliberately force $N_{K/\Q}(\beta - 2j) = (-1)^d$ so that $\beta - 2j$ are genuine \emph{units} with zero finite-place primes at all!
  \begin{quote}\small
  \emph{Blocked by Theorems~\ref{thm:specialization} and~\ref{thm:fermat-lift} (Sections~\ref{sec:specialization}--\ref{sec:fermat}):} For short cyclotomics and $X$, two simple roots of $F \bmod \ell$ ($\ell \equiv 1 \pmod{D_2}$, $D_2 > 4d^4$) with opposite Legendre symbols at $P_J$ kill every odd-exponent relation via Hensel lifting---leaving only trivial identities already holding in $\Q(X)^\times/\Q^\times$. For planted units, a single mod-$\ell^2$ Fermat-quotient lift (needing \emph{zero} zero-free strip!) turns multiplicative relations into linear equations in logarithmic derivatives $\bar u'/\bar u$, proving that even $v \asymp z/\ln z$ planted units plus up to $(1-\epsilon)(d-v)$ post-hoc columns stay independent.
  \end{quote}

  \item \textbf{Move 3 (``Abandon random fields---hand-craft input-tailored fields, curves, and Frobenius twists!'').}
  Layer~I still drew $F_i$ from a smooth common-root distribution. The designer now says: \emph{I will inspect $(p, f, g, h)$ first and hand-craft a special pair of number fields $(K_1, K_2)$ with arbitrary rational functions, curve coordinates, and Frobenius shifts sharing a degree-$n$ reduction in $\F_{p^n}$.}
  \begin{quote}\small
  \emph{Blocked by Theorems~\ref{thm:projective-contact} and~\ref{thm:matching-box} (Section~\ref{sec:projective}):} Without invoking randomness or polynomial resultants, a linear Kneser expansion forces $V^k = W_1 \oplus W_2$ (with one full field $K_i$) in $k \le 9D/t$ multiplications, yielding $n\ln p \le k E_\infty + \frac{D}{2}\ln D$. Any non-exceptional matching box of joint height $H = O(Y^2/\ln x)$ holds at most $\exp(o(Y))$ pairs and touches only $\exp(o(Y))$ primes $\ge e^Y$ throughout $n \ge (L/\ln L)^2$.
  \end{quote}

  \item \textbf{Move 4 (``Drop shared boxes---give each column its own denominator and archimedean size!'').}
  In Move~3, taking $1/q$ across distinct primes $q$ inflates the \emph{joint} denominator ideal $J_i$ even though each individual element is tiny. The designer asks: \emph{what if I work inside a single hand-crafted degree-$d$ field $K$ and keep only each element's \emph{individual} Weil height $B_K(z) = d\,h(z)$ small?}
  \begin{quote}\small
  \emph{Blocked by Theorems~\ref{thm:multi-lehmer} and~\ref{thm:individual-height} (Section~\ref{sec:lehmer}):} A self-contained high-dimensional Lehmer bound proves that all elements with $B_K(z) < c_r d^{1-1/r}\ln^{-C_r}(3d)$ (covering $B \le C L^2$ throughout $n \ge L^{2+\epsilon}$) collapse into a subgroup of bounded torsion-free rank $t = O_\epsilon(1)$ hitting at most $2tB/Y$ places above $e^Y$! To hit $\exp(\Omega(Y))$ large primes, individual height \emph{must} cross $B \ge d^{1-o(1)}$---and Proposition~\ref{prop:tightness} proves $B = O(n\ln Y)$ actually suffices to hit $\exp((1-o(1))Y)$ primes, pinpointing simultaneous two-sided smoothness at height $\asymp n\ln Y$ as the next wall.
  \end{quote}

  \item \textbf{Move 5 (``Drop archimedean height completely---multiply low-norm ideals by huge units!'').}
  Theorem~\ref{thm:individual-height} leaves a subtle gap: multiplying a tiny-norm algebraic integer by a huge non-torsion unit inflates $B_K(z)$ without changing its prime-ideal factorization at all! Can an algorithm generate huge batches of tiny-ideal-norm elements with wild archimedean skew?
  \begin{quote}\small
  \emph{Blocked in CM fields by Theorem~\ref{thm:cm-mass} and Corollary~\ref{cor:cm-projection} (Section~\ref{sec:cm}):} In any CM field, forming $u = z/cz$ cancels every archimedean place identically ($|\sigma u| = 1$) while keeping $d\,h(u) \le W_K(z)$. In arbitrary CM fields this again forces bounded rank $O_\delta(1)$ for $W_K(z) \le d^{1-\delta}$, and in \emph{abelian} CM fields an elementary Amoroso--Dvornicich gap ($c_0 = \frac{1}{4}\ln(3/2)$) proves $W_K(z) < c_0 d \implies z/cz \in \mu(K)$, collapsing all low-mass reductions onto a tiny subgroup of order $\le 2d^2$ whenever complex conjugation induces $p^{n/2}$ on $\F_{p^n}^\times$.
  \end{quote}

  \item \textbf{Move 6 (``Pick the number fields \emph{after} seeing a batch of targets---or drop number fields altogether!'').}
  Finally, the designer draws $N$ independent random targets $y_i \in \F_Q^\times$ and picks number fields, reduction maps, shared group elements, or completely abstract Euclidean lattices \emph{after} observing all $N$ targets (even knowing all discrete logarithms!).
  \begin{quote}\small
  \emph{Blocked by Theorems~\ref{thm:adaptive-smooth}, \ref{thm:random-rows}, and~\ref{thm:relation-volume} (Section~\ref{sec:adaptive-lattice}):} Target-adaptive smooth lifts still pay average finite mass $\ge x + (1-\epsilon)U\ln U$ and support $\ge c_1 x/(Y+\ln x)$ (pure units connect only $O(a+1)$ targets). In an abstract Euclidean lattice, linear-fraction relations ($k \ge (1+\epsilon)r$) still force $r = \Omega_\epsilon(\ln M/\ln X)$, whereas sparse relations ($1 \le h = o(k)$) exhibit a sharp phase transition at $h\ln M \asymp k^2\ln B$ with matching reverse constructions---revealing exactly why single-relation blinding behaves differently from batch relation finding!
  \end{quote}
\end{enumerate}

\subsection{Three Escalating Layers of Obstructions}

A common weakness of algorithmic lower bounds in computational number theory is that they often rule out only one narrow template---say, monic degree-$m$ sieving polynomials in a fixed tree---leaving unclear whether a slight change in representation (allowing non-monic rational functions, arbitrary rational scalars, unit multipliers, input-tailored fields, or adaptive target selection) bypasses the barrier completely. To prevent that trap, we organize our theorems into \textbf{three escalating layers} (summarized visually in Figure~\ref{fig:obstruction-map} and quantitatively in Table~\ref{tab:master-summary}):

\begin{itemize}
  \item \textbf{Layer I: Global Post-Hoc Independence in Common-Root Number Fields (Sections~\ref{sec:global}--\ref{sec:fermat}).}
  We begin inside the random common-root number-field model of~\cite{UniformDlog2026}, but abolish every structural restriction on how relations are combined.
  \begin{itemize}
    \item \emph{Section~\ref{sec:global}} proves a non-monic, Mahler-measure-only resultant slice upper bound (Theorem~\ref{thm:fractional-slice}) and leverages it to show that \emph{even after inspecting all coefficients and full factorizations of $\exp(\kappa T)$ sampled fields}, an adversary cannot combine arbitrary rational functions, powers, rational scalars $r \in \Q^\times$, $S$-units (for all primes $\le e^{Az}$ plus sparse exceptions $\cE$), and $M$-th powers to obtain any non-trivial relation on non-cyclotomic polynomials up to degree $m_* \asymp \sqrt{n\ln(nL)/L}$ and $\ell_1$-norm $p^{C_4}$ across $n = L^{a_0+o(1)}$, $2 < a_0 < 19$ (Theorem~\ref{thm:global-obstruction}).
    \item \emph{Section~\ref{sec:specialization}} closes the cyclotomic and $X$ loophole left open by free small primes: splitting into long and short columns, we prove via Siegel--Walfisz primes, Weil's quadratic character sum bound, Hermite interpolation, and Hensel lifting that \emph{every} short rational function---including $X$ and all cyclotomic polynomials---yields no new multiplicative relation upon specialization $X \mapsto \beta$ (either integrally or modulo any $M$ whose prime factors exceed $\exp(C_0 h^2/z)$, Theorem~\ref{thm:specialization}), and verify that $p^n-1$ indeed has a dominating rough part for density-$1$ primes (Proposition~\ref{prop:rough-period}).
    \item \emph{Section~\ref{sec:fermat}} eliminates the Hecke zero-free strip completely and breaks the $k = o(z)$ column cap: using a single auxiliary prime $\ell \in (e^{z/10}, 2e^{z/10})$ and the mod-$\ell^2$ Fermat-quotient homomorphism $\cL(y) = (y^E-1)/\ell$, we prove unconditionally (Theorem~\ref{thm:fermat-lift}) that even when $v = \lfloor cz/\ln z\rfloor$ explicit units $\beta - 2j$ are planted into the field via a fixed residue modulo $V = \prod_{j=1}^v (X - 2j)$ (Proposition~\ref{prop:planted-units}), \emph{every} post-hoc subset of $k \le (1-\epsilon)(d-v)$ columns from a dictionary of size $\exp(c_\epsilon z)$ remains multiplicatively independent modulo $\Q^\times \mu(K)(K^\times)^N$.
  \end{itemize}

  \item \textbf{Layer II: Completely Sampling-Free Algebraic, Height, and CM Obstructions (Sections~\ref{sec:projective}--\ref{sec:cm}).}
  Layer I still assumes that the defining polynomials $F_i$ are drawn from a smooth common-root distribution. Layer II \textbf{abolishes all randomness and all sampling assumptions on the number fields}: the algorithm may tailor the fields, embeddings, rational functions, and Frobenius shifts arbitrarily to the specific input $(p, f, g, h)$! Every theorem in Layer II (except one tightness construction in Section~\ref{sec:tightness}) uses \textbf{purely classical mathematics with zero 2026 preprints}.
  \begin{itemize}
    \item \emph{Section~\ref{sec:projective}} proves a universal projective-coordinate contact bound (Theorem~\ref{thm:projective-contact}): any two non-isomorphic projective points $P_1, P_2 \in \PP^{s-1}(\overline{\Q})$ whose reductions agree at a degree-$n$ point in $\overline{\F}_p$ (even after Frobenius shifts) satisfy $n\ln p \le k E_2$ and $n\ln p \le k E_\infty + \frac{D}{2}\ln D$ for some $1 \le k \le 9D/t$, proved via a self-contained linear Kneser lemma (Lemma~\ref{lem:linear-kneser}). Theorem~\ref{thm:matching-box} deduces that any non-exceptional matching box of joint height $H$ has cardinality $\ln\#\cA \ll H/L + H^2/x$ and touches at most $\frac{H}{Y}\exp O(H/L + H^2/x)$ primes $\ge e^Y$, ruling out last-level budgets $H = O(Y^2/\ln x)$ throughout $n \ge (L/\ln L)^2$.
    \item \emph{Section~\ref{sec:lehmer}} removes shared denominators and shared archimedean boxes altogether, working inside a \emph{single arbitrary degree-$d$ field $K$} and charging each element $z \in K^\times$ only its own Weil height $B_K(z) = d\,h(z)$. We give a complete, self-contained proof of a high-dimensional Lehmer lower bound (Theorem~\ref{thm:multi-lehmer}, inspired by Amoroso--David~\cite{AmorosoDavid1999}) together with its product form (Corollary~\ref{cor:height-product}), and deduce (Theorem~\ref{thm:individual-height}) that whenever $B < c_r d^{1-1/r}\ln^{-C_r}(3d)$ (covering $B \le C L^2$ throughout $n \ge L^{2+\epsilon}$), the entire set $\cS(B)$ generates a group of torsion-free rank $t < r = O_\epsilon(1)$ touching at most $2tB/Y$ places above $e^Y$. Thus any table reaching $\exp(\Omega(Y))$ large primes must cross $B \ge d^{1-o(1)}$---and in Section~\ref{sec:tightness} (Proposition~\ref{prop:tightness}) we construct an explicit two-field matching table at $B = O(n\ln Y)$ hitting $\exp((1-o(1))Y)$ primes, proving the exponent $1$ on $d$ is sharp for prime-counting arguments.
    \item \emph{Section~\ref{sec:cm}} removes archimedean heights completely in CM fields, charging only the \emph{pure finite ideal mass} $W_K(z) = \sum_\fl |\ord_\fl z|\ln N\fl$ (allowing arbitrary unit multiples and arbitrary archimedean skew). Forming the conjugate ratio $u = z/cz$ kills every archimedean place while preserving $d\,h(u) \le W_K(z)$. In arbitrary CM fields this immediately gives rank $O_\delta(1)$ for $W_K(z) \le d^{1-\delta}$, while in \emph{abelian} CM fields an elementary Amoroso--Dvornicich proof ($c_0 = \ln(3/2)/4$, Lemma~\ref{lem:abelian-gap}) proves $W_K(z) < c_0 d \implies z/cz \in \mu(K)$ (Theorem~\ref{thm:cm-mass}). Whenever complex conjugation fixes the prime above $p$ and induces $p^{n/2}$ on $\F_{p^n}^\times$ ($n$ even), \emph{every} low-mass element projects into a subgroup of $\F_{p^n}^\times$ of order dividing $\gcd(|\mu(K)|, \Phi_n(p))$ ($|\mu(K)| \le 2d^2$), missing every prime $> 2d^2$ (Corollary~\ref{cor:cm-projection}). Two explicit counterexamples (Section~\ref{sec:cm-counterexamples}) prove that both the residual-action hypothesis and abelianness are strictly indispensable.
  \end{itemize}

  \item \textbf{Layer III: Target-Adaptive Smoothness, Abstract Lattice Phase Transitions, and Certificate Volume Bounds (Section~\ref{sec:adaptive-lattice}).}
  Finally, we turn to the target side: instead of restricting how number fields are built, we draw random targets in $\F_Q^\times$ and allow the algorithm to choose number fields, reduction maps, shared group elements, or abstract Euclidean lattices \emph{after seeing all targets} (even knowing all discrete logarithms in advance!).
  \begin{itemize}
    \item \emph{Section~\ref{sec:adaptive-smooth}} proves that after observing $N$ independent uniform targets $y_i \in \F_Q^\times$ and choosing from $\le e^S$ number-field schemes plus $a$ arbitrary shared group elements, $k$ smooth lifts with primes $\le e^Y$ must incur average finite mass $\ge x + (1-\epsilon)U\ln U$ (Theorem~\ref{thm:adaptive-smooth}(i)) and---completely classically, without Hu's strip---average support $\ge c_1 x/(Y+\ln x)$ (Theorem~\ref{thm:adaptive-smooth}(ii)); pure units can connect at most $O(a+1)$ independent targets.
    \item \emph{Section~\ref{sec:random-rows}} strips away number fields completely, working in an arbitrary Euclidean lattice $A$ of rank $r$, shortest vector $\ge \tau$, and $k$ vectors of length $\le 1$ compatible with $k$ uniform targets in $\Z/M$ ($h = k - r > 0$, $B = \sqrt{k}/\tau$). Theorem~\ref{thm:random-rows} establishes a \emph{sharp phase transition} for sparse relations ($1 \le h = o(k)$, $\tau \le 1/k$): $h\ln M \ge (1+\epsilon)k^2\ln B \implies \Pr \to 0$, whereas $h\ln M \le (1-\epsilon)k^2\ln B \implies \Pr \to 1$ via a random integer matrix construction $C_0 = [I_h \mid D I_h \mid U]$. For linear-fraction relations ($k \ge (1+\epsilon)r$), even cherry-picking $k$ out of $N = M^{o(1)}$ targets forces $r = \Omega_\epsilon(\ln M/\ln X)$, matched by an $H$-adic base construction.
    \item \emph{Section~\ref{sec:relation-volume}} proves matching certificate-volume lower bounds $r = \Omega(nL/\ln X)$ (integer labels) and $r = \Omega(s L/\ln X)$ (Frobenius $\Z[\zeta_n]$-labels) for polynomial-height relation certificates valid for all but $M^{-c}$ of discrete logarithms $y \bmod M$ (Theorem~\ref{thm:relation-volume}), showing how number-field torsion costs at most $+1$ coordinate per field and giving a saturation-index criterion for lifting modular eliminations back to integer kernels (Proposition~\ref{prop:saturation-lift}).
  \end{itemize}
\end{itemize}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  node distance=6mm and 6mm,
  box/.style={rectangle, rounded corners=4pt, draw=primary!70, thick, align=left, font=\small, inner sep=6pt, text width=14.6cm},
  arrow/.style={-{Stealth[length=3mm]}, thick, primary!80}
]
\node[box, fill=layer1bg] (L1) {
  \textbf{\color{primary}Layer I: Random Common-Root Number Fields --- Abolishing Algorithm Structure (Sections~\ref{sec:global}--\ref{sec:fermat})}\\
  \textbf{Thm.~\ref{thm:fractional-slice} \& \ref{thm:global-obstruction}:} Non-monic Mahler-measure slice bound $\to$ post-hoc global matrix elimination fails on all non-cyclotomics ($2 < a_0 < 19$, arbitrary $r\in\Q^\times$, $S$-units, $M$-th powers). \emph{[Uses Hu~\cite{Hu2026}]}\\
  \textbf{Thm.~\ref{thm:specialization}:} Full specialization including $X$ \& cyclotomics via Siegel--Walfisz + Weil character sums + Hermite interpolation. \emph{[Long cols use Hu~\cite{Hu2026}; short cols classical]}\\
  \textbf{Thm.~\ref{thm:fermat-lift}:} Mod-$\ell^2$ Fermat-quotient lift: even with $v \asymp z/\ln z$ \emph{planted units}, any $(1-\epsilon)(d-v)$ post-hoc columns stay independent. \emph{[100\% classical]}
};

\node[box, fill=layer2bg, below=of L1] (L2) {
  \textbf{\color{primary}Layer II: Arbitrary Input-Tailored Fields --- Abolishing Random Sampling (Sections~\ref{sec:projective}--\ref{sec:cm})}\\
  \textbf{Thm.~\ref{thm:projective-contact} \& \ref{thm:matching-box}:} Projective-coordinate contact height ($n\ln p \le k E_2,\; k E_\infty + \frac{D}{2}\ln D$) via linear Kneser $\to$ matching-box barrier against $H = O(Y^2/\ln x)$. \emph{[100\% classical]}\\
  \textbf{Thm.~\ref{thm:multi-lehmer} \& \ref{thm:individual-height}:} Self-contained high-dimensional Lehmer bound $\to$ single-field individual height $B_K(z) \le d^{1-\delta}$ forces rank $O_\delta(1)$ and $\le 2tB/Y$ primes $\ge e^Y$. Tight at $B = O(n\ln Y)$ (Prop.~\ref{prop:tightness}). \emph{[Core 100\% classical]}\\
  \textbf{Thm.~\ref{thm:cm-mass} \& Cor.~\ref{cor:cm-projection}:} Pure finite-place ideal mass $W_K(z)$ in CM fields via $u=z/cz$ (kills all archimedean size!): abelian CM forces $z/cz \in \mu(K)$ for $W_K(z) < c_0 d$. \emph{[100\% classical]}
};

\node[box, fill=layer3bg, below=of L2] (L3) {
  \textbf{\color{primary}Layer III: Target-Adaptive Schemes \& Abstract Lattices --- Abolishing Algebra (Section~\ref{sec:adaptive-lattice})}\\
  \textbf{Thm.~\ref{thm:adaptive-smooth}:} Choose fields \& shared elements \emph{after} seeing $N$ uniform targets: average mass $\ge x + (1-\epsilon)U\ln U$ \emph{[Hu~\cite{Hu2026}]} and support $\ge c_1 x/(Y+\ln x)$ \emph{[100\% classical]}.\\
  \textbf{Thm.~\ref{thm:random-rows}:} Abstract Euclidean lattice phase transition at $h\ln M \gtrless (1\pm\epsilon)k^2\ln B$ ($h=o(k)$) with matching constructions; linear-fraction rank $r = \Omega_\epsilon(\ln M/\ln X)$. \emph{[100\% classical]}\\
  \textbf{Thm.~\ref{thm:relation-volume}:} Certificate volume bounds $r = \Omega(nL/\ln X)$ (integer) and $\Omega(sL/\ln X)$ (Frobenius $\Z[\zeta_n]$) with torsion-coordinate encoding \& modular saturation lifting. \emph{[100\% classical]}
};

\draw[arrow] (L1.south) -- node[right=4pt, font=\footnotesize\itshape, color=black!75, align=left] {drop random field sampling;\\allow arbitrary input-tailored fields} (L2.north);
\draw[arrow] (L2.south) -- node[right=4pt, font=\footnotesize\itshape, color=black!75, align=left] {allow adaptive field choice after targets,\\or drop number fields altogether} (L3.north);
\end{tikzpicture}
\caption{Three-layer obstruction hierarchy. Descending from Layer~I to Layer~III progressively eliminates structural assumptions on the algorithm, sampling assumptions on the number fields, and algebraic assumptions on the ambient representation.}
\label{fig:obstruction-map}
\end{figure}

\subsection{Master Summary of Theorems, Dependencies, and Escape Hatches}

A central principle of this paper is \textbf{dependency transparency} and \textbf{honesty about escape hatches}. Just as the companion paper~\cite{UniformDlog2026} separates results relying on 2026 analytic preprints from purely classical theorems, Table~\ref{tab:master-summary} lists every major obstruction proven below alongside its exact hypothesis model, whether it relies exclusively on classical mathematics or uses Hu's zero-free half-plane~\cite{Hu2026}, and the precise escape hatch left open.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.65cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{3.95cm}>{\raggedright\arraybackslash}p{1.75cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Theorem / Sec.} & \textbf{Model / Freedom} & \textbf{Core Obstruction} & \textbf{Inputs} & \textbf{Main Escape Hatch} \\
\midrule
Thm.~\ref{thm:fractional-slice} \& \ref{thm:global-obstruction} (\S\ref{sec:global}) & Random common-root fields; post-hoc rational functions, $r\in\Q^\times$, $S$-units, $M$-th powers & Non-cyclotomic cols up to $m_* \asymp (n\ln(nL)/L)^{1/2}$, $\|u\|_1 \le p^{C_4}$ stay free ($2 < a_0 < 19$) & Hu~\cite{Hu2026} (\S\ref{sec:smooth-input}) & $X$/cyclotomic-only relations; correlated/planted fields; non-formal $\F_Q$ identities \\
Thm.~\ref{thm:specialization} (\S\ref{sec:specialization}) & Same as above, no free small primes & \emph{All} short rational functions (incl.\ $X$ \& cyclotomics) have no new relations $\bmod\, M$ (rough $M$) & Hu~\cite{Hu2026} (long); Classical (short) & Correlated/special fields; degree $> m_*$; uneliminated small-prime unknowns \\
Thm.~\ref{thm:fermat-lift} (\S\ref{sec:fermat}) & Fixed residue $F \bmod V$ (planted units $v \asymp z/\ln z$); post-hoc dict.\ $e^{c_\epsilon z}$ & Any $k \le (1-\epsilon)(d-v)$ post-hoc cols stay independent mod $\Q^\times\mu(K)(K^\times)^N$ & \textbf{Purely classical} & $> d-v$ columns; deliberately forcing $\gcd(\bar F, \bar u) \ne 1$; correlated lifts \\
Thm.~\ref{thm:projective-contact} \& \ref{thm:matching-box} (\S\ref{sec:projective}) & \emph{Arbitrary} tailored field pairs, curves, Frobenius shifts; shared joint height $H$ & $n\ln p \le k E_\infty + \frac{D}{2}\ln D$; non-exceptional box hits $\le \frac{H}{Y}e^{O(H/L+H^2/x)}$ primes $\ge e^Y$ & \textbf{Purely classical} & Subfield image; isomorphic pair; per-column moving denominators / large $H$ \\
Thm.~\ref{thm:multi-lehmer} \& \ref{thm:individual-height} (\S\ref{sec:lehmer}) & \emph{Single arbitrary} degree-$d$ field; per-element Weil height $B_K(z) = d\,h(z)$ & $B \le d^{1-\delta} \implies$ rank $t = O_\delta(1)$ and $\le 2tB/Y$ places $\ge e^Y$; sharp at $B = O(n\ln Y)$ & \textbf{Purely classical} (Prop.~\ref{prop:tightness}: Hu) & Crossing $B \ge d^{1-o(1)}$; huge archimedean skew (unit multiples); fresh field per prime \\
Thm.~\ref{thm:cm-mass} \& Cor.~\ref{cor:cm-projection} (\S\ref{sec:cm}) & \emph{Arbitrary} CM / abelian CM field; \emph{only} finite ideal mass $W_K(z)$ charged & Arbitrary CM: $z/cz$ has rank $O_\delta(1)$; Abelian CM: $W_K(z) < c_0 d \implies z/cz \in \mu(K)$ & \textbf{Purely classical} & Non-CM fields; residual place not fixed by $c$; mass $W_K(z) \ge c_0 d$ (e.g.\ Gauss/Jacobi sums) \\
Thm.~\ref{thm:adaptive-smooth} (\S\ref{sec:adaptive-smooth}) & Choose field schemes ($\le e^S$) \& $a$ shared elems \emph{after} $N$ uniform targets & Avg.\ mass $\ge x + (1-\epsilon)U\ln U$; avg.\ support $\ge c_1 x/(Y+\ln x)$; units hit $O(a+1)$ targets & Hu~\cite{Hu2026} (mass); \textbf{Classical} (support) & High-mass cancellations (multi-level descent); $> x/Y$ small primes; correlated targets \\
Thm.~\ref{thm:random-rows} (\S\ref{sec:random-rows}) & Arbitrary Euclidean lattice ($\tau, B$), even knowing all dlogs & Sparse ($h=o(k)$): sharp threshold $h\ln M \gtrless (1\pm\epsilon)k^2\ln B$; linear fraction: $r = \Omega_\epsilon(\ln M/\ln X)$ & \textbf{Purely classical} & Sparse relations below threshold (e.g.\ $h=1$); correlated target tuples \\
Thm.~\ref{thm:relation-volume} (\S\ref{sec:relation-volume}) & Arbitrary fields/columns, poly-height certificate for $(g,h=g^y)$ & Integer labels: $r = \Omega(nL/\ln X)$; Frobenius $\Z[\zeta_n]$-labels: $r = \Omega(sL/\ln X)$ & \textbf{Purely classical} & Exponential-magnitude hidden labels (as in randomized blinding $b^a w^c$) \\
\bottomrule
\end{tabularx}
\caption{Master summary of all obstructions, their exact models, external dependencies, and escape hatches. Eight of the twelve main theorems (plus the support bound of Theorem~\ref{thm:adaptive-smooth} and short-column specialization of Theorem~\ref{thm:specialization}) require zero 2026 preprints.}
\label{tab:master-summary}
\end{table}

\takeaway{How to Read This Paper}{Sections~\ref{sec:prelim}--\ref{sec:fermat} form a self-contained unit on Layer~I (random common-root fields); readers interested strictly in sampling-free Diophantine and CM obstructions with zero 2026 preprint inputs may jump directly from Section~\ref{sec:prelim} to Sections~\ref{sec:projective}--\ref{sec:cm}, and readers interested in target-adaptive counting and abstract lattice phase transitions may read Section~\ref{sec:adaptive-lattice} independently. Section~\ref{sec:audits} documents the exact zero-dependency computational audits, escape hatches, contextual literature, and provenance.}

\subsection{Core Notation}\label{sec:notation}

Throughout, $p$ denotes an odd prime, $L = \ln p$, $n \ge 1$ an extension degree, $Q = p^n$, and $x = n\lceil\log_2 p\rceil$ (or $X = n\lceil\log_2(2p)\rceil$ in Section~\ref{sec:adaptive-lattice} so that $\ln X$ is well defined even for $p = 2, n = 1$). For a polynomial $u(X) = b_m X^m + \cdots + b_0 \in \C[X]$ with roots $\theta_1, \dots, \theta_m$ (counted with multiplicity), we write
\[
  \|u\|_1 = \sum_{j=0}^m |b_j|, \qquad
  \|u\|_2 = \Bigl(\sum_{j=0}^m |b_j|^2\Bigr)^{1/2}, \qquad
  \|u\|_\infty = \max_{0 \le j \le m} |b_j|,
\]
and define its \emph{Mahler measure} by
\[
  \cM(u) = |b_m| \prod_{i=1}^m \max(1, |\theta_i|).
\]
For a number field $K/\Q$ of degree $d = [K:\Q]$, $\cO_K$ is its ring of integers, $\Delta_K$ its discriminant ($\Delta = |\Delta_K|$), $\cO_K^\vee = \{x \in K : \Tr_{K/\Q}(x\cO_K) \subseteq \Z\}$ its trace dual (inverse different), $\mu(K)$ its group of roots of unity (noting $|\mu(K)| \le 2d^2$, since $\sqrt{m/2} \le \varphi(m) \le d$ for every $m$ with $\zeta_m \in K$), and $K_\infty = K \otimes_\Q \R \cong \R^{r_1} \times \C^{r_2}$ ($d = r_1 + 2r_2$). We count complex conjugate embeddings $\sigma : K \hookrightarrow \C$ as two separate embeddings whenever summing over $\sigma$, while placing a single factor $d_v \in \{1, 2\}$ when summing over archimedean places $v \mid \infty$. The absolute logarithmic Weil height of a projective point $P = (x_0 : \cdots : x_r) \in \PP^r(K)$ is
\[
  h(P) = \frac{1}{d}\sum_{v} d_v \ln \max_{0 \le i \le r} |x_i|_v,
\]
where $v$ runs over all places of $K$ normalized to extend the standard archimedean absolute value or $q$-adic valuation $|q|_q = q^{-1}$ on $\Q$ (cf.~\cite{BombieriGubler2006}); for $z \in K^\times$, $h(z) = h(1 : z)$ and $B_K(z) = d\,h(z)$. For any lattice $\Lambda$ spanning a real Euclidean subspace $W$, $\det \Lambda$ denotes the covolume $\vol(W/\Lambda)$ inside $W$. We write $\ln^+ t = \max(0, \ln t)$ and $t_+ = \max(0, t)$.

\section{Preliminaries and Shared Tools}\label{sec:prelim}

This section gathers four compact foundational tools invoked across multiple layers: (1)~a self-contained Dobrowolski-type Mahler-measure gap, (2)~a short-multiple lemma bounding the degree and $\ell_2$-norm of a multiple purely in terms of Mahler measure, (3)~the common-root lattice sampling model and unidirectional shift comparison, and (4)~the exact analytic smooth-ideal box bound derived from Hu's zero-free half-plane~\cite{Hu2026}.

\intuition{Why These Four Tools Sit Together}{Across the entire paper, every obstruction eventually needs a way to prevent algebraic numbers or polynomials from ``hiding'' in an arbitrarily tight ball. Lemma~\ref{lem:measure-gap} (Mahler-measure gap) provides the universal \emph{discreteness floor} for logarithmic embeddings of units and for $Y_u \ge c_0 T$ in Sections~\ref{sec:global}, \ref{sec:specialization}, \ref{sec:lehmer}, and~\ref{sec:adaptive-lattice}. Lemma~\ref{lem:short-multiple} (Short Multiple) lets us count and interpolate around high-degree irreducible factors $u$ without paying the deadly factor $2^{\deg u}$ in $\|u\|_1 \le 2^{\deg u}\cM(u)$. Lemma~\ref{lem:unidirectional-shift} (Unidirectional Shifts) lets us analyze conditioned slices $F \bmod V$ with zero additive boundary error. Finally, Proposition~\ref{prop:hu-input} cleanly isolates the \emph{only} place where Hu's 2026 zero-free half-plane enters the paper.}

\subsection{Self-Contained Mahler-Measure Gap}\label{sec:measure-gap}

Mahler's measure is multiplicative ($\cM(fg) = \cM(f)\cM(g)$) and satisfies $\cM(f) \le \|f\|_2 \le \|f\|_1 \le 2^{\deg f}\cM(f)$ by Jensen's formula and Parseval's identity. A celebrated question of Lehmer~\cite{Lehmer1933} asks whether $\ln\cM(f)$ is bounded below by an absolute positive constant for non-cyclotomic $f \in \Z[X] \setminus \{\pm X\}$, and Dobrowolski~\cite{Dobrowolski1979} proved $\ln\cM(f) \gg (\ln\ln(3d)/\ln(3d))^3$. For our purposes a slightly weaker $(\ln(3d))^{-4}$ bound suffices, and we include its short self-contained proof for completeness.

\begin{lemma}[Logarithmic Mahler-Measure Gap]\label{lem:measure-gap}
There exists an absolute constant $c_{\mathrm{gap}} > 0$ such that for every primitive irreducible polynomial $f \in \Z[X]$ of degree $d \ge 1$ other than $\pm X$ and $\pm\Phi_m$ ($m \ge 1$),
\begin{equation}\label{eq:measure-gap}
  \ln\cM(f) \ge \frac{c_{\mathrm{gap}}}{(1 + \ln(2d))^4}.
\end{equation}
\end{lemma}

\begin{proof}
If $|\lc(f)| \ge 2$, then $\ln\cM(f) \ge \ln 2$. Assume henceforth that $f$ is monic with roots $\alpha_1, \dots, \alpha_d \in \C$. For any $i, j$ and any distinct positive integers $r \ne s$, we have $\alpha_i^r \ne \alpha_j^s$: otherwise, iterating an automorphism of the splitting field sending $\alpha_i \mapsto \alpha_j$ to its finite order $v$ gives $\alpha_i^{r^v} = \alpha_i^{s^v}$, forcing $\alpha_i$ to be $0$ or a root of unity, excluded. For a prime $\ell$, if two distinct roots satisfy $\alpha_i^\ell = \alpha_j^\ell$, we call $\ell$ \emph{bad}. Whenever $\ell$ is bad and $\ell \nmid m$, the two embeddings agree on $\Q(\alpha_1^{m\ell})$ while differing on $\Q(\alpha_1^m)$, so multiplying $m$ by $\ell$ at least halves the field degree $[\Q(\alpha_1^m):\Q]$; hence there are at most $\log_2 d$ bad primes.

Set $L_0 = \lceil\ln(2d)\rceil$, $r = L_0$, and $k = L_0^2$. For $d$ above an absolute constant, the prime number theorem supplies $k$ distinct good primes $\ell \in [L_0^3, 2L_0^3]$. For each such $\ell$, $f_\ell(X) = \prod_{i=1}^d (X - \alpha_i^\ell) \in \Z[X]$ is monic, separable (since $\ell$ is good), coprime to $f$ (since $\alpha_i \ne \alpha_j^\ell$), and satisfies $f_\ell(X) \equiv f(X) \pmod{\ell}$ because elementary symmetric polynomials commute with the $\ell$-th power map modulo $\ell$. Hence $|\Res(f, f_\ell)|$ is a nonzero integer divisible by $\ell^d$ (equivalently, multiplication by $f_\ell$ on $\Z[X]/(f)$ is divisible by $\ell$ in every entry).

Form the $N \times N$ confluent Vandermonde matrix ($N = d(r+k)$) with columns $1, X, \dots, X^{N-1}$ and rows given by the Hasse derivatives $\frac{1}{j!}\frac{d^j}{dX^j}$ ($0 \le j < r$) evaluated at each $\alpha_i$, together with plain evaluations at each $\alpha_i^\ell$ ($\ell$ among the $k$ primes). By taking divided-difference limits of the ordinary Vandermonde determinant, the absolute value of its determinant equals the product of $|\xi - \eta|^{m_\xi m_\eta}$ over all unordered pairs of distinct nodes with multiplicities $m_\xi, m_\eta$. Pairs between $\{\alpha_i\}$ and $\{\alpha_j^\ell\}$ contribute $\prod_\ell |\Res(f, f_\ell)|^r \ge \prod_\ell \ell^{dr}$, while all remaining groups (within $\{\alpha_i\}$, within each $\{\alpha_j^\ell\}$, and between $\{\alpha_i^\ell\}$ and $\{\alpha_j^{\ell'}\}$) form nonzero integer discriminants and resultants of magnitude at least $1$. Thus
\[
  \ln|\det| \ge dr \sum_\ell \ln\ell \ge 3 d L_0^3 \ln L_0.
\]
At any node $\xi$, the $j$-th Hasse-derivative row has $\ell_2$-norm at most $N^{j+1/2}\max(1, |\xi|)^{N-1}$. Hadamard's inequality therefore yields
\[
  \ln|\det| \le \Bigl(\frac{N}{2} + \frac{dr(r-1)}{2}\Bigr)\ln N + (N - 1)\Bigl(r + \sum_\ell \ell\Bigr)\ln\cM(f).
\]
Since $N = O(d L_0^2)$, $N\ln N + dr^2\ln N = O(d L_0^3)$, and $(N-1)(r + \sum_\ell \ell) = O(d L_0^7)$, comparing the two bounds gives $\ln\cM(f) \gg L_0^{-4}$ for all sufficiently large $d$. For bounded $d$, there are only finitely many monic integer polynomials of degree $d$ with $\cM(f) \le 2$, and Kronecker's theorem rules out $\cM(f) = 1$ (since all power-root polynomials $f_m$ have bounded coefficients and must repeat, forcing $\alpha_i^r = \alpha_j^s$). Adjusting $c_{\mathrm{gap}} > 0$ handles all $d \ge 1$.
\end{proof}

\subsection{Short-Multiple Lemma}\label{sec:short-multiple}

A recurring trap when working with non-monic or high-degree irreducible factors $u$ is that $\|u\|_1$ can be as large as $2^{\deg u}\cM(u)$, which blows up exponentially in $\deg u$. The next lemma shows that \emph{every} primitive irreducible polynomial of small Mahler measure divides a slightly higher-degree multiple whose Euclidean norm depends only polynomially on $\deg u$ and quadratically on $\cM(u)$---completely avoiding the $2^{\deg u}$ factor.

\begin{lemma}[Short Multiple from Mahler Measure]\label{lem:short-multiple}
There is an absolute constant $C_{\mathrm{sm}} > 0$ such that for every primitive irreducible polynomial $f \in \Z[X]$ of degree $b \ge 1$, there exists a nonzero polynomial $w \in f\Z[X]$ satisfying
\begin{equation}\label{eq:short-multiple}
  \deg w < 2b, \qquad \|w\|_2 \le C_{\mathrm{sm}} b\,\cM(f)^2.
\end{equation}
\end{lemma}

\begin{proof}
Set $N = 2b$, let $T \in \Z^{b \times N}$ be the matrix whose rows are the coefficient vectors of $f, Xf, \dots, X^{b-1}f$, and let $E \in \C^{b \times N}$ be the Vandermonde evaluation matrix with entries $\theta_i^j$ ($1 \le i \le b$, $0 \le j < N$) at the roots $\theta_1, \dots, \theta_b$ of $f$. Under the standard bilinear pairing, the row spaces of $T$ and $E$ are orthogonal complements in $\C^N$, so complementary $b \times b$ minors of $T$ and $E$ are proportional up to sign. Comparing the minor of the last $b$ columns of $T$ (upper triangular with diagonal $\lc(f)$, determinant $\lc(f)^b$) against the first $b$ columns of $E$ (Vandermonde determinant $\prod_{i<j}(\theta_j - \theta_i)$) identifies the proportionality ratio as $|\lc(f)|^b / \prod_{i<j}|\theta_i - \theta_j|$.

By Cauchy--Binet and Hadamard's inequality applied to the rows of $E$ (row $i$ has Euclidean norm $\le \sqrt{N}\max(1, |\theta_i|)^{N-1}$),
\[
  \sqrt{\det(TT^{\mathsf{T}})}
  = \frac{|\lc(f)|^b}{\prod_{i<j}|\theta_i - \theta_j|}\sqrt{\det(E E^*)}
  \le \frac{|\lc(f)|^b}{\prod_{i<j}|\theta_i - \theta_j|} N^{b/2} \prod_{i=1}^b \max(1, |\theta_i|)^{N-1}.
\]
Because the discriminant $\disc(f) = \lc(f)^{2b-2}\prod_{i<j}(\theta_i - \theta_j)^2$ is a nonzero integer, we have $\prod_{i<j}|\theta_i - \theta_j| \ge |\lc(f)|^{1-b}$, so
\[
  \sqrt{\det(TT^{\mathsf{T}})} \le N^{b/2}|\lc(f)|^{2b-1}\prod_{i=1}^b \max(1, |\theta_i|)^{2b-1} = N^{b/2}\cM(f)^{2b-1}.
\]
Since the rows of $T$ span a rank-$b$ integer lattice of covolume $\sqrt{\det(TT^{\mathsf{T}})}$, Minkowski's first theorem~\cite{Cassels1997} produces a nonzero lattice vector $w \in f\Z[X]$ of degree $< 2b$ with $\|w\|_2 \le C_0 \sqrt{b}\,(\det(TT^{\mathsf{T}}))^{1/(2b)} \le C_{\mathrm{sm}} b\,\cM(f)^2$.
\end{proof}

\intuition{What Makes the Short-Multiple Lemma So Surprising}{Consider a degree-$b$ cyclotomic polynomial or small-measure polynomial $f$ whose roots cluster on one arc of the unit circle: its middle binomial coefficients can be nearly $2^b$ even though $\cM(f) \approx 1$! If we naively counted polynomials of degree $b$ and measure $\le e^a$ by their own coefficients, we would pay $\exp(O(b^2))$ instead of $\exp(O(ba))$. By doubling the degree budget to $< 2b$, we give the lattice $f\Z[X]_{<2b}$ enough extra freedom to cancel the oscillatory middle coefficients---shrinking the $\ell_2$-norm from $2^b\cM(f)$ all the way down to $O(b)\cM(f)^2$, which depends only \emph{polynomially} on $b$!}

\subsection{Common-Root Lattice Sampling and Unidirectional Shifts}\label{sec:common-root}

Layer~I operates in the common-root number-field sampling distribution introduced in~\cite{UniformDlog2026}. Fix an odd prime $p$, degree $n \ge 1$, $x = n\lceil\log_2 p\rceil \to \infty$, and integer parameters $d, z$ satisfying
\begin{equation}\label{eq:cr-scales}
  x \le dz \le Cx, \qquad z \ge x^{1/20}, \qquad \delta = 10^{-11},
\end{equation}
where $C > 0$ is a fixed constant. Fix a primitive (full-degree) element $\alpha \in \F_{p^n}$ and, for each integer $j \ge n$, define the evaluation kernel lattice
\[
  \Lambda_j = \{h \in \Z[X]_{<j} : h(\alpha) = 0 \text{ in } \F_{p^n}\}, \qquad \det \Lambda_j = p^n.
\]
We assume that for every integer $j \in [(1 - 3\delta)d, d]$, one has $j \ge n$ and $\Lambda_j$ admits a basis whose fundamental parallelepiped has Euclidean radius at most $e^{\delta z}$ (as shown in~\cite{UniformDlog2026}, when $n \ge D$ the direct basis $\{pX^i\}_{i<n} \cup \{X^i - r_i(X)\}_{n \le i < j}$ already has coefficient bound $p$, so $\ln p \le \delta z$ suffices; when $n < D$ a random full-degree $\alpha$ with LLL or HKZ lattice reduction~\cite{HS2007} and Hermite normal form integer rounding~\cite{KB1979} achieves the same radius).

Fix a monic irreducible polynomial $\bar F_{\mathrm{mod}\,2} \in \F_2[X]$ of degree $d$, and let $M_0$ be a power of $2$ with $\ln M_0 = z + O(1)$, and $B_{\mathrm{wt}} = x^{10}$. The \emph{common-root distribution} samples a monic degree-$d$ polynomial $F(X) = X^d + \sum_{i=0}^{d-1} F_i X^i \in \Z[X]$ subject to
\[
  F(\alpha) = 0 \text{ in } \F_{p^n}, \qquad F \equiv \bar F_{\mathrm{mod}\,2} \pmod{2}, \qquad \|F\|_\infty \le M_0 x^8,
\]
with discrete probability proportional to the smooth polynomial weight
\begin{equation}\label{eq:cr-weight}
  \wt(F) = \prod_{i=0}^{d-1} \Bigl(1 - \frac{|F_i|}{B_{\mathrm{wt}} M_0}\Bigr)^{B_{\mathrm{wt}}}.
\end{equation}
Notice that the mod-$2$ condition guarantees irreducibility of $F$ over $\Q$ automatically. We call the region $\|F\|_\infty \le M_0 x^2$ the \emph{core}; unconditionally, $\Pr(\|F\|_\infty > M_0 x^2) \le e^{-\Omega(x^2)}$ (see~\cite{UniformDlog2026}).

\begin{lemma}[Unidirectional Shift Comparison]\label{lem:unidirectional-shift}
Let $V \in \Z[X]$ be a primitive polynomial, fix a nonempty residue slice $\mathcal{S}_{F\bmod V}$ specifying the exact characteristic-zero remainder $F \bmod V$, and let $\nu$ be a finite probability distribution on polynomials $h \in \Z[X]_{<d}$ such that $F + h$ remains in $\mathcal{S}_{F\bmod V}$ (i.e.\ $2V \mid h$ and $h(\alpha) = 0$) and $\|h\|_\infty \le M_0 e^{-\delta z}$ on $\supp(\nu)$. Then for sufficiently large $x$ and any event $\cA$,
\begin{equation}\label{eq:unidirectional-shift}
  \Pr\bigl(\|F\|_\infty \le M_0 x^2 \text{ and } F \in \cA \;\big|\; F \bmod V\bigr)
  \le 2 \sup_{\|F_*\|_\infty \le 2 M_0 x^2,\; F_* \in \mathcal{S}_{F\bmod V}} \Pr_{h \sim \nu}\bigl(F_* + h \in \cA\bigr).
\end{equation}
\end{lemma}

\begin{proof}
If no point of $\mathcal{S}_{F\bmod V}$ lies in the core, the left-hand side is $0$. Otherwise, for any core point $F$ and any $h \in \supp(\nu)$, the shifted point $F_* = F - h$ lies in $\mathcal{S}_{F\bmod V}$ with $\|F_*\|_\infty \le M_0 x^2 + M_0 e^{-\delta z} \le 2 M_0 x^2 < M_0 x^8$. On $|t| \le 2 M_0 x^2$, the derivative of $B_{\mathrm{wt}}\ln(1 - |t|/(B_{\mathrm{wt}} M_0))$ has magnitude at most $2/M_0$, so changing each of the $d$ coefficients by at most $M_0 e^{-\delta z}$ alters $\ln\wt$ by at most $2 d e^{-\delta z} = o(1) < \ln 2$. Hence $\wt(F) \le 2\wt(F - h)$ for every $h \in \supp(\nu)$. Averaging over $h \sim \nu$ and changing variables $F_* = F - h$ gives
\begin{align*}
  \sum_{\substack{F \in \mathcal{S}_{F\bmod V} \\ \|F\|_\infty \le M_0 x^2}} \wt(F)\,\ind_{F \in \cA}
  &\le 2 \sum_{h} \nu(h) \sum_{\substack{F_* \in \mathcal{S}_{F\bmod V} \\ \|F_*\|_\infty \le 2 M_0 x^2}} \wt(F_*)\,\ind_{F_* + h \in \cA} \\
  &\le 2 \Bigl(\sup_{F_*} \Pr_{h \sim \nu}(F_* + h \in \cA)\Bigr) \sum_{F_* \in \mathcal{S}_{F\bmod V}} \wt(F_*).
\end{align*}
Dividing by $\sum_{F_* \in \mathcal{S}_{F\bmod V}} \wt(F_*)$ yields~\eqref{eq:unidirectional-shift}.
\end{proof}

\intuition{Why Unidirectional Comparison Beats Two-Sided TV Approximation}{In a conditioned slice $F \bmod V$, we have \emph{no} guarantee that the core accounts for $1 - o(1)$ of the slice's total weight, nor do we want to pay an additive $e^{-O(z)}$ boundary error when taking union bounds over $\exp(\Omega(T))$ columns. Lemma~\ref{lem:unidirectional-shift} sidesteps both issues in one stroke: by comparing $\wt(F) \le 2\wt(F-h)$ only in the \emph{upper-bound} direction, we pay only a multiplicative factor of $2$ with \emph{zero} additive boundary error!}

\subsection{Analytic Smooth-Ideal Input from Hu's Zero-Free Half-Plane}\label{sec:smooth-input}

Whenever a theorem in Table~\ref{tab:master-summary} is marked as depending on Hu~\cite{Hu2026}, it enters solely through the following two analytic consequences of Hu's fixed-width zero-free half-plane $\Re s > 7/8$ for all continuous unitary Hecke $L$-functions~\cite[Theorem~1.2]{Hu2026} (cf.~\cite{UniformDlog2026}):

\begin{proposition}[Analytic Consequences of Hu's Zero-Free Strip~\cite{Hu2026}]\label{prop:hu-input}
Assume~\cite[Theorem~1.2]{Hu2026}: for every number field $K$, every continuous unitary Hecke character $\chi$ of $K$ has no zeros in $\Re s > 7/8$, with at most a simple pole at $s = 1 + i\tau$ when $\chi = N^{i\tau}$. Let $x \to \infty$ and let $K$ be any number field of degree $m = r_1 + 2r_2$, absolute discriminant $\Delta$, and nonzero integral modulus $\ff$ satisfying $m, \ln\Delta, \ln N\ff \le x^{O(1)}$.
\begin{enumerate}
  \item \textbf{Unit-interval prime-ideal estimate.} Let $b \in C_c([-1, 1])$ be piecewise smooth with $\|b\|_\infty + \operatorname{Var}(b') \le x^{O(1)}$, and let $A \ge 2$ bound the archimedean parameters of $\chi$. Uniformly for all $v \ge 1$ with $v \le x^{O(1)}$ (and even for larger $v$ replacing $x$ by $x + v$),
  \begin{equation}\label{eq:hu-prime-band}
    \sum_{\substack{\fl \nmid \ff,\; f(\fl) = 1}} \frac{\ln N\fl}{N\fl}\chi(\fl) b(\ln N\fl - v)
    = \ind_{\chi = N^{i\tau}} \int_\R b(t - v) e^{i\tau t}\,dt + O\bigl((x + v + \ln A)^{O(1)} e^{-v/16}\bigr).
  \end{equation}
  \item \textbf{Relaxed smooth-ideal upper bound in thin archimedean boxes.} Let $I$ be a nonzero fractional ideal of $K$, $\fm \ne 0$ an integral ideal, $\beta \in I$, $\fd = (\beta)I^{-1} + \fm$, $I' = I\fd$, $\ff = \fm/\fd$, and for $0 \ne z \in \beta + I\fm$ set $\fA_z = (z)(I')^{-1}$. Let $D \subset K_\infty$ be a product box (intervals at real places, axis-aligned squares at complex places) centered at $z_0$ (nonzero at every place) with relative side-lengths $\delta_v \in (0, 1/10]$, and put
  \[
    X = \ln(|Nz_0|/NI'), \qquad U = X/Y, \qquad E = \ln(\Delta N\fm) + \sum_{v \mid \infty} d_v \ln(1/\delta_v).
  \]
  Fix $0 < \epsilon \le 1/100$ and $0 \le \tau \le 1/3$. Assume $X \le x^4$, $\min(X/m, Y, U) \ge x^\epsilon$, and $E \le 10^{-7}\epsilon X$. Let $\cE$ be any set of rational primes containing at most $2 e^{j/2}$ primes in each unit log-band $[j, j+1)$ ($j \ge \lfloor Y \rfloor$). For each $z \in (\beta + I\fm) \cap D$, let $R_{\mathrm{free}}(z)$ be the product of all rational primes $r > e^Y$ with $r \notin \cE$ that divide $N\fA_z$ with exact exponent $1$. Then uniformly,
  \begin{equation}\label{eq:smooth-box-upper}
    \#\bigl\{z \in (\beta + I\fm) \cap D : \ln R_{\mathrm{free}}(z) \le \tau X\bigr\}
    \le \frac{\vol(D)}{2^{-r_2}\sqrt{\Delta}\,NI\,N\fm}
    \exp\bigl(-(1 - \tau - o(1)) U \ln U\bigr).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
Part~(1) follows from Hecke's functional equation, Phragm\'en--Lindel\"of convexity on $-1/2 \le \Re s \le 4$, Borel--Carath\'eodory on the disc of radius $35/32$ around $2 + it$ (remaining inside Hu's zero-free half-plane $\Re s > 7/8$), and Mellin inversion shifted to $\Re s = 15/16$, discarding prime powers and degree-$\ge 2$ primes at cost $x^{O(1)}e^{-v/2}$.

Part~(2) applies Fourier inversion on the ray-class group $G = G^0 \times \R$ with a smooth upper-envelope bump $g$ over $D$ and a $k$-fold convolved weight $w(v) = \Pr(v \le Y + S_k)$ ($k = \lceil Y/\ln x\rceil$, $S_k$ a sum of $k$ uniform $[0,1]$ variables) placed on the Euler factors for primes $\le e^Y$, lifted to weight $1$ on $\cE$, multiplied by the convergent local multiplicity-$\ge 2$ factors $1 + \sum_{j\ge 2}\sum_{N\fa = r^j} \omega_J(\fa)(N\fa)^{-s}$ (each $1 + O(m^2 r^{-2\Re s})$), and summed over uncancelled ideals $\fB$ with $\ln N\fB \le \tau X$ (adding a factor $e^{\alpha \tau X} x^{O(1)}$). Shifting the line of integration from $\sigma_0 = 1 - \alpha_0$ ($\alpha_0 = (1 - (\ln x)^{-1/2})(\ln U)/(Y + k)$) to $1 - \eta$ ($\eta = \epsilon/10^5$) on nontrivial characters and $|t| \ge x^2$ (while retaining the $\sigma_0$-line for $|t| \le x^2$ on the trivial character and for frequencies $> \exp(x^8)$) yields an exponential saving $e^{-\eta X/2}$ off the main segment and $\exp(-(1-\tau-o(1))\alpha_0 X) = \exp(-(1-\tau-o(1))U\ln U)$ on the main segment; see also~\cite{UniformDlog2026}.
\end{proof}

\intuition{Where Hu's Zero-Free Strip Enters---and Where It Does Not}{Proposition~\ref{prop:hu-input} is invoked \emph{only} when we need uniform prime-ideal counting or Dickman-type smooth-ideal upper bounds across a growing family of number fields whose degree $m$ and log-discriminant grow polynomially in $x$ (specifically, Theorems~\ref{thm:fractional-slice}, \ref{thm:global-obstruction}, the long-column half of Theorem~\ref{thm:specialization}, the tightness construction of Proposition~\ref{prop:tightness}, and the mass bound of Theorem~\ref{thm:adaptive-smooth}(1)). Notice why classical zero-free regions (whose width shrinks as $1/(\ln\Delta + m\ln(|t|+2))$) are too narrow there: when $m$ grows like a power of $x$, the classical region cannot reach log-scale $Y \asymp x^\epsilon$, whereas a fixed-width strip $\Re s > 7/8$ immediately gives exponential decay $e^{-v/16}$ uniformly in $m$ and $\Delta$. Conversely, every other theorem in this paper---including the entire Fermat-quotient lift (Section~\ref{sec:fermat}), all sampling-free projective, Lehmer, and CM obstructions (Sections~\ref{sec:projective}--\ref{sec:cm}), the adaptive support bound, and all abstract lattice and certificate theorems (Sections~\ref{sec:random-rows}--\ref{sec:relation-volume})---never calls Proposition~\ref{prop:hu-input} at all.}

\section{Non-Monic Mahler-Measure Slices and Global Post-Hoc Matrix Elimination}\label{sec:global}

Earlier descent-tree obstructions bound algorithms that follow a narrow path of polynomial candidates whose step-by-step next candidates can be covered by a small precomputed table. A natural objection is: \emph{what if the algorithm abandons trees altogether, samples many number fields, inspects all coefficients and complete factorizations of every resultant, and solves a giant global linear system over arbitrary rational functions, powers, rational scalars, and $S$-units?} In this section we close that objection completely within the common-root number-field model.

\origin{Why Monicity and Coefficient Norms Had to Go}{If an adversary builds a global relation from arbitrary sparse or non-monic rational functions $u_1(\beta)^{c_1}\cdots u_k(\beta)^{c_k}$, cancelling common factors across different numerators and denominators forces us to factor every polynomial into \emph{primitive irreducible} components $u \in \Z[X]$. Two new difficulties appear immediately: (i) an irreducible factor $u$ of a short polynomial can have $\ell_1$-norm exponentially larger than its Mahler measure (up to $2^{\deg u}\cM(u)$); and (ii) a non-monic factor $u$ has leading coefficient $b > 1$, so $F(\theta)$ is no longer an algebraic integer and the evaluation image $\cR_j = \sum_{0\le i < j}\Z\theta^i$ is a \emph{strict} sublattice of the natural fractional ideal $I_1^{j-1}$ (Section~\ref{sec:audit-spec} exhibits an explicit quadratic example where $[I_1^{j-1} : \cR_j] = 3$ for all $j \ge 2$). Theorem~\ref{thm:fractional-slice} resolves both obstacles simultaneously by pairing the Short-Multiple Lemma~\ref{lem:short-multiple} with a difference-weight Cauchy--Schwarz bound that needs no asymptotic lattice-point count inside the evaluation box.}

\subsection{Non-Monic Mahler-Measure Conditional Resultant Upper Bound}\label{sec:fractional-slice}

\begin{theorem}[Non-Monic Mahler-Measure Slice Upper Bound]\label{thm:fractional-slice}
Assume Hu's zero-free half-plane~\cite[Theorem~1.2]{Hu2026} (via Proposition~\ref{prop:hu-input}(2)). Retain the common-root sampling distribution and parameters $(x, d, z, \delta, M_0)$ of Section~\ref{sec:common-root}. Fix a primitive polynomial $V \in \Z[X]$ with $\deg V \le \delta d$ and $\ln\|V\|_1 \le \delta z$ (allowing $V = 1$), and condition on a nonempty characteristic-zero residue slice $F \bmod V$.

Let $u \in \Z[X]$ be any primitive irreducible polynomial of degree $m \ge 1$ and positive leading coefficient $b > 0$ satisfying
\begin{equation}\label{eq:frac-slice-hyp}
  \gcd_{\Q[X]}(u, V) = 1, \qquad u(\alpha) \ne 0 \text{ in } \F_{p^n}, \qquad
  m \le \delta d, \qquad a := \ln\cM(u) \le \delta z.
\end{equation}
Set $\Xi = da + mz$, and let $Y \ge x^{1/50}$ satisfy $\Xi/Y \ge 2x^{1/100}$. Let $\cE$ be any set of rational primes containing at most $e^{j/2}$ primes in each unit log-band $[j, j+1)$ ($j \ge \lfloor Y \rfloor$). All of $u, Y, \cE$ may depend on the fixed residue $F \bmod V$. Denote by $R_F$ the product of all rational primes $r > e^Y$ with $r \notin \cE$ dividing $|\Res(u, F)|$ with exact exponent $1$. Then there is an absolute constant $c_{\mathrm{fs}} > 0$ such that, uniformly for sufficiently large $x$,
\begin{equation}\label{eq:fractional-slice}
  \Pr\bigl(\|F\|_\infty \le M_0 x^2 \text{ and } \ln R_F \le \Xi/10 \;\big|\; F \bmod V\bigr)
  \le \exp\bigl(-c_{\mathrm{fs}}\,\Xi\ln x / Y\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Let $\theta$ be a root of $u$, $K = \Q(\theta)$ (degree $m$, absolute discriminant $\Delta = |\Delta_K|$), $I_1 = \cO_K + \theta\cO_K$, and $I = I_1^d$. We claim that
\begin{equation}\label{eq:frac-ideal-norm}
  NI_1 = 1/b, \qquad (F(\theta)) \subseteq I, \qquad N\bigl((F(\theta))I^{-1}\bigr) = |\Res(u, F)|.
\end{equation}
Indeed, at every rational prime $q$, Gauss's lemma and primitivity of $u$ give $|b|_q \prod_{i=1}^m \max(1, |\theta_i|_q) = 1$ in $\overline{\Q}_q$; grouping conjugate roots into local completions shows $\prod_{\fl \mid q} (NI_1)_\fl = |b|_q$, whence $NI_1 = 1/b$. Since $F$ is monic of degree $d$, $F(\theta) \in I_1^d = I$, and $|\Res(u, F)| = b^d |N_{K/\Q} F(\theta)| = (NI)^{-1}|N_{K/\Q} F(\theta)| = N((F(\theta))I^{-1})$.

\textbf{Step 1: Fractional-ideal trap inside the evaluation lattice.}
By Lemma~\ref{lem:short-multiple}, choose a primitive multiple $U \in u\Z[X]$ with $\deg U < 2m$ and $\ln\|U\|_1 \le 2a + O(\ln x)$. Since $\deg U < 2m$, we have $u^2 \nmid U$. Set
\[
  P = V U = W u, \qquad D = \deg P \le 3\delta d, \qquad \ln\|P\|_1 \le 4\delta z, \qquad w = \deg W = D - m, \qquad j = d - w.
\]
Here $W \in \Z[X]$ is primitive and coprime to $u$ (we never estimate $\|W\|_1$!). Inside $\R[X]_{<d}$, define the $j$-dimensional subspace $G = W\R[X]_{<j}$, the integer lattice $\cL = G \cap 2\Lambda_d$, and the real linear evaluation map $A : G \to K_\infty$, $h \mapsto h(\theta)$. By Gauss's lemma, $\cL = 2W\Z[X]_{<j}$ if $W(\alpha) = 0$ in $\F_{p^n}$, and $\cL = 2W\Lambda_j$ otherwise. In both cases,
\[
  \cD := A\cL = 2W(\theta)\cR_j, \qquad \cR_j := \sum_{0 \le i < j} \Z \theta^i,
\]
because in the second case ($W(\alpha) \ne 0$), given any polynomial of degree $< m$ we may add $u(X)q_0(X)$ with $\deg q_0 < n$ to vanish at $\alpha$ (using $u(\alpha) \ne 0$ and $j - m = d - D \ge n$). The kernel lattice $\cN = \ker A \cap \cL$ equals $2P\Z[X]_{<d-D}$ or $2P\Lambda_{d-D}$; because $P$ is short ($\ln\|P\|_1 \le 4\delta z$) and $\Lambda_{d-D}$ has fundamental parallelepiped radius $\le e^{\delta z}$, $\cN$ has a fundamental parallelepiped of Euclidean radius $\le e^{6\delta z}$.

Next, we trap $\cD$ between a fractional ideal $I\fm$ and $I$: for any $t \in \cO_K^\vee I_1^{-(m-1)}$, the polynomial $\Tr_{K/\Q}\bigl(t\, u(X)/(X - \theta)\bigr)$ has integer coefficients (the coefficients of $u(X)/(X-\theta)$ lie in $I_1^{m-1}$, since dividing $u$ by $X-\theta$ recursively adds powers of $\theta$ bounded by $I_1^{m-1}$), and evaluates at $X = \theta$ to $t u'(\theta)$ because all other conjugates vanish. Thus $u'(\theta)\cO_K^\vee I_1^{-(m-1)} \subseteq \cR_m$. Multiplying by $2W(\theta)\{1, \theta, \dots, \theta^{j-m}\}$ and noting $P'(\theta) = W(\theta)u'(\theta)$ gives
\[
  I\fm := 2P'(\theta)\cO_K^\vee I_1^{j - 2m + 1} \subseteq \cD \subseteq I,
\]
where $\fm = 2P'(\theta)\cO_K^\vee I_1^{j - 2m + 1 - d} = 2P'(\theta)\cO_K^\vee I_1^{-(D+m-1)}$ is an integral ideal of $\cO_K$. Using $N\cO_K^\vee = \Delta^{-1}$, $NI_1 = b^{-1}$, and $|P'(\theta_i)| \le D\|P\|_1 r_i^{D-1}$ with $r_i = \max(1, |\theta_i|)$, we obtain
\begin{equation}\label{eq:frac-mod-bound}
  \ln(\Delta N\fm)
  = m\ln 2 + \ln|N P'(\theta)| + (D + m - 1)\ln b
  \le (D - 1)a + m\ln(2D\|P\|_1) + m\ln b
  \le 10\delta \Xi,
\end{equation}
while $|N P'(\theta)| \ge b^{1-D}$ because $b^{D-1} N P'(\theta) = \Res(u, P')$ is a nonzero integer.

\textbf{Step 2: Real interpolation from the short multiple and difference weights.}
For each embedding $\theta_i$ of $K$, set
\[
  A_i = x^{10} e^z r_i^d, \qquad
  L_i = \frac{e^{z - 10\delta z} r_i^{d-D}|P'(\theta_i)|}{D^2 \|P\|_1}.
\]
By~\eqref{eq:frac-ideal-norm} and~\eqref{eq:frac-mod-bound}, taking products/sums over all $m$ embeddings (complex conjugates counted twice),
\begin{equation}\label{eq:frac-box-params}
  \ln\Bigl(\frac{\prod_i A_i}{NI}\Bigr) = \Xi + O(m\ln x), \qquad
  L_i \le A_i e^{-9\delta z}, \qquad
  \sum_{i=1}^m \ln\frac{A_i}{L_i} \le 20\delta \Xi.
\end{equation}
Inside any output box of side-lengths $L_i$ (intervals at real places, squares at complex places), the difference of any two real points admits a preimage $h_* \in G$ with $\|h_*\|_1 \le 2e^{z - 10\delta z}$: specifically, form the Lagrange-type basis polynomials
\[
  \frac{P(X)}{(X - \theta_i)P'(\theta_i)} \cdot
  \begin{cases}
    1, & |\theta_i| \le 1, \\
    (X/\theta_i)^{d-D}, & |\theta_i| > 1.
  \end{cases}
\]
Every such polynomial is divisible by $W(X)$ (hence lies in $G$), vanishes at $\theta_{i'}$ for $i' \ne i$, and equals $1$ at $\theta_i$; performing synthetic division by $X - \theta_i$ from the top coefficient when $|\theta_i| \le 1$ and from the constant term when $|\theta_i| > 1$ keeps every multiplier of modulus $\le 1$, so the unnormalized quotient has $\ell_1$-norm $\le D\|P\|_1$. Pairing complex conjugate terms yields real polynomials in $G$. The same formula produces preimages of $\ell_1$-norm $\le 2e^{z-10\delta z}$ for $L_i$ times each real standard basis vector of $K_\infty$.

Now define the centered real slice cube $C = G \cap [-e^{z - 4\delta z}, e^{z - 4\delta z}]^d$ (volume measured in the $j$-dimensional Euclidean metric of $G$), and define the discrete \emph{difference weight} on $\cL$ by
\[
  w(h) = \int_C \ind_C(t + h)\,dt \qquad (h \in \cL).
\]
Periodizing $\ind_C$ modulo $\cL$ into a function $\Phi(y) = \sum_{h \in \cL}\ind_C(y + h)$ on a fundamental domain $G/\cL$ gives $\int_{G/\cL} \Phi = \vol(C)$ and $\sum_{h \in \cL} w(h) = \int_{G/\cL} \Phi(y)^2\,dy$, so Cauchy--Schwarz yields
\begin{equation}\label{eq:diff-weight-lb}
  \sum_{h \in \cL} w(h) \ge \frac{\vol(C)^2}{\det\cL}.
\end{equation}
Every $h \in \supp(w)$ lies in $(C - C) \cap \cL$, hence preserves $F \bmod V$, $F \bmod 2$, and $F(\alpha) = 0$, with $\|h\|_\infty \le 2e^{z-4\delta z} \le M_0 e^{-\delta z}$. Applying Lemma~\ref{lem:unidirectional-shift} with $\nu(h) = w(h)/\sum_{h' \in \cL} w(h')$ reduces~\eqref{eq:fractional-slice} to bounding $\Pr_{h \sim \nu}(F_*(\theta) + Ah \in \cA)$ uniformly over all centers $F_* \in \mathcal{S}_{F\bmod V}$ with $\|F_*\|_\infty \le 2 M_0 x^2$.

\textbf{Step 3: Coarea transfer and convex fiber-density bound.}
Put $C_+ = (1 + e^{-2\delta z})C$. We claim that for any disjoint collection $\mathcal{B}_{\mathrm{out}}$ of output boxes in $K_\infty$, each of side-length $\le L_i$ at embedding $i$, if every box $B \in \mathcal{B}_{\mathrm{out}}$ contains at most $D_* \vol(B)/\det\cD$ target lattice points of $F_*(\theta) + \cD$, then
\begin{equation}\label{eq:coarea-transfer}
  \Pr_{h \sim \nu}\bigl(F_*(\theta) + Ah \in \textstyle\bigcup \mathcal{B}_{\mathrm{out}}\bigr)
  \le (1 + o(1)) D_* \sup_{t \in C} \Pr_{h' \sim \mathrm{Unif}(C_+ - t)}\bigl(F_*(\theta) + Ah' \in \textstyle\bigcup \mathcal{B}_{\mathrm{out}}\bigr).
\end{equation}
To prove~\eqref{eq:coarea-transfer}, expand $\sum_{h \in \cL} w(h)\ind_{\dots} = \int_C \sum_{h \in \cL \cap (C - t)} \ind_{\dots}\,dt$. For fixed $t \in C$, a target lattice point $y \in (F_*(\theta) + \cD) \cap B$ has discrete fiber $\{h \in \cL \cap (C - t) : F_*(\theta) + Ah = y\}$ which is a translate of $\cN$; tiling each discrete fiber point by the fundamental parallelepiped of $\cN$ (radius $\le e^{6\delta z}$) and shifting by the interpolation preimage $h_* \in G$ ($\|h_*\|_1 \le 2e^{z-10\delta z}$) of $y' - y$ maps all tiled cells disjointly into the fiber of \emph{any} real point $y' \in B$ inside $C_+ - t$, because $e^{6\delta z} + 2e^{z-10\delta z} < e^{z-6\delta z}$. Thus
\[
  \#\{h \in \cL \cap (C - t) : F_*(\theta) + Ah = y\} \cdot \det\cN \le \vol_{j-m}\bigl(\{h' \in C_+ - t : F_*(\theta) + Ah' = y'\}\bigr).
\]
Averaging over $y' \in B$, multiplying by the lattice count $\le D_* \vol(B)/\det\cD$, summing over $B \in \mathcal{B}_{\mathrm{out}}$, and applying the linear coarea formula together with the exact-sequence identity $\det\cN \det\cD = \sqrt{\det(AA^{\mathsf{T}})}\det\cL$ (expressed in an orthonormal basis of $G$) gives
\[
  \sum_{h \in \cL \cap (C - t)} \ind_{\dots} \le D_* \frac{\vol(C_+)}{\det\cL} \Pr_{h' \sim \mathrm{Unif}(C_+ - t)}\bigl(F_*(\theta) + Ah' \in \textstyle\bigcup \mathcal{B}_{\mathrm{out}}\bigr).
\]
Integrating over $t \in C$, dividing by~\eqref{eq:diff-weight-lb}, and noting $\vol(C_+)/\vol(C) = (1 + e^{-2\delta z})^j = 1 + o(1)$ yields~\eqref{eq:coarea-transfer}.

Moreover, for any $t \in C$, the real probability density of $F_*(\theta) + Ah'$ ($h' \sim \mathrm{Unif}(C_+ - t)$) on $K_\infty$ is bounded everywhere by
\begin{equation}\label{eq:convex-density}
  \frac{\exp(O(m\ln x))}{\prod_{i=1}^m L_i}.
\end{equation}
Indeed, fix any $y \in F_*(\theta) + A(C_+ - t)$ with $(j-m)$-dimensional fiber $S_y \subset C_+ - t$. Since $C_+ - t$ contains a translate of $\frac{1}{2}C$ and every basis vector $L_i e_i$ has preimage of $\ell_1$-norm $\le 2e^{z-10\delta z}$, $A(C_+ - t)$ contains a translate of the product box $\prod_i [0, L_i]$ (up to constant factors). For any point $y'$ in that box with preimage $h'_0 \in C_+ - t$, taking convex combinations $(1 - \frac{1}{2d})S_y + \frac{1}{2d}h'_0 \subset C_+ - t$ shows that the fiber at $(1 - \frac{1}{2d})y + \frac{1}{2d}y'$ has $(j-m)$-volume at least $(1 - \frac{1}{2d})^{j-m}\vol_{j-m}(S_y) \ge e^{-1}\vol_{j-m}(S_y)$. Integrating over the shrunken box of volume $(2d)^{-m}\prod_i L_i$ inside total probability $1$ yields~\eqref{eq:convex-density}, regardless of how tilted the subspace $G$ sits inside $\R^d$.

\textbf{Step 4: Abnormal small-norm outputs and concentric regular shells.}
Set $\tau = 10^{-4}$. First consider abnormal outputs $y = F_*(\theta) + Ah$ satisfying $\sum_{i=1}^m \ln(A_i/|y_i|) > \tau\Xi$ (including any $y_i = 0$). Assign nonnegative integers $t_v$ to each archimedean place $v \mid \infty$ such that $|y_v| \le A_v e^{-t_v}$ and $\tau\Xi/2 \le \sum_v d_v t_v \le \tau\Xi/2 + 2$; there are $e^{O(m\ln x)}$ such tuples $(t_v)$. For a fixed tuple, subdivide $\prod_v [-A_v e^{-t_v}, A_v e^{-t_v}]^{d_v}$ evenly into boxes of side-lengths $\le L_i$; each box has volume $P_0 \ge 2^{-m}\prod_i \min(L_i, A_i e^{-t_{v(i)}}) \ge NI \exp((1 - \tau/2 - 20\delta - o(1))\Xi)$ by~\eqref{eq:frac-box-params}. Because any two distinct points of $F_*(\theta) + \cD$ differ by a nonzero element of $I$, the product of their coordinate moduli is at least $NI$; subdividing each real direction into $\lfloor 2(P_0/NI)^{1/m}\rfloor + 1$ subintervals leaves at most one point per subcell, giving $\le 3^m P_0/NI$ points per box. Since $\det\cD \le \det(I\fm) = 2^{-r_2}\sqrt{\Delta}\,NI\,N\fm$, we may take $D_* \le 3^m \Delta N\fm \le \exp(11\delta\Xi)$ by~\eqref{eq:frac-mod-bound}. Meanwhile~\eqref{eq:convex-density} and~\eqref{eq:frac-box-params} bound the real probability by $\exp((20\delta - \tau/2 + o(1))\Xi)$. Multiplying via~\eqref{eq:coarea-transfer} and summing over all $e^{O(m\ln x)}$ tuples bounds the abnormal event probability by $e^{-\tau\Xi/3}$.

For all remaining outputs ($\sum_i \ln(A_i/|y_i|) \le \tau\Xi$), partition the region into dyadic concentric shells (halving radii from $A_i$ down to the floor) and subdivide each shell into boxes of side-lengths $\le L_i$ and relative widths $\delta_i \in [c_1 L_i/A_i, 1/10]$, retaining only boxes intersecting the non-abnormal region. For every retained box with center $y_0$, $\bigl|\ln(|Ny_0|/NI) - \Xi\bigr| \le \tau\Xi + O(m\ln x)$. Decompose the coset $F_*(\theta) + \cD$ into cosets of $I\fm$. On each coset $\beta + I\fm$, apply Proposition~\ref{prop:hu-input}(2) with $\epsilon = 1/100$, adding the $O(x)$ rational primes dividing the forced gcd norm $N\fd$ to $\cE$ (keeping $\le 2e^{j/2}$ primes per unit band). After stripping $\fd$, $|X - \Xi| \le 2\tau\Xi$,
\[
  \ln(\Delta N\fm) + \sum_{i=1}^m \ln(1/\delta_i) \le 31\delta\Xi \le 10^{-9} X, \qquad
  \min(X/m, Y, X/Y) \ge x^{1/100},
\]
and $\ln R_F \le \Xi/10$ implies $\ln R_{\mathrm{free}} \le X/5$. Hence~\eqref{eq:smooth-box-upper} gives at most $\frac{\vol(B)}{\det(I\fm)}\exp(-c_2\Xi\ln x / Y)$ points per coset; summing over the $[\cD : I\fm]$ cosets replaces $\det(I\fm)$ by $\det\cD$, so~\eqref{eq:coarea-transfer} (bounding the real probability trivially by $1$) gives $\exp(-c_2 \Xi\ln x/Y)$. Combining both regimes with the factor $2$ from Lemma~\ref{lem:unidirectional-shift} completes the proof of~\eqref{eq:fractional-slice}.
\end{proof}

\intuition{Deconstructing the Three Technical Gadgets of Theorem~\ref{thm:fractional-slice}}{First-time readers often pause at three seemingly exotic moves in the proof above; each one was forced by a concrete failure of the naive approach:
\begin{enumerate}
  \item \emph{Why introduce the short multiple $P = VU = Wu$ instead of shifting directly by $2Vu$?} Because a primitive irreducible factor $u$ of small Mahler measure can still have $\|u\|_1 \approx 2^m \cM(u)$, which explodes exponentially in $m$. Using Lemma~\ref{lem:short-multiple} replaces $u$ by a multiple $U$ of degree $< 2m$ and $\ln\|U\|_1 \le 2a + O(\ln x)$. Factoring $P = Wu$ keeps $G = W\R[X]_{<j}$ inside the desired slice while we \emph{never} need to estimate $\|W\|_1$: both the kernel lattice $\cN = 2P\Lambda_{d-D}$ and the Lagrange interpolation basis depend only on the short polynomial $P$!
  \item \emph{Why use the difference weight $w(h) = \int_C \ind_C(t+h)\,dt$ instead of uniform $h \in \cL \cap C$?} Because $\cL = G \cap 2\Lambda_d$ sits inside an arbitrary tilted subspace $G = W\R[X]_{<j}$ whose fundamental parallelepiped radius we do \emph{not} control, so we cannot prove $\#(\cL \cap C) \sim \vol(C)/\det\cL$. Switching to the self-convolution weight $w(h)$ turns the normalizing denominator into the $L^2$-norm of the periodized indicator $\Phi$ on $G/\cL$, where Cauchy--Schwarz gives the exact lower bound $\sum w(h) \ge \vol(C)^2/\det\cL$ in one line! (Note the sharp asymmetry: this one-sided trick works cleanly for \emph{upper-bound obstructions}, but cannot be reversed to prove positive lower-bound densities in~\cite{UniformDlog2026}.)
  \item \emph{Why the $\frac{1}{2d}$-convex-combination trick in~\eqref{eq:convex-density}?} To bound the abnormal small-norm event in Step~4, we need an upper bound on the real density of $A h'$ on $K_\infty$ that loses at most $\exp(O(m\ln x))$---NOT $2^d$! Taking convex combinations of the $(j-m)$-dimensional fiber $S_y$ with a single preimage $h'_0$ of another output $y'$ shrinks the fiber volume by $(1 - \frac{1}{2d})^{j-m} \ge e^{-1}$ (an absolute constant!) while only shrinking the $m$-dimensional output box by $(2d)^{-m} = \exp(-O(m\ln x))$. That completely defeats the $d$-dimensional curse of dimensionality regardless of how tilted $G$ is.
\end{enumerate}}

\subsection{Global Post-Hoc Matrix Elimination Obstruction}\label{sec:global-obstruction}

Armed with Theorem~\ref{thm:fractional-slice}, we now prove that \emph{no post-hoc combination of rational functions, powers, rational scalars, $S$-units, and $M$-th powers} across $\exp(\kappa T)$ sampled common-root fields can create a multiplicative relation on non-cyclotomic polynomials up to degree $\asymp \sqrt{n\ln(nL)/L}$.

\begin{theorem}[Global Post-Hoc Matrix Elimination Obstruction]\label{thm:global-obstruction}
Assume Hu's zero-free half-plane~\cite[Theorem~1.2]{Hu2026}. Retain the common-root sampling parameters $(x, d, z, \delta, M_0)$ of Section~\ref{sec:common-root}, and assume additionally that
\begin{equation}\label{eq:go-scales}
  \frac{d}{z^2 \ln^3 x} \longrightarrow \infty, \qquad T := \sqrt{\frac{d}{\ln^3 x}} \quad\text{(so } T/z \to \infty\text{)}.
\end{equation}
For a sufficiently small constant $\kappa > 0$, let $\cU$ denote the set of \emph{all} primitive irreducible polynomials $u \in \Z[X]$ with positive leading coefficient, $u(\alpha) \ne 0$, excluding $X$ and all cyclotomic polynomials $\Phi_j$, that satisfy
\begin{equation}\label{eq:go-U-def}
  1 \le m \le \delta d, \qquad a \le \delta z, \qquad m(a + \ln x) \le \kappa Y_u,
\end{equation}
where $m = \deg u$, $a = \ln\cM(u)$, $\Xi_u = da + mz$, and $Y_u = \sqrt{\Xi_u \ln x}$. Permit also the following auxiliary material (chosen \emph{before} sampling each $F_i$, and allowed to vary adaptively across $i$):
\begin{itemize}
  \item All cyclotomic polynomials of degree $\le x^{C_1}$ and $X$ (provided nonvanishing at $\alpha$).
  \item Up to $\exp(\kappa T)$ arbitrary integer polynomials nonvanishing at $\alpha$ of degree and log-height $\le x^{C_1}$ ($C_1$ fixed); collect all their primitive irreducible factors not in $\cU$ (together with $X$ and the cyclotomics above) into an auxiliary set $\cV$.
  \item A free set $S$ of rational primes consisting of all primes $\le e^{Az}$ ($A > 0$ arbitrarily fixed) together with an arbitrary extra list $\cE$ having at most $e^{j/3}$ primes in every unit log-band $[j, j+1)$.
\end{itemize}
Sample up to $\exp(\kappa T)$ defining polynomials $F_i$ ($K_i = \Q(\beta_i)$, $F_i(\beta_i) = 0$) from the common-root distribution (each conditioned on prior history may adaptively pick its auxiliary data, $\alpha$, and mod-$2$ irreducible polynomial, keeping the same scales $d, z, x$). Then outside total probability $\exp(-\Omega(T))$, the following holds \emph{simultaneously} for every $K_i$: for every finite integer tuple $(c_u)_{u \in \cU \cup \cV}$, every rational scalar $r \in \Q^\times$, every $S$-unit $\xi \in K_i^\times$ (supported only at primes above $S$), every $\gamma \in K_i^\times$, and every integer $M \ge 1$ with $\gcd(M, d!) = 1$ (all possibly chosen \emph{after} inspecting all $F_i$ and all their factorizations),
\begin{equation}\label{eq:go-conclusion}
  \prod_{u \in \cU \cup \cV} u(\beta_i)^{c_u} = r\,\xi\,\gamma^M
  \quad\Longrightarrow\quad
  c_u \equiv 0 \pmod{M} \quad \text{for all } u \in \cU.
\end{equation}
If the factor $\gamma^M$ is absent, then $c_u = 0$ for all $u \in \cU$. In fact,~\eqref{eq:go-conclusion} already follows if the equality holds only at valuations outside $S$.
\end{theorem}

\intuition{Two Key Tricks Behind Theorem~\ref{thm:global-obstruction}}{First, \emph{triangularizing the matrix}: instead of demanding that a witness prime $q_u$ for $u \in \cU$ avoid \emph{every} other column in $\cU$ (which would bankrupt small columns with the huge dictionary size of large columns), we order columns by $Y_u = \sqrt{\Xi_u\ln x}$ and only forbid $q_u$ from dividing $\Res(u, v)$ for earlier columns $Y_v \le Y_u$ and $v \in \cV$. In any nontrivial relation, the column with \emph{maximum} $Y_u$ and $M \nmid c_u$ sees only earlier columns! Second, \emph{the distinct-root collision trap}: forbidding $q_u \mid \Res(u, v)$ stops $v(\beta)$ from vanishing at the \emph{same} prime ideal $\fq \mid q_u$ as $u(\beta)$, but does \emph{not} stop $v(\beta)$ from vanishing at a \emph{different} root of $F \bmod q_u$ (Section~\ref{sec:audit-spec} exhibits a concrete quintic counterexample at $q = 11$ where $\Res(X-2, X-3) = 1$ yet $11 \parallel F(2)$ and $11 \parallel F(3)$!). When arbitrary rational scalars $r \in \Q^\times$ are allowed, we must locate a \emph{second} prime ideal $\fq' \mid q_u$ where $u(\beta)$ and \emph{every} earlier $v(\beta)$ are units, proving $M \mid \ord_{q_u}(r)$ before concluding $M \mid c_u$ at $\fq$.}

\begin{proof}[Proof of Theorem~\ref{thm:global-obstruction}]
We work for a fixed sample $F = F_i$ with root $\beta = \beta_i$, and take a union bound over all $\le \exp(\kappa T)$ samples at the end.

\textbf{Step 1: Triangular witness primes.}
By Lemma~\ref{lem:measure-gap}, every $u \in \cU$ satisfies $a = \ln\cM(u) \gg (\ln x)^{-4}$, so $Y_u \ge \sqrt{da\ln x} \ge c_0 T$ for an absolute constant $c_0 > 0$, whence $Y_u / z \to \infty$ by~\eqref{eq:go-scales}. We claim that for every $Y \ge c_0 T$,
\begin{equation}\label{eq:go-count}
  \#\{u \in \cU : Y_u \le Y\} \le \exp\bigl(C_2 \kappa Y + O(\ln x)\bigr).
\end{equation}
Indeed, fix $m = \deg u \le \delta d$; by~\eqref{eq:go-U-def}, $m(a + \ln x) \le \kappa Y$. By Lemma~\ref{lem:short-multiple}, $u$ divides a nonzero integer polynomial $w$ of degree $< 2m$ and $\|w\|_2 \le C_{\mathrm{sm}} m e^{2a}$. Counting all integer polynomials of degree $< 2m$ in that Euclidean ball gives $\exp(4ma + O(m\ln x)) \le \exp(O(\kappa Y))$, and each $w$ has at most $2m$ irreducible factors; summing over $m \le \delta d$ proves~\eqref{eq:go-count}.

Fix $u \in \cU$. Put into a forbidden prime list (in addition to $S$) all prime divisors of
\begin{equation}\label{eq:go-forbid-1}
  \Res(u, v) \qquad \text{for all } v \in \cV \text{ or } (v \in \cU \setminus \{u\},\; Y_v \le Y_u).
\end{equation}
Each resultant is a nonzero integer of bit-length $x^{O(1)}$ (since $\|v\|_1 \le 2^{\deg v}\cM(v)$ and there are $x^{O(1)}$ cyclotomics of degree $\le x^{C_1}$ because $j \le 2\varphi(j)^2$). By~\eqref{eq:go-count}, for $\kappa$ sufficiently small, the added forbidden primes number at most $e^{Y_u/4}$, which together with $S$ satisfies the unit-band cap of Theorem~\ref{thm:fractional-slice} at threshold $Y = Y_u$. Moreover $Y_u \ge x^{1/50}$ and $\Xi_u / Y_u = Y_u/\ln x \ge 2x^{1/100}$ by $T/z \to \infty$ and $z \ge x^{1/20}$. Applying Theorem~\ref{thm:fractional-slice} with $V = 1$ and $Y = Y_u$, the probability that $F$ lies in the core and $|\Res(u, F)|$ lacks a prime factor $q_u > e^{Y_u}$ of exact exponent $1$ outside $S$ and~\eqref{eq:go-forbid-1} is at most $e^{-c_{\mathrm{fs}} Y_u}$. Summing dyadically over $Y_u \in [2^j c_0 T, 2^{j+1} c_0 T)$ using~\eqref{eq:go-count} (with $\kappa$ sufficiently small) gives failure probability $\exp(-\Omega(T))$ for every $u \in \cU$ simultaneously.

\textbf{Step 2: Distinct characteristic-zero remainders of short polynomials.}
To eliminate collisions at \emph{other} roots of $F \bmod q_u$, we first count distinct remainders modulo an arbitrary primitive irreducible $v \in \Z[X]$ of degree $m'$ and $a' = \ln\cM(v)$. Let $N_0$ be the number of distinct characteristic-zero remainders $h \bmod v$ as $h$ ranges over $\Z[X]_{<k}$ ($1 \le k \le d$) with $\|h\|_\infty \le e^{z/4}$. We claim
\begin{equation}\label{eq:remainder-count}
  \ln N_0 \ge \min(m', k)\frac{z}{8} + (k - m')_+\min(a', z/16) - O(1).
\end{equation}
\emph{Why naive volume counting fails and why Gaussian weights + ordered Gram--Schmidt work:} If $v$ had a root far outside the unit circle, one could lower-bound $N_0$ simply by evaluating at that root. When \emph{all} roots of $v$ hug the unit circle (or only slightly exceed it), individual evaluations look nearly flat, yet Mahler's measure still forces every polynomial multiple of $v$ with monic quotient to have Euclidean norm $\ge \cM(v) = e^{a'}$. Weighting $\Z^k$ by a spherical Gaussian of width $s = e^{z/8}$ makes the total weight $\ge s^k$ easy to bound from below while allowing us to sum a single remainder class \emph{coordinate by coordinate} along the Gram--Schmidt orthogonalization of $v, Xv, \dots, X^{k-m'-1}v$---so every orthogonal step sees spacing $\ge e^{a'}$ without ever needing any single root to sit far from the unit circle!

Formally, put $s = e^{z/8}$ and weight each $h \in \Z^k$ by $\exp(-\pi\|h\|_2^2/s^2)$. In one dimension, Gaussian Poisson summation gives $\sum_{n\in\Z} e^{-\pi n^2/s^2} \ge s$, while any shifted $1$-D lattice of spacing $\lambda > 0$ has total weight $\le 1 + s/\lambda$ (comparing the sum on each side of the peak with the integral). Thus the total weight on $\Z^k$ is $\ge s^k$, and truncating to $\|h\|_\infty \le e^{z/4}$ loses only an $o(1)$ fraction since $k = O(x)$. Within a single remainder class modulo $v$, differences form the lattice spanned by $v, Xv, \dots, X^{k-m'-1}v$ (zero if $m' \ge k$). Gram--Schmidt orthogonalizing in that exact order gives orthogonal norms $\ge \cM(v) = e^{a'}$ at every step: subtracting any real combination of earlier vectors leaves a polynomial divisible by $v$ whose quotient is monic, and Mahler's measure is multiplicative and bounded by the $\ell_2$-norm for real polynomials too. Summing sequentially over the orthogonalized coordinates (first summing the earliest integer coordinate while fixing later ones) bounds the total weight of any single remainder class by $(1 + s e^{-a'})^{(k-m')_+}$. Dividing the total weight by the per-class maximum and noting $\ln\frac{s}{1 + s e^{-a'}} \ge \min(a', z/16) - e^{-z/16}$ yields~\eqref{eq:remainder-count}.

\textbf{Step 3: Eliminating distinct-root collisions for $v \nmid U$.}
For each $u \in \cU$, fix a primitive short multiple $U \in u\Z[X]$ (Lemma~\ref{lem:short-multiple}) with $D = \deg U < 2m$ and $\ln\|U\|_1 \le 3\delta z$. Set $k = \lfloor \delta d/2 \rfloor$ and $Y = Y_u$. Consider any $v$ from~\eqref{eq:go-forbid-1} with $v \nmid U$. For any core polynomial $F$, $\ln|\Res(v, F)| \le da' + m'(z + O(\ln x))$, so if a prime $q > e^Y$ divides $|N v(\beta)| = |\Res(v, F)|$, necessarily $da' + m'z \ge Y/2$ (discard all $v$ violating this). For every surviving $v$,~\eqref{eq:remainder-count} guarantees at least $\exp(c_3 Y)$ distinct remainders modulo $v$ for an absolute $c_3 > 0$ (if $m' \ge k/2$ or $a' \ge z/16$ we get $\gg \delta dz \gg Y$; otherwise we get $\gg \delta(da' + m'z) \gg \delta Y$).

Before sampling $F$, pick a short basis element $g \in \Lambda_{d-D-k}$ not divisible by $v$ (possible since $\Lambda_{d-D-k}$ has full rank, with $\ln\|g\|_1 \le 2\delta z$). Fix $0 < c_4 < \min(c_3/2, 1/100)$ and select $N_1 = \lceil e^{c_4 Y} \rceil$ polynomials $H_1, \dots, H_{N_1} \in \Z[X]_{<k}$ ($\|H_i\|_\infty \le e^{z/4}$) having pairwise distinct remainders modulo $v$. Enlarge the forbidden prime list of Step~1 (before choosing $q_u$) by all prime divisors of the nonzero integers
\[
  2\Res(v, Ug), \qquad \Res(v, H_i - H_j) \quad (1 \le i < j \le N_1).
\]
Choosing $c_4$ first and then shrinking $\kappa$ keeps the entire enlarged forbidden list of size $\le e^{Y_u/4}$ (since each resultant has $x^{O(1)}$ bits), so Step~1 produces witness primes $q_u$ avoiding all these primes as well. Now consider the shift family
\begin{equation}\label{eq:go-shift-1}
  F \longmapsto F + 2 U g H_i \qquad (1 \le i \le N_1),
\end{equation}
which preserves degree, monicity, $F \bmod 2$, $F(\alpha) = 0$, and the exact remainder $F \bmod U$, with $\|2UgH_i\|_1 \le e^{z/3} \le M_0 e^{-\delta z}$. For any fixed center $F_*$ with $\|F_*\|_\infty \le 2 M_0 x^2$ (monic, irreducible mod~$2$), all candidate witness primes $q$ come from the nonzero integer $\Res(u, F_*)$ (invariant under~\eqref{eq:go-shift-1}), so there are at most $x^{O(1)}$ candidates. For any such unforbidden $q$, if $q \mid \Res(v, F_* + 2UgH_i)$, then $(F_* + 2UgH_i)(\zeta) = 0$ at some root $\zeta \in \overline{\F}_q$ of $\bar v$ (valid even if $q \mid \lc(v)$ because $F_* + 2UgH_i$ is monic). Because $q \nmid 2\Res(v, Ug)\prod_{i<j}\Res(v, H_i - H_j)$, the $N_1$ values $(F_* + 2UgH_i)(\zeta)$ are pairwise distinct at every root $\zeta$ of $\bar v$; hence at most $m' = \deg v$ indices $i$ can hit $q$. Under uniform $i \in \{1, \dots, N_1\}$, the collision probability is at most $x^{O(1)}/N_1$. By Lemma~\ref{lem:unidirectional-shift}, the core collision probability is $\le 2 x^{O(1)}/N_1 = \exp(-\Omega(Y_u))$, and a dyadic union bound over all $(u, v)$ and all $F_i$ keeps the total failure probability $\exp(-\Omega(T))$.

\textbf{Step 4: Finding a unit place $\fq' \mid q_u$ avoiding all factors of $U$.}
It remains to handle $v \mid U$. We claim that with failure probability $\exp(-\Omega(dz))$ (still conditioned on $F \bmod U$), there exists a prime ideal $\fq' \mid q_u$ of $\cO_K$ at which $\bar\beta \in \cO_K/\fq'$ is \emph{not} a root of $\bar U \in \F_{q_u}[X]$. Indeed, if every $\fq' \mid q_u$ satisfied $\bar U(\bar\beta) = 0$, then since every maximal ideal of $\Z[\beta]$ above $q_u$ extends to a maximal ideal of $\cO_K$, every irreducible factor of $\bar F \in \F_{q_u}[X]$ would divide $\bar U$, forcing $\bar F \mid \bar U^d$ (no unramifiedness of $q_u$ is needed!). Note that $\bar U \ne 0$ since $U$ is primitive. Fixing $F \bmod U$ and the $\le x^{O(1)}$ candidate primes $q \mid \Res(u, F_*)$, apply the shifts $F_* + 2Uh$, where $h \in \Lambda_{d-D}$ ranges over $\Lambda_{d-D}$-basis combinations with coordinates in $\{0, \dots, \lfloor e^{z/4}\rfloor\}$. Each shift has $\ell_1$-norm $\le e^{z/3}$, and there are $\exp(\Omega(dz))$ shifts that are \emph{pairwise distinct modulo $q$} (because $\det\Lambda_{d-D} = p^n$ is coprime to $q > e^{Y_u}$ and $Y_u/z \to \infty$, so $e^{z/4} < q$). Meanwhile, the number of monic degree-$d$ polynomials in $\F_q[X]$ all of whose roots lie in the root set of $\bar U$ is at most $\binom{D + d}{d} \le 2^{D + d}$ (counting multisets of roots). By Lemma~\ref{lem:unidirectional-shift} and a union bound, the failure probability is $\exp(-\Omega(dz))$.

\textbf{Step 5: Concluding~\eqref{eq:go-conclusion}.}
Suppose~\eqref{eq:go-conclusion} fails for some relation with $M \ge 1$, $\gcd(M, d!) = 1$. Among all $u \in \cU$ with $M \nmid c_u$, choose one maximizing $Y_u$. Every column $w \in \cU$ with $Y_w > Y_u$ already satisfies $M \mid c_w$, so its valuation vanishes modulo $M$ at every place. Let $q = q_u > e^{Y_u}$ be the witness prime of $u$ (outside $S$). At the prime ideal $\fq' \mid q$ constructed in Step~4, $\bar U(\bar\beta) \ne 0$, so $u(\beta)$ and every $v(\beta)$ with $v \mid U$ are units at $\fq'$; meanwhile Step~3 guarantees $q \nmid \Res(v, F)$ for every remaining $v$ from~\eqref{eq:go-forbid-1} with $v \nmid U$, so those $v(\beta)$ are also units at $\fq'$. Evaluating $\ord_{\fq'}$ on both sides of~\eqref{eq:go-conclusion} therefore yields
\[
  e(\fq'/q)\,\ord_q(r) \equiv 0 \pmod{M}.
\]
Because the ramification index satisfies $1 \le e(\fq'/q) \le d$ and $\gcd(M, d!) = 1$, we deduce $M \mid \ord_q(r)$. Now evaluate $\ord_\fq$ at the unique prime ideal $\fq \mid q$ dividing $u(\beta)$ (which has $\ord_\fq(u(\beta)) = 1$ since $q \parallel |\Res(u, F)| = |N u(\beta)|$): by~\eqref{eq:go-forbid-1}, every earlier $v$ is a unit at $\fq$, and $M \mid \ord_q(r)$ kills the rational scalar $r$, leaving $c_u \equiv 0 \pmod{M}$, a contradiction! When $\gamma^M$ is absent, the same two-place argument gives $\ord_q(r) = 0$ and then $c_u = 0$ identically over $\Z$.
\end{proof}

\begin{corollary}[Full-Coefficient Regime Across $2 < a_0 < 19$]\label{cor:go-regime}
Let $L = \ln p$ and $n = L^{a_0 + o(1)}$ with $2 < a_0 < 19$. Choose $d$ to be a sufficiently large fixed multiple of $n$ and $z$ a sufficiently large fixed multiple of $L$ (using the direct basis of $\Lambda_j$, so $dz \asymp x = n\lceil\log_2 p\rceil$, $z \ge x^{1/20}$ since $a_0 < 19$, and $d/(z^2\ln^3 x) \to \infty$ since $a_0 > 2$). For any fixed $C_4 > 0$, choose $z$ so that $C_4 L \le \delta z$. Then there exists a fixed $c_5 > 0$ such that \emph{every} nonzero integer polynomial of degree at most
\[
  m_* = \Bigl\lfloor c_5 \sqrt{\frac{n\ln(nL)}{L}} \Bigr\rfloor
\]
and $\ell_1$-norm at most $p^{C_4}$ has all of its primitive irreducible factors (other than $X$ and cyclotomic polynomials) inside $\cU$. Consequently, Theorem~\ref{thm:global-obstruction} rules out all post-hoc rational-function combinations built from this entire $\exp(\Theta(\sqrt{nL\ln(nL)}))$-sized polynomial family (including all rational shifts $X - a/b$ with $|a|, |b| \le p^{C_4/2}$ except $0, \pm 1$). Moreover, up to $\exp(\kappa T)$ pre-specified target-lift factors satisfying $m \le \delta d$, $a \le \delta z$, and $Y_u \ge c_0 T$ (without requiring the entropy condition $m(a + \ln x) \le \kappa Y_u$) may be added directly into $\cU$ by adding $\exp(\kappa T)$ to~\eqref{eq:go-count}.
\end{corollary}

\begin{proof}
Every irreducible factor $u$ of a polynomial $f$ with $\|f\|_1 \le p^{C_4}$ satisfies $a = \ln\cM(u) \le \ln\cM(f) \le \ln\|f\|_1 \le C_4 L \le \delta z$. Since $m \le m_* < n$, $u(\alpha) \ne 0$. On $a \in [c_{\mathrm{gap}}(\ln x)^{-4}, \delta z]$, $(a + \ln x)^2 / a \ll z + \ln^6 x \ll z$, so choosing $c_5$ small enough gives $m^2(a + \ln x)^2 \le \kappa^2 da\ln x \le \kappa^2 Y_u^2$, verifying~\eqref{eq:go-U-def}. Contents are absorbed into $r \in \Q^\times$.
\end{proof}

\begin{remark}[Relation to Descent-Tree Obstructions]\label{rem:descent-barrier}
Theorem~\ref{thm:global-obstruction} complements path-structured descent-tree obstructions (where each node's children come from an adaptive table of size $\le e^h$ and one forbids only monic covering trees of depth $O(\ln x)$ across the full scale $S = \min\{z, (x\ln^2 x)^{1/3}\}$). Descent-tree barriers cover smaller degrees ($a_0 \le 2$ as well) with flexible per-node tables, whereas Theorem~\ref{thm:global-obstruction} removes all tree, depth, and monicity structure completely across the post-threshold regime $2 < a_0 < 19$. Note what Theorem~\ref{thm:global-obstruction} leaves unexcluded: relations built \emph{solely} from $X$, cyclotomic polynomials, and rational scalars (addressed next in Section~\ref{sec:specialization}), correlated or unit-planted fields (addressed in Section~\ref{sec:fermat}), and sampling-free input-tailored fields (addressed in Layer~II).
\end{remark}

\section{Full Multiplicative Specialization Including Cyclotomics}\label{sec:specialization}

Theorem~\ref{thm:global-obstruction} granted all primes $\le e^{Az}$ for free, which forced it to exempt $X$ and cyclotomic polynomials $\Phi_j$ (since $\ln\cM(\Phi_j) = 0$ leaves them without guaranteed huge prime divisors). If a number-field algorithm ultimately demands an \emph{exact} multiplicative identity in $K^\times$ (or an identity modulo a rough modulus $M$, such as the rough cofactor of $p^n - 1$), can $X$ and cyclotomics rescue relation generation? Theorem~\ref{thm:specialization} proves that the answer is \emph{no}: specializing $X \mapsto \beta$ introduces zero extra multiplicative relations beyond formal identities in $\Q(X)^\times/\Q^\times$.

\begin{theorem}[Full Multiplicative Specialization Obstruction]\label{thm:specialization}
Assume Hu's zero-free half-plane~\cite[Theorem~1.2]{Hu2026} (used only for the long columns in Section~\ref{sec:spec-long}; the short-column proof in Section~\ref{sec:spec-short} is purely classical). Retain the common-root parameters of Theorem~\ref{thm:global-obstruction} ($z \ge x^{1/20}$, $d/(z^2\ln^3 x) \to \infty$), and let $h$ satisfy
\begin{equation}\label{eq:spec-h}
  \sqrt{z\ln x} \le h = o(z).
\end{equation}
Let $\cA$ consist of pairwise distinct primitive irreducible polynomials $u \in \Z[X]$ with positive leading coefficient, $\deg u \le \delta d$, $\ln\cM(u) \le \delta z$, and $u(\alpha) \ne 0$, comprising:
\begin{itemize}
  \item all non-cyclotomic $u \ne X$ satisfying $m(a + \ln x) \le \kappa Y_u$ (with $\kappa > 0$ sufficiently small);
  \item $X$ and \emph{all} cyclotomic polynomials $\Phi_j$ meeting the degree and nonvanishing bounds;
  \item up to $\exp(c_* h)$ additional pre-specified irreducible polynomials meeting the general degree, measure, and nonvanishing bounds (without the entropy condition).
\end{itemize}
For sufficiently small $c_* > 0$, sample up to $\exp(c_* h)$ common-root fields $K_i = \Q(\beta_i)$ (allowing adaptive selection of $\alpha$, the mod-$2$ irreducible polynomial, and the additional list before each draw). Then with probability $1 - \exp(-\Omega(h))$, \emph{simultaneously} for every $K = K_i = \Q(\beta)$:
\begin{enumerate}
  \item \textbf{Zero integral relations:} if $\bigl(\prod_{u \in \cA} u(\beta)^{c_u}\bigr)^e \in \Q^\times$ for some integer $e \ge 1$, then $c_u = 0$ for every $u \in \cA$.
  \item \textbf{Zero rough-modulus relations:} there exists a constant $C_0 > 0$ such that for every integer $M \ge 1$ whose prime factors all exceed $\exp(C_0 h^2/z)$,
  \begin{equation}\label{eq:spec-mod}
    \prod_{u \in \cA} u(\beta)^{c_u} \in \Q^\times\,\mu(K)\,(K^\times)^M
    \quad\Longrightarrow\quad
    M \mid c_u \quad \text{for all } u \in \cA.
  \end{equation}
\end{enumerate}
Note that $C_0 h^2/z = o(h)$, so stripping all primes $\le e^h$ from $Q - 1$ leaves every remaining modulus eligible.
\end{theorem}

\origin{Why the Cutoff Falls Precisely at $\deg\Phi_j = h^2/(z\ln x)$}{At first glance, splitting cyclotomic polynomials at degree $h^2/(z\ln x)$ looks arbitrary, yet it is the \emph{unique} balance point between two completely different engines. A cyclotomic polynomial $\Phi_j$ has Mahler measure $1$ ($a = 0$), so its resultant norm scale comes purely from $\Xi_u = m z$ ($m = \varphi(j)$), giving witness-prime threshold $Y_u = \sqrt{mz\ln x}$. For the large-prime machine of Section~\ref{sec:global} to produce failure probability $\exp(-\Omega(h))$, we need $Y_u \ge h$, which is literally $m \ge h^2/(z\ln x)$! Everything \emph{below} that cutoff falls into the short-column bucket, where $\#\{j : \varphi(j) < h^2/(z\ln x)\} = O(h^2/(z\ln x)) = o(z)$---just tiny enough that a union bound over all $2^k = e^{o(z)}$ nonempty sign supports costs almost nothing compared to the $\exp((1/40 + o(1))z)$ Siegel--Walfisz test primes!}

\subsection{Long Columns: Eliminating Large Cyclotomics and Non-Cyclotomics}\label{sec:spec-long}

Partition $\cA$ into \emph{short columns}---consisting of $X$ together with all cyclotomic polynomials $\Phi_j$ of degree $\varphi(j) < h^2/(z\ln x)$---and \emph{long columns} (all remaining elements of $\cA$). Every non-cyclotomic long column has $Y_u \gg T \gg h$, and every cyclotomic long column satisfies $Y_u = \sqrt{mz\ln x} \ge h$. Since there are only $x^{O(1)}$ cyclotomics in $\cA$, the long columns obey the count~\eqref{eq:go-count} for all $Y \ge h$ (adding $\exp(c_* h)$ for the pre-specified list).

We run the proof of Theorem~\ref{thm:global-obstruction} on the long columns, treating the short columns as auxiliary columns in $\cV$, with two clean adjustments because small primes $\le e^{Az}$ are no longer granted for free:
\begin{enumerate}
  \item Only $2$ and $p$ are placed in $S$, and we invoke Theorem~\ref{thm:fractional-slice} at threshold $Y = Y_u \ge h \ge \sqrt{z\ln x} \ge x^{1/40}$ (where $\Xi_u / Y_u = Y_u/\ln x \ge 2x^{1/100}$). Choosing $C_0$ large enough ensures $\exp(C_0 h^2/z) > d$ (as $h^2/z \ge \ln x$), so $\gcd(M, d!) = 1$, and roots of unity $\mu(K)$ have trivial valuation at every finite place.
  \item In Step~4 of Theorem~\ref{thm:global-obstruction}, to keep the shifts $2Uh'$ pairwise distinct modulo $q_u$ even when $q_u < e^z$, restrict the $\Lambda_{d-D}$-basis coordinates of $h'$ to $\{0, \dots, \lfloor\exp(\min(z/4, Y_u/2))\rfloor\}$. Because $\det\Lambda_{d-D} = p^n$ is coprime to $q_u > e^{Y_u}$ and $\bar U \ne 0$, all $\exp(\Omega(d\min(z, Y_u)))$ shifts remain distinct modulo $q_u$, overwhelming $2^{D+d}$ and all union bounds.
\end{enumerate}
Summing dyadically over $Y_u \in [2^j h, 2^{j+1} h)$ gives total failure probability $\exp(-\Omega(h))$. Thus, in Theorem~\ref{thm:specialization}(1) all long-column exponents vanish ($c_u = 0$), and in~(2) all long-column exponents satisfy $M \mid c_u$ so they may be absorbed into $(K^\times)^M$.

\subsection{Short Columns: Siegel--Walfisz, Weil Character Sums, and Hermite Interpolation}\label{sec:spec-short}

\intuition{The Opposite-Legendre-Symbol Miracle}{Before diving into the estimates, here is the entire short-column contradiction in three lines. Suppose some primitive integer-exponent product $y = \prod u(\beta)^{n_u}$ (with nonempty odd-exponent support $J = \{u : 2 \nmid n_u\}$) satisfies $y^e = r \in \Q^\times$. For \emph{any} prime $\ell$ where $F \bmod \ell$ has two distinct simple roots $a, b \in \F_\ell$, Hensel lifting gives two embeddings $\sigma_a, \sigma_b : K \hookrightarrow \Q_\ell$ that both fix $r \in \Q^\times$, so the conjugate ratio $\zeta := \sigma_a(y)/\sigma_b(y)$ is a root of unity in a field of degree $\le d^2$---hence of order $j \le 2d^4$. If we pick $\ell$ so that $4d^4 \mid (\ell - 1)$, then the $2$-adic valuation of $j$ is strictly smaller than that of $\ell - 1$, which forces $\bar\zeta = \prod_u (u(a)/u(b))^{n_u}$ to be a \textbf{quadratic residue} in $\F_\ell^\times$! Therefore, finding just \emph{one} prime $\ell \equiv 1 \pmod{D_2}$ ($D_2 > 4d^4$) at which $F \bmod \ell$ happens to have one simple root $a$ with $(P_J(a)/\ell) = +1$ and another simple root $b$ with $(P_J(b)/\ell) = -1$ produces $\bigl(\frac{\bar\zeta}{\ell}\bigr) = -1$ and destroys the relation instantly! Weil's character sum bound guarantees at least $\ell/3$ points of each sign, and because $d \ge 4$, Hermite interpolation makes $(F(a), F'(a), F(b), F'(b))$ completely independent under uniform coefficients mod~$\ell$, giving a constant positive witness probability at every test prime.}

Let $k$ be the number of short columns. Expanding $(j/\varphi(j))^2$ as a sum over squarefree divisors shows $\sum_{j \le t} (j/\varphi(j))^2 = O(t)$, and dyadic second moments give $\#\{j : \varphi(j) \le B\} = O(B)$. Hence
\begin{equation}\label{eq:short-col-count}
  k \ll 1 + \frac{h^2}{z\ln x} = O\Bigl(\frac{h^2}{z\ln x}\Bigr) = o(z).
\end{equation}
Let $D_2$ be the smallest power of $2$ strictly exceeding $4d^4$, and set $P = e^{z/40}$. Consider all rational primes $\ell \in [P, 2P]$ with $\ell \equiv 1 \pmod{D_2}$ and $\ell \ne p$. Since $D_2 \le (\ln P)^{O(1)}$, the classical Siegel--Walfisz theorem~\cite{Siegel1935,Walfisz1936,IK2004} guarantees that there are $\exp((1/40 + o(1))z)$ such test primes $\ell$.

\textbf{Pairwise near-uniformity modulo $\ell$ and $\ell\ell'$.}
For any single test prime $\ell$ or any distinct pair $\ell, \ell'$, we claim that the joint distribution of the $d$ low coefficients of $F$ modulo $\ell$ (resp.\ $\ell\ell'$) has total variation distance at most $e^{-cz}$ ($c > 0$) from the uniform distribution. Indeed, $\det \Lambda_d = p^n$ is coprime to $\ell\ell'$; shifting $F$ by $2\sum_{i=1}^d a_i b_i$ with $(b_i)$ the short basis of $\Lambda_d$ (radius $\le e^{\delta z}$) and $a_i \sim \mathrm{Unif}(\{0, \dots, \ell\ell'-1\})$ produces an exactly uniform residue modulo $\ell\ell'$ while changing $\|F\|_1$ by at most $e^{z/10}$. On the core, every shifted weight lies in $(1 + O(e^{-z/2}))\wt(F)$, and the exterior of the core has mass $e^{-\Omega(x^2)}$, giving the total variation bound.

\textbf{Weil quadratic character witnesses.}
For any nonempty subset $J$ of the $k$ short columns, let $P_J(X) = \prod_{u \in J} u(X)$. Note $\deg P_J = x^{O(1)}$. Because every cyclotomic index in $J$ is strictly less than $\ell$, the short columns are separable and pairwise coprime modulo $\ell$, so $P_J$ is squarefree over $\F_\ell$. By Weil's character sum bound~\cite{Weil1948,Schmidt1976},
\[
  \Bigl|\sum_{a \in \F_\ell} \Bigl(\frac{P_J(a)}{\ell}\Bigr)\Bigr| \le (\deg P_J - 1)\sqrt{\ell}.
\]
Deleting the $\le \deg P_J$ roots of all short columns leaves at least $\ell/3$ points $a \in \F_\ell$ with $(P_J(a)/\ell) = +1$ and at least $\ell/3$ points $b \in \F_\ell$ with $(P_J(b)/\ell) = -1$. Call $\ell$ a \emph{witness} for $J$ if $F \bmod \ell$ has two distinct simple roots $a, b \in \F_\ell$ belonging to these two opposite sign classes.

Under uniformly random low $d$ coefficients of $F \bmod \ell$, let $Z$ count ordered pairs $(a, b)$ of such simple roots. Because $d \ge 4$, Hermite interpolation implies that $(F(a), F'(a), F(b), F'(b))$ are jointly independent and uniform over $\F_\ell^4$, so $\E Z \ge (\ell/3)^2 \ell^{-2}(1 - 1/\ell)^2 = (1 - 1/\ell)^2 / 9$. In $\E Z^2$, terms involving $j \in \{2, 3, 4\}$ distinct roots number $O(\ell^j)$ and each occurs with probability $\le \ell^{-j}$ (for $j=4$, note $d \ge 4$ makes the four evaluations independent), so $\E Z^2 = O(1)$ and Cauchy--Schwarz gives $\Pr_{\mathrm{unif}}(\ell \text{ witnesses } J) \ge c_{\mathrm{w}} > 0$ for an absolute constant $c_{\mathrm{w}}$. Summing over all $\exp((1/40 + o(1))z)$ test primes and applying our pairwise total variation bound gives $\Var(N_J)/(\E N_J)^2 \le \exp(-(1/40 + o(1))z) + O(e^{-cz})$, so Chebyshev's inequality followed by a union bound over all $2^k - 1 = e^{o(z)}$ nonempty subsets $J$ (by~\eqref{eq:short-col-count}) ensures that outside probability $\exp(-\Omega(z))$, \emph{every} nonempty subset $J$ has a witness prime $\ell$.

\textbf{Contradiction via Hensel lifting.}
Suppose some nontrivial integer product of short columns has a positive power in $\Q^\times$. Dividing out the gcd of the exponents yields $y = \prod_{u \in \text{short}} u(\beta)^{n_u}$ with some $y^e \in \Q^\times$ ($e \ge 1$) and nonempty odd-exponent support $J = \{u : 2 \nmid n_u\}$. Take a witness prime $\ell$ for $J$ with opposite-sign simple roots $a, b \in \F_\ell$ of $F$. By Hensel's lemma, $a$ and $b$ lift to roots in $\Z_\ell$, inducing two embeddings $\sigma_a, \sigma_b : K \hookrightarrow \Q_\ell$. Since $y^e \in \Q^\times$, the ratio $\zeta := \sigma_a(y)/\sigma_b(y)$ is a root of unity lying in the compositum of two conjugates of $K$, a field of degree $\le d^2$; hence its multiplicative order $j$ obeys $j \le 2\varphi(j)^2 \le 2d^4$. Because $\ell \equiv 1 \pmod{D_2}$ with $D_2 > 4d^4$ a power of $2$, $v_2(j) < v_2(\ell - 1)$, which forces the reduction $\bar\zeta \in \F_\ell^\times$ to be a \emph{square} in $\F_\ell^\times$. Yet $\bar\zeta = \prod_u (u(a)/u(b))^{n_u}$ has Legendre symbol $(P_J(a)/\ell)(P_J(b)/\ell) = -1$, a contradiction! This proves Theorem~\ref{thm:specialization}(1).

\subsection{Saturation-Index Bound Modulo Rough Periods}\label{sec:spec-sat}

To deduce Theorem~\ref{thm:specialization}(2) for the remaining short columns, define $R_K(y) = y^d / N_{K/\Q} y$ on $K^\times$ (which kills $\Q^\times$), and map $y \mapsto w(y)$ into the real direct sum of all finite valuations $\ord_\fl(R_K(y))$ and all archimedean log-moduli $\ln|\sigma R_K(y)|$ (Euclidean norm; cf.\ the exponent-lattice framework of Ge~\cite{Ge1993} and Kreuzer--Walsh~\cite{KW2023}). By Lemma~\ref{lem:measure-gap},
\[
  w(y) = 0 \iff y^e \in \Q^\times \text{ for some } e \ge 1, \qquad
  w(y) \ne 0 \implies \|w(y)\|_2 \ge x^{-O(1)}
\]
(either some finite valuation is $\ge 1$, or $R_K(y)$ is a non-torsion unit whose logarithmic Mahler measure is $\gg (\ln(2d))^{-4}$). Moreover, every short column $u$ has $\|w(u(\beta))\|_2 \le x^{O(1)}$ on the core. By Section~\ref{sec:spec-short}, the $k$ vectors $w(u(\beta))$ are $\Z$-linearly independent, spanning a $k$-dimensional real subspace $H$. Inside $H$, the lattice $\Lambda_{\mathrm{sat}} = w(K^\times) \cap H$ is discrete with shortest nonzero vector $\ge x^{-O(1)}$, so $\det\Lambda_{\mathrm{sat}} \ge x^{-O(k)}$, while Hadamard's inequality bounds the covolume of the sublattice $\Lambda_{\mathrm{short}}$ generated by the $k$ short columns by $x^{O(k)}$. Thus the saturation index satisfies
\[
  I_{\mathrm{sat}} := [\Lambda_{\mathrm{sat}} : \Lambda_{\mathrm{short}}] \le x^{O(k)} \le \exp\bigl(O(h^2/z)\bigr)
\]
by~\eqref{eq:short-col-count}. If $\prod_{u \in \text{short}} u(\beta)^{c_u} \in \Q^\times \mu(K) (K^\times)^M$, then $\sum c_u w(u(\beta)) \in M \Lambda_{\mathrm{sat}}$. Taking $C_0$ large enough makes $\gcd(M, I_{\mathrm{sat}}) = 1$, forcing $\frac{1}{M}\sum c_u w(u(\beta)) \in \Lambda_{\mathrm{short}}$ and hence $M \mid c_u$ for every short column $u$. This completes the proof of Theorem~\ref{thm:specialization}. \hfill$\square$

\medskip
\noindent\textbf{Why the rough-period condition is non-vacuous.}
In the post-threshold regime $n = (\ln p)^{a_0 + o(1)}$ ($a_0 > 2$), almost every prime $p$ produces a group order $p^n - 1$ whose rough part (prime factors $> e^h$) dominates almost the entire logarithm of $p^n - 1$:

\begin{proposition}[Density-$1$ Dominance of the Rough Part of $p^n - 1$]\label{prop:rough-period}
Let $X \to \infty$, fix $n = (\ln X)^{a_0 + o(1)}$ with $a_0 > 2$, and let $h = o(\ln X)$. Then for a $1 - o(1)$ fraction of primes $p \in (X, 2X]$, the product of all prime-power divisors $\ell^j \parallel (p^n - 1)$ with $\ell \le e^h$ has logarithm $o(\varphi(n)\ln X)$ (hence $o(n\ln X)$).
\end{proposition}

\begin{proof}
For any odd prime $\ell \le e^h$ ($\ell \ne p$) dividing $p^n - 1$, let $b = \ord_\ell(p) \mid \gcd(n, \ell - 1)$; lifting the exponent gives $v_\ell(p^n - 1) = v_\ell(p^b - 1) + v_\ell(n)$. Summing $v_\ell(n)\ln\ell$ over all $\ell \mid n$ contributes at most $\ln n$, and the $2$-part contributes $O(\ln X + \ln n)$. For $v_\ell(p^b - 1)$: for each prime power $\ell^j \le X^{1/2}$, the condition $p^n \equiv 1 \pmod{\ell^j}$ with $p \not\equiv 1$ in the lift part restricts $p$ to at most $\gcd(n, \ell - 1)$ residue classes modulo $\ell^j$ (namely lifts of the $\gcd(n, \ell-1)$ roots of unity of order dividing $\ell-1$), each containing $\le X/\ell^j + 1$ integers in $(X, 2X]$, so the fraction of primes in $(X, 2X]$ hitting $\ell^j$ is $\ll \frac{\gcd(n, \ell-1)\ln X}{\ell^j}$. For the first power $\ell^{j_0} > X^{1/2}$ ($\ell \le e^h$), the probability is $X^{-1/2+o(1)}$, contributing $o(1)$ after summing over $\ell \le e^h$. Summing $\ln\ell$ over $\ell \le e^h$ and $j \ge 1$ gives
\[
  \E_{p \in (X, 2X]} \sum_{\ell \le e^h} v_\ell(p^n - 1)\ln\ell
  \ll \ln X + \ln n + (\ln X)\sum_{\ell \le e^h} \frac{\gcd(n, \ell - 1)\ln\ell}{\ell - 1}.
\]
Splitting by $d = \gcd(n, \ell - 1) \mid n$, each $d$ contributes $\sum_{\ell \le e^h,\; d \mid \ell - 1} \frac{d\ln\ell}{\ell - 1} \ll (1 + h)^2$, so the sum is $\ll \tau(n)(1 + h)^2$. Since $\tau(n) = (\ln X)^{o(1)}$ and $h = o(\ln X)$, the expectation is at most $(\ln X)^{3 + o(1)} = o(\varphi(n)\ln X)$ (because $a_0 > 2$ and $\varphi(n) \gg n/\ln\ln n$). Markov's inequality completes the proof.
\end{proof}

\section{Unconditional Mod-\texorpdfstring{$\ell^2$}{l\^{}2} Fermat-Quotient Independence and Planted Units}\label{sec:fermat}

Both Sections~\ref{sec:global} and~\ref{sec:specialization} relied on Hu's zero-free strip~\cite{Hu2026} for large primes, and Section~\ref{sec:specialization} could only handle $k = o(z)$ short columns because it took a union bound over all $2^k$ sign masks. What if an algorithm deliberately \emph{plants} many explicit units into $K$ (eliminating finite-place obstructions entirely!) or selects up to $(1-\epsilon)d$ columns post hoc from an exponentially large dictionary? Here we present a \textbf{100\% classical, zero-free-strip-free} mechanism---a single-prime mod-$\ell^2$ Fermat-quotient lift---that proves $(1-\epsilon)(d-v)$ post-hoc multiplicative independence even in the presence of planted units!

\origin{Why Mod-$\ell^2$ Beats Finite-Place Valuation Counting}{If an algorithm forces $N_{K/\Q}(\beta - 2j) = (-1)^d$ for $v$ shifts $j = 1, \dots, v$ by setting $F = 1 + VB$ with $V = \prod_{j=1}^v (X - 2j)$, then every $\beta - 2j$ is a \emph{unit}---so finite-place witness primes vanish completely! Yet modulo $\ell^2$ for a single auxiliary prime $\ell \approx e^{z/10}$, varying the mod-$\ell^2$ lift $F_2 = F_1 + \ell V H$ while fixing $\bar F \pmod{\ell}$ moves the Fermat quotient $\cL(u(a_2)) = (u(a_2)^E - 1)/\ell \in \F_\ell[X]/\bar F$ \emph{linearly} in $H$ via the logarithmic derivative $\frac{\bar u'(a)}{\bar u(a)}\frac{\bar V(a)}{\bar F'(a)}H(a)$! No smoothness theorem and no $L$-function zero-free region are needed anywhere.}

\begin{theorem}[Unconditional Fermat-Quotient Independence with Planted Residues]\label{thm:fermat-lift}
This theorem is \textbf{purely classical} (no zero-free strip or 2026 preprints). Let $x \to \infty$, $d, z \le x^{O(1)}$, and $z/\ln x \to \infty$. Let $V \in \Z[X]$ be a primitive polynomial of degree $v < d$ with $\ln\|V\|_1 \le z/10$ (allowing $V = 1$), and set $b = d - v$. Sample $F$ from the common-root distribution of Section~\ref{sec:common-root} (assuming $b \ge n$ and $\Lambda_b$ has a basis parallelepiped of radius $\le e^{z/10}$, with core $\|F\|_\infty \le M_0 x^2$, $M_0 = e^{z+O(1)}$) conditioned on any nonempty characteristic-zero residue slice $F \bmod V$.

Fix $0 < \epsilon < 1$, and let $\cB$ be any list (possibly depending on the fixed slice data) of at most $\exp(c_\epsilon z)$ pairwise distinct primitive irreducible polynomials $u \in \Z[X]$ with positive leading coefficient and degree and log-height $\le x^{O(1)}$ (allowing $u \mid V$, $u(\alpha) = 0$, or $\deg u \ge d$). For $c_\epsilon > 0$ sufficiently small and $b \ge 4/\epsilon$, conditioned on $F \bmod V$,
\begin{equation}\label{eq:fermat-prob}
  \Pr\bigl(\|F\|_\infty \le M_0 x^2 \text{ and either conclusion (1) or (2) fails} \;\big|\; F \bmod V\bigr)
  \le e^{-\Omega_\epsilon(z)},
\end{equation}
where for $K = \Q(\beta)$, $F(\beta) = 0$:
\begin{enumerate}
  \item Every $u \in \cB$ satisfies $u(\beta) \ne 0$, and for \emph{every} post-hoc subset of $k \le (1-\epsilon)b$ columns $u_1, \dots, u_k \in \cB$, if $\bigl(\prod_{i=1}^k u_i(\beta)^{c_i}\bigr)^e \in \Q^\times$ for some integer $e \ge 1$, then $c_1 = \cdots = c_k = 0$.
  \item For the same post-hoc subsets of size $k \le (1-\epsilon)b$, if $\prod_{i=1}^k u_i(\beta)^{c_i} \in \Q^\times\,\mu(K)\,(K^\times)^N$, then $N \mid c_i$ for all $i$. This holds simultaneously for every $N > 1$ whose least prime factor exceeds $x^{Ck}$ (where $C$ depends only on the polynomial height/degree bounds), \emph{and} also for every power $N = \ell^a$ of a single deterministic auxiliary prime $\ell$ with $\ln\ell = z/10 + O(1)$.
\end{enumerate}
Furthermore, the same conclusions hold directly (without mentioning the core) for the explicit \emph{short-shift sampling} $F = F_* + 2V\sum_{j=1}^b a_j g_j$, where $F_*$ is any single monic degree-$d$ polynomial (irreducible mod~$2$, $F_*(\alpha) = 0$, log-height $\le x^{O(1)}$), $(g_j)$ is the short basis of $\Lambda_b$, and $a_j \sim \mathrm{Unif}([0, \lceil e^{z/2}\rceil))$ independently.
\end{theorem}

\begin{proof}
\textbf{Step 1: Choosing one auxiliary prime $\ell$ and passing to uniform mod-$\ell^2$ lifts.}
By the prime number theorem, choose an odd prime $\ell \in (e^{z/10}, 2e^{z/10})$ dividing none of $p$, $\lc(V)$, $\lc(u)$, $\disc(u)$ ($u \in \cB$), $\Res(u, u')$ ($u \ne u' \in \cB$), or $\Res(V, F)$ (the last is fixed on the slice $F \bmod V$ and nonzero because $F$ is monic, irreducible mod~$2$, and $\deg V < d$). All these nonzero integers have bit-length $x^{O(1)}$, so such an $\ell$ exists and is fixed once and for all. Denote reduction modulo $\ell$ by an overline.

For any center $F_*$ in the slice, shift by $F_* + 2Vh$ where the $\Lambda_b$-basis coordinates of $h$ are independent uniform in $\{0, \dots, \ell^2 - 1\}$. Each shift has $\ell_1$-norm $\le e^{z/2}$ and preserves $F \bmod 2$, $F(\alpha) = 0$, and $F \bmod V$. Since $\det\Lambda_b = p^n$ is invertible modulo $\ell^2$, $F_* + 2Vh$ is \emph{exactly uniform} over $F_* + V(\Z/\ell^2\Z)[X]_{<b}$. By Lemma~\ref{lem:unidirectional-shift}, any bad event depending solely on $F \bmod \ell^2$ intersects the core with probability at most twice its worst-case probability under this uniform mod-$\ell^2$ model. (In the short-shift model $a_j \sim \mathrm{Unif}([0, \lceil e^{z/2}\rceil))$, the total variation distance to uniform mod~$\ell^2$ is at most $b\ell^2 e^{-z/2} = e^{-\Omega(z)}$ directly.) We therefore work in the uniform mod-$\ell^2$ model below.

\textbf{Step 2: Good reduction modulo $\ell$.}
Since $\ell \nmid \Res(V, F)$, $\bar F$ is coprime to $\bar V$. For any root $\zeta \in \overline{\F}_\ell$ of $\bar u$ ($u \in \cB$), if $\bar V(\zeta) = 0$ then $\bar F(\zeta) \ne 0$ already; otherwise varying the constant term $t\bar V$ hits $\bar F(\zeta) = 0$ with probability $1/\ell$. Similarly, $\disc(\bar F)$ is not identically zero on the $b$-dimensional affine space $\bar F_* + \bar V\F_\ell[X]_{<b}$: along the line $\bar F_* + t\bar V$, any multiple root must be a root of $\bar F_*'\bar V - \bar F_*\bar V'$, whose leading coefficient of degree $d + v - 1$ is $(d - v)\lc(\bar V) \ne 0$ (since $0 < b < d < \ell$), so only finitely many $t$ are bad. By Schwartz--Zippel, outside probability $\le x^{O(1)}(1 + |\cB|)/\ell$, $\bar F$ is separable and coprime to every $\bar u$ ($u \in \cB$). In particular, every $u \in \cB$ satisfies $u(\beta) \ne 0$ and is a unit at every prime ideal above $\ell$.

\textbf{Step 3: Fermat-quotient homomorphism and vanishing-component counting.}
Condition on any good reduction $\bar F$, set $A = \F_\ell[X]/(\bar F)$ and $a = X \bmod \bar F$ (an \'etale product of finite fields of arbitrary splitting type), fix one monic lift $F_1 \in (\Z/\ell^2\Z)[X]$ of $\bar F$ in the slice, and put $R = (\Z/\ell^2\Z)[X]/(F_1)$, $a_1 = X \bmod F_1$. Every uniform mod-$\ell^2$ lift in the slice has the form
\begin{equation}\label{eq:fermat-a2}
  F_2 = F_1 + \ell V H \pmod{\ell^2}, \qquad
  a_2 = a_1 - \ell\,\frac{\bar V(a) H(a)}{\bar F'(a)} \in R,
\end{equation}
where $H \in \F_\ell[X]_{<b}$ is uniformly random. Indeed, $F_2(a_2) \equiv F_1(a_1) - \ell F_1'(a_1)\frac{\bar V(a)H(a)}{\bar F'(a)} + \ell V(a_1)H(a_1) \equiv 0 \pmod{\ell^2}$, and since $a_2 \equiv a_1 \pmod{\ell}$, $X \mapsto a_2$ gives an isomorphism $(\Z/\ell^2\Z)[X]/(F_2) \cong R$. Moreover, $\ell \nmid \disc(F)$ ensures $\Z[\beta]$ is $\ell$-maximal, so every element of $K$ that is a unit at all primes above $\ell$ reduces cleanly into $R^\times$.

Set $E = \ell^{d!} - 1$. Because every residue field degree of $A$ divides $d!$, $y^E \equiv 1 \pmod{\ell}$ for all $y \in R^\times$, and the \emph{Fermat quotient}
\[
  \cL : R^\times \longrightarrow A, \qquad \cL(y) = \frac{y^E - 1}{\ell} \bmod \ell
\]
is a group homomorphism from $(R^\times, \cdot)$ to $(A, +)$ sending $(\Z/\ell^2\Z)^\times$ into the scalar subspace $\F_\ell \cdot 1 \subset A$. Because $E \equiv -1 \pmod{\ell}$, expanding $u(a_2)^E$ via~\eqref{eq:fermat-a2} yields the exact affine-linear formula
\begin{equation}\label{eq:fermat-linear}
  \cL(u(a_2)) = \cL(u(a_1)) + \frac{\bar u'(a)}{\bar u(a)}\frac{\bar V(a)}{\bar F'(a)} H(a) \in A.
\end{equation}

Now fix $1 \le j \le (1-\epsilon)b$ distinct columns $u_1, \dots, u_j \in \cB$ and a nonzero tuple $(c_1, \dots, c_j) \in \F_\ell^j \setminus \{0\}$. Set
\[
  P = \prod_{i=1}^j \bar u_i, \qquad G = \sum_{i=1}^j c_i \bar u_i' \prod_{i' \ne i} \bar u_{i'} \in \F_\ell[X].
\]
Because the $\bar u_i$ are separable and pairwise coprime, evaluating $G$ at any root of $\bar u_i$ with $c_i \ne 0$ leaves a single nonzero term, so $G \ne 0$ with $\deg G \le D := 1 + d\max_{u \in \cB}\deg u = x^{O(1)}$. Put $t = \deg\gcd(G, \bar F)$. Given $\bar F$, the $H$-dependent part of $\sum_{i=1}^j c_i \cL(u_i(a_2))$ is multiplication of $H(a)$ by a unit of $A$ times $G(a)$. On the full algebra $A$, multiplication by $G(a)$ has kernel dimension $t$; restricting to $\F_\ell[X]_{<b}$ and projecting modulo the $1$-dimensional scalar line $\F_\ell \cdot 1$ leaves rank at least $b - t - 1$. Thus the conditional probability (over uniform $H$) that $\sum_{i=1}^j c_i \cL(u_i(a_2)) \in \F_\ell \cdot 1$ is at most $\min(1, \ell^{t + 1 - b})$.

To average over $\bar F$, notice that for any $t < b$, $G$ has at most $D^t$ monic degree-$t$ divisors $D_0$ (choosing roots with multiplicity); each $D_0$ coprime to $\bar V$ divides $\bar F$ with probability exactly $\ell^{-t}$ (as the free remainder in $\bar V \F_\ell[X]_{<b}$ surjects modulo $D_0$), while $D_0$ not coprime to $\bar V$ has probability $0$. For the tail $t \ge b$ (avoiding a wasteful sum up to $d$ when $b \ll d$), factor $\gcd(G, \bar F)$ into monic irreducibles over $\F_\ell$ and multiply them in a fixed order until the cumulative degree first reaches $\ge b$: this selects at most $b$ irreducible factors of $G$ (at most $D$ choices each), whose product $D_0$ has degree $\ge b$ and divides $\bar F$ with probability $\le \ell^{-b}$, yielding tail probability $\le b D^b \ell^{-b}$. Summing $0 \le t < b$ plus the tail gives
\begin{equation}\label{eq:fermat-single-comb}
  \Pr\Bigl(\text{good reduction and } \sum_{i=1}^j c_i \cL(u_i(a_2)) \in \F_\ell \cdot 1\Bigr)
  \le \sum_{t=0}^{b-1} D^t \ell^{-t} \ell^{t+1-b} + b D^b \ell^{-b}
  \le 2(b + 1) D^b \ell^{1 - b}.
\end{equation}
Taking a union bound over all $\sum_{1 \le j \le (1-\epsilon)b} |\cB|^j \ell^j$ subsets and nonzero coefficient vectors, since $\ln D = O(\ln x) = o(z)$ and $b \ge 4/\epsilon$, choosing $c_\epsilon = \epsilon/1000$ makes the total bad probability at most $e^{-\Omega_\epsilon(bz)} + x^{O(1)}(1 + |\cB|)/\ell = e^{-\Omega_\epsilon(z)}$.

\textbf{Step 4: Removing scalars, torsion, and passing to moduli $N$.}
Condition on the good event where all subsets of size $\le (1-\epsilon)b$ have $\F_\ell$-linearly independent images in $A/(\F_\ell \cdot 1)$ under $\cL$. Suppose $y = \prod_{i=1}^k u_i(\beta)^{c_i}$ satisfies $y^e \in \Q^\times$ ($e \ge 1$) with not all $c_i = 0$. Dividing by $\gcd(c_1, \dots, c_k)$ makes some $c_i$ not divisible by $\ell$. Then $R_K(y) = y^d / N_{K/\Q} y$ is a root of unity in $K$, whose order divides $(2d^2)!$ and is strictly less than $\ell$ (since $2d^2 < e^{z/10} < \ell$), so $\cL(R_K(y)) = 0$ (indeed $R_K(y)^E = 1$ already in $K$ whenever $2d^2 < \ell$, since $\ord(R_K(y)) \mid \ell^{f_0} - 1 \mid E$ for $f_0 \le d$). Since $\cL(N_{K/\Q} y) \in \F_\ell \cdot 1$ and $\ell \nmid d$, we get $d\sum_{i=1}^k c_i \cL(u_i(a_2)) \in \F_\ell \cdot 1$, contradicting linear independence! This proves~(1).

For~(2), if $y = r \xi w^\ell$ with $r \in \Q^\times$, $\xi \in \mu(K)$, $w \in K^\times$, then $R_K(y) = \xi^d R_K(w)^\ell$; since $y$ is a unit at all primes above $\ell$, so is $R_K(w)$, whence $\cL(R_K(y)) = \ell \cL(R_K(w)) = 0$ in $A$, forcing $\ell \mid c_i$ for all $i$. Dividing $R_K(y)$ by $R_K(\prod u_i(\beta)^{c_i/\ell})^\ell$ inductively extends this to every power $N = \ell^a$. Finally, for arbitrary $N > 1$ with least prime factor $> x^{Ck}$, the saturation-index volume bound of Section~\ref{sec:spec-sat} bounds the saturation index of any $k$ independent columns in $w(K^\times)$ uniformly by $x^{Ck}$, proving $N \mid c_i$.
\end{proof}

\intuition{Reading Theorem~\ref{thm:fermat-lift} as $\ell$-adic Calculus Modulo $\ell^2$}{Why does a single prime $\ell$ suddenly buy $(1-\epsilon)(d - v)$ independent columns where Section~\ref{sec:specialization} only bought $o(z)$? Think of $\cL(y) = (y^E - 1)/\ell \in A = \F_\ell[X]/(\bar F)$ as a $d$-dimensional ``$\ell$-adic logarithm'' taking values in an $\F_\ell$-vector space of dimension $d$. When we perturb the lift $F_1 \mapsto F_1 + \ell V H \pmod{\ell^2}$, Newton's method moves the root by $\Delta a = -\ell \frac{\bar V(a)H(a)}{\bar F'(a)}$, so by the chain rule the ``logarithm'' of $u(a)$ shifts by the logarithmic derivative $\frac{\bar u'(a)}{\bar u(a)}\frac{\bar V(a)}{\bar F'(a)}H(a)$! Because $H \in \F_\ell[X]_{<b}$ supplies $b = d - v$ fresh independent $\F_\ell$-coordinates \emph{after} $\bar F$ is already fixed, every fixed linear combination $\sum c_i \cL(u_i(a_2))$ sees a $(b - t - 1)$-dimensional random shift (where $t = \deg\gcd(G, \bar F)$ measures how many factors of $\bar F$ accidentally divide the numerator $G$ of the combined logarithmic derivative). Notice also why the proof \emph{never} demands $G(a) \in A^\times$ (which would fail on split algebras; cf.\ Audit~2 in Section~\ref{sec:audit-lift}) and why the tail $t \ge b$ stops multiplying irreducible factors of $\gcd(G, \bar F)$ as soon as the degree hits $b$: when $b \ll d$, summing naively up to $t = d$ would waste a factor $D^d$ instead of $D^b$!}

\begin{proposition}[Explicitly Planted Units Remain Multiplicatively Independent]\label{prop:planted-units}
Let $n = (\ln p)^{a + o(1)}$ for any fixed $a > 2$, take $d$ a sufficiently large fixed multiple of $n$, $z$ a sufficiently large fixed multiple of $\ln p$, and $v = \lfloor c z/\ln z \rfloor$ ($c > 0$ small). Set $V(X) = \prod_{j=1}^v (X - 2j)$. Then there exists a monic degree-$d$ polynomial $F_* = 1 + VB$ (irreducible mod~$2$, $F_*(\alpha) = 0$, $\ln\|F_*\|_1 \le z/4$) such that under either sampling law of Theorem~\ref{thm:fermat-lift}, every sampled $F$ produces $v$ genuine algebraic units $\beta - 2j \in \cO_K^\times$ ($N_{K/\Q}(\beta - 2j) = (-1)^d F(2j) = (-1)^d$) which---even with zero finite-place obstructions and augmented post hoc by up to $(1-\epsilon)(d-v) - v$ additional columns from $\cB$---satisfy conclusions~(1) and~(2) of Theorem~\ref{thm:fermat-lift} with probability $1 - e^{-\Omega_\epsilon(z)}$.
\end{proposition}

\begin{proof}
Observe $\ln\|V\|_1 \le z/10$, $V(\alpha) \ne 0$ in $\F_{p^n}$ (as $2v < p$), and $V(X) \equiv X^v \pmod{2}$. We need a monic irreducible degree-$d$ polynomial $G \in \F_2[X]$ satisfying $G \equiv 1 \pmod{X^v}$. Summing the polynomial von Mangoldt function over monic degree-$d$ polynomials in the residue class $1 \pmod{X^v}$ via Dirichlet characters modulo $X^v$ gives main term $2^d / \varphi_{\F_2[X]}(X^v) = 2^{d-v+1}$; by Weil's Riemann hypothesis for curves over $\F_2$~\cite{Weil1948}, each nontrivial character's $L$-polynomial has at most $v$ inverse roots of modulus $\le \sqrt{2}$, yielding an error $O(v 2^{d/2})$ (plus $O(d 2^{d/2})$ from prime powers). Since $v = o(d)$, such a $G$ exists (and random trials find one in $O(d)$ irreducibility tests). Pick a monic degree-$b$ ($b = d - v$) integer polynomial $B$ satisfying $B \equiv (G - 1)/X^v \pmod{2}$ and $B(\alpha) = -1/V(\alpha)$ in $\F_{p^n}$ (using the low $n$ coefficients mod~$p$ and CRT with mod~$2$, keeping coefficients $\le 2p$); then $F_* = 1 + VB$ satisfies $\ln\|F_*\|_1 \le z/4$ and all hypotheses of Theorem~\ref{thm:fermat-lift}.
\end{proof}

\takeaway{Layer~I Verdict}{Inside the common-root number-field universe, abandoning descent trees, allowing non-monic rational functions, arbitrary rational scalars, cyclotomics, rough-modulus elimination, and even $\asymp z/\ln z$ explicitly planted units still fails to create multiplicative relations. To escape Layer~I, an algorithm must abandon random common-root fields altogether and craft \emph{arbitrary input-tailored fields}. Layer~II now confronts that freedom directly.}

\section{Projective-Coordinate Contact Heights and Matching-Box Barriers}\label{sec:projective}

We now enter \textbf{Layer~II}, abandoning all random number-field distributions and all polynomial-representation assumptions. Suppose an algorithm is permitted to hand-craft \emph{arbitrary} pairs of number fields tailored to the exact input $(p, f, g, h)$, evaluate arbitrary rational functions or linear systems on curves, and even apply arbitrary Frobenius shifts between the two reductions. How small can the joint algebraic height of two non-isomorphic matching coordinate tuples be? Every theorem in this section is \textbf{purely classical} (zero 2026 preprints).

\subsection{Linear Kneser Expansion and Projective Contact Height Bound}\label{sec:projective-contact}

\origin{Why Linear Kneser Enters Discrete Logarithms}{In classical NFS, two defining polynomials $F_1, F_2 \in \Z[X]$ sharing a degree-$n$ factor modulo $p$ have integer resultant divisible by $p^n$, immediately forcing $\ln\cM(F_1) + \ln\cM(F_2) \gg \frac{n}{d}\ln p$. Once an algorithm abandons polynomials and evaluates $s$ arbitrary rational functions or curve sections $P_i = (a_{i1} : \cdots : a_{is}) \in \PP^{s-1}(K_i)$ (possibly with a Frobenius twist between the two sides!), there is no longer any univariate resultant to take! How do we still extract the $p^n$ cost? The key idea is to take all degree-$k$ monomials in the paired coordinates, spanning the subspace $V^k \subseteq K_1 \times K_2$. Because reduction mod~$p$ kills the difference of every monomial on both sides, the monomial lattice $\Lambda'$ lies in the kernel of $\Lambda \to \overline{\F}_p$. To force the index $[\Lambda : \Lambda'] \ge p^n$, we need $V^k$ to \emph{split as a direct sum $W_1 \oplus W_2$ where at least one side equals its entire field $K_i$}---so that $K_i$ can move independently of the other side and surject onto all of $\F_{p^n}$! Controlling how fast $U^k$ grows to fill $K_i$ is precisely the linear analogue of Kneser's theorem from additive combinatorics (cf.\ Hou--Leung--Xiang~\cite{HLX2002} and Bachoc--Serra--Z\'emor~\cite{BSZ2018}), while the exact failure mode $W^2 = W$ in Case~2 is literally the definition of a field isomorphism $\phi : K_1 \xrightarrow{\sim} K_2$ matching $P_1$ to $P_2$!}

In ordinary NFS descent, two coprime polynomials sharing a degree-$n$ factor modulo $p$ have resultant divisible by $p^n$. To generalize that resultant lower bound to arbitrary projective coordinate tuples $P_i = (a_{i1} : \cdots : a_{is}) \in \PP^{s-1}(\overline{\Q})$ without assuming polynomial or curve structure, we use short multiplicative powers of the joint coordinate span $V \subset K_1 \times K_2$. The combinatorial engine is a self-contained weak form of the linear Kneser theorem for field extensions.

\begin{lemma}[Linear Kneser Expansion in Number Fields]\label{lem:linear-kneser}
Let $K/\Q$ be a field extension of finite degree $d$, and let $U \subseteq K$ be a $\Q$-subspace of dimension $u = \dim_\Q U$ such that $1 \in U$ and $U$ generates $K$ as a field. For subspaces $A, B \subseteq K$, let $AB = \Span_\Q\{ab : a \in A, b \in B\}$. Then
\begin{equation}\label{eq:linear-kneser}
  U^{\lceil 2d/u \rceil} = K.
\end{equation}
\end{lemma}

\begin{proof}
If $U = K$,~\eqref{eq:linear-kneser} holds trivially. Otherwise, let $c$ be the minimum of $\dim(AU) - \dim A$ over all nonzero $\Q$-subspaces $A \subset K$ with $AU \ne K$, and choose such an $A$ of minimal dimension $a = \dim A$. Scaling $A$ by the inverse of any nonzero element preserves $\dim A$ and $\dim(AU)$, so we may assume $1 \in A$. Testing $1$-dimensional subspaces shows $c \le u - 1$.

Fix any nonzero $\Q$-linear functional $f : K \to \Q$; the pairing $(x, y) \mapsto f(xy)$ is nondegenerate on $K$. Put $B = (AU)^\perp$, which is nonzero (since $AU \ne K$) and satisfies $BU \subseteq A^\perp$ (hence $BU \ne K$). Therefore
\[
  c \le \dim(BU) - \dim B \le (d - a) - (d - a - c) = c,
\]
so $B$ also achieves the minimum growth $c$. By minimality of $a$, $a \le \dim B = d - a - c$, i.e.\ $2a + c \le d$.

Now take any nonzero $v \in A$. Both $A$ and $vA$ contain $v$ (since $1 \in A$), so $A \cap vA \ne 0$, while $AU \cap vAU \supseteq vU$ has dimension $\ge u$. Hence
\[
  \dim\bigl((A + vA)U\bigr) = \dim(AU + vAU) \le 2(a + c) - u \le 2a + c - 1 < d,
\]
so $(A + vA)U \ne K$. Since $(A \cap vA)U \subseteq AU \cap vAU$, summing the growth of $A + vA$ and $A \cap vA$ gives
\begin{align*}
  \bigl(\dim(A + vA)U - \dim(A + vA)\bigr) &+ \bigl(\dim(A \cap vA)U - \dim(A \cap vA)\bigr) \\
  &\le \dim(AU) + \dim(vAU) - \dim A - \dim(vA) = 2c.
\end{align*}
Because both terms on the left are at least $c$, equality holds throughout; in particular $A \cap vA$ achieves growth $c$. Minimality of $a = \dim A$ forces $A \cap vA = A$, i.e.\ $vA = A$ for every $0 \ne v \in A$, so $A$ is a proper subfield of $K$. Because $U$ generates $K$ and $A \ne K$, $AU$ is an $A$-vector space strictly larger than $A$, so $\dim_\Q(AU) \ge 2a$, giving $c \ge a$; simultaneously $\dim(AU) \ge \dim U = u$ gives $c \ge u - a$. Averaging yields $c \ge u/2$. Starting from $U^0 = \Q$ (dimension $1$), each multiplication by $U$ increases dimension by at least $u/2$ until reaching $K$, proving~\eqref{eq:linear-kneser}.
\end{proof}

\begin{theorem}[Projective-Coordinate Contact Height Bound]\label{thm:projective-contact}
Let $P_1, P_2 \in \PP^{s-1}(\overline{\Q})$ be two projective points represented by nonzero tuples $(a_{i1}, \dots, a_{is})$ ($i = 1, 2$). Suppose there exist places $\mathfrak{p}_i \mid p$ and residue embeddings into $\overline{\F}_p$ under which $P_1$ and $P_2$ reduce to the \emph{same} projective point $\bar P \in \PP^{s-1}(\overline{\F}_p)$ whose field of definition over $\F_p$ has degree $n$ (in particular, one side may undergo any Frobenius twist prior to comparison). Normalize both tuples by dividing by a common coordinate that is a unit at both $\mathfrak{p}_1, \mathfrak{p}_2$ (say $a_{i1} = 1$), let $K_i = \Q(a_{i2}, \dots, a_{is})$, $d_i = [K_i:\Q]$, and $D = d_1 + d_2$.

Define the fractional ideals $J_i = \sum_{j=1}^s \cO_{K_i} a_{ij}$ and the degree-weighted logarithmic projective heights (for $b \in \{2, \infty\}$, summing over all embeddings $\sigma : K_i \hookrightarrow \C$ with conjugate pairs counted twice)
\begin{equation}\label{eq:proj-heights}
  L_{i,\sigma,\infty} = \max_{1\le j\le s} |\sigma a_{ij}|, \qquad
  L_{i,\sigma,2} = \Bigl(\sum_{j=1}^s |\sigma a_{ij}|^2\Bigr)^{1/2}, \qquad
  E_{i,b} = \sum_{\sigma} \ln L_{i,\sigma,b} - \ln NJ_i,
\end{equation}
and put $E_b = E_{1,b} + E_{2,b}$ (scale-invariant and nonnegative). Let
\[
  V = \Span_\Q\bigl\{(a_{1j}, a_{2j}) : 1 \le j \le s\bigr\} \subset K_1 \times K_2, \qquad t = \dim_\Q V.
\]
If there is \emph{no} field isomorphism $\phi : K_1 \xrightarrow{\sim} K_2$ mapping $P_1$ coordinatewise to $P_2$, then there exists an integer $1 \le k \le 9D/t$ such that
\begin{equation}\label{eq:proj-contact}
  n\ln p \le k E_2, \qquad n\ln p \le k E_\infty + \frac{D}{2}\ln D.
\end{equation}
\end{theorem}

\begin{proof}
\textbf{Step 1: Direct-sum lift $V^k = W_1 \oplus W_2$ with one full side.}
Since $(1, 1) \in V$, let $U_i \subseteq K_i$ be the projection of $V$ to $K_i$ and $t_i = \dim_\Q U_i$, so $1 \in U_i$, $U_i$ generates $K_i$, and $t \le t_1 + t_2$. We produce an integer $1 \le k \le 9D/t$ such that
\begin{equation}\label{eq:direct-sum-lift}
  V^k = W_1 \oplus W_2 \subseteq K_1 \times K_2, \qquad \text{with } W_1 = K_1 \text{ or } W_2 = K_2.
\end{equation}
\emph{Case 1:} $t_1 < t$ or $t_2 < t$. Choose $i \in \{1, 2\}$ with $t_i \ge t/2$ and $t_{3-i} < t$ (if one side has $t_{3-i} < t$ and the other has $t_i < t/2$, then $t \le t_1 + t_2$ forces $t_{3-i} > t/2$ and $t_i < t$, so swap $i$). Because $t_{3-i} < t$, $V$ contains a nonzero vector $(w, 0)$ (say for $i = 1$) supported purely on side $i$. Setting $a = \lceil 2d_i / t_i \rceil$, Lemma~\ref{lem:linear-kneser} gives $U_i^a = K_i$, so multiplying $(w, 0)$ by $V^a$ produces all of $K_i \times \{0\}$ inside $V^{a+1}$. Subtracting $K_i \times \{0\}$ decomposes $V^{a+1} = K_i \oplus W_{3-i}$, with $k = a + 1 \le \lceil 4d_i/t \rceil + 1 \le 6D/t$.

\emph{Case 2:} $t_1 = t_2 = t$. Put $a = \max_i \lceil 2d_i / t \rceil$ and $W = V^a$. By Lemma~\ref{lem:linear-kneser}, both projections of $W$ surject onto $K_1$ and $K_2$. If either projection fails to be injective, then $W$ contains a pure one-sided nonzero vector, and multiplying it by $W$ yields $W^2 = K_1 \oplus K_2$ ($k = 2a \le 6D/t$). Otherwise, both projections are bijective, so $W$ is the graph of a $\Q$-linear bijection $\phi : K_1 \to K_2$ sending $1 \mapsto 1$ and $a_{1j} \mapsto a_{2j}$. If $W^2 = W$, then $\phi$ would be a field isomorphism mapping $P_1 \mapsto P_2$, contrary to hypothesis! Hence $W^2 \supsetneq W$, so $W^2$ contains a nonzero one-sided vector, and multiplying by $W$ gives $W^3 = K_1 \oplus K_2$ with $k = 3a \le 9D/t$.

\textbf{Step 2: Lattice covolume and common reduction.}
Let $r_i = \dim_\Q W_i \ge 1$ (since $(1,1) \in V^k$) and $r = r_1 + r_2 \le D$. Define the full-rank lattice $\Lambda_i = W_i \cap J_i^k \subset W_i$ and $\Lambda = \Lambda_1 \oplus \Lambda_2$. Let $\Lambda' \subseteq \Lambda$ be the $\Z$-span of all ordered degree-$k$ monomials $\bigl(\prod_{\nu=1}^k a_{1,j_\nu},\, \prod_{\nu=1}^k a_{2,j_\nu}\bigr)$. By~\eqref{eq:direct-sum-lift}, $\Lambda'$ has full rank $r$ in $W_1 \oplus W_2$.

Because $a_{i1} = 1$ and every $a_{ij}$ is integral at $\mathfrak{p}_i$, $J_i$ is a unit ideal at $\mathfrak{p}_i$. Consider the additive homomorphism $\Lambda \to \overline{\F}_p$ that reduces both components modulo $\mathfrak{p}_1, \mathfrak{p}_2$, embeds them into $\overline{\F}_p$, and takes their difference. Since every monomial evaluates identically on both sides in $\overline{\F}_p$, $\Lambda'$ lies in its kernel. On the side with $W_i = K_i$, $\Lambda_i = J_i^k$ surjects onto the entire residue field of $\mathfrak{p}_i$, which contains the degree-$n$ subfield $\F_{p^n}$ generated by the coordinates of $\bar P$. Therefore
\begin{equation}\label{eq:contact-index}
  [\Lambda : \Lambda'] \ge p^n.
\end{equation}

\textbf{Step 3: Rescaled Euclidean covolume comparison.}
First take $b = 2$. Equip $K_i \otimes_\Q \R$ with the standard Euclidean metric across all $d_i$ embeddings (conjugate pairs counted twice), and rescale embedding $\sigma$ by the positive factor $(r_i/d_i)^{1/2} L_{i,\sigma,2}^{-k}$ (equal on conjugate pairs). For any nonzero $w \in \Lambda_i \subseteq J_i^k$, the norm inequality $\prod_\sigma |\sigma w| = |N_{K_i/\Q} w| \ge NJ_i^k$ and AM--GM yield rescaled Euclidean length
\[
  \|w\|_{\mathrm{sc}} = \Bigl(\frac{r_i}{d_i}\sum_\sigma |\sigma w|^2 L_{i,\sigma,2}^{-2k}\Bigr)^{1/2}
  \ge \sqrt{r_i}\Bigl(\prod_\sigma |\sigma w| L_{i,\sigma,2}^{-k}\Bigr)^{1/d_i}
  \ge \sqrt{r_i}\exp\Bigl(-\frac{k E_{i,2}}{d_i}\Bigr).
\]
Disjoint open balls of half the shortest-vector length around points of $\Lambda_i$ inside the $r_i$-dimensional space $W_i \otimes \R$ each contain an inscribed cube of side-length $r_i^{-1/2}\cdot \sqrt{r_i}\exp(-kE_{i,2}/d_i) = \exp(-kE_{i,2}/d_i)$, giving
\[
  \det \Lambda_i \ge \exp\Bigl(-\frac{k r_i E_{i,2}}{d_i}\Bigr) \ge \exp(-k E_{i,2}),
\]
and hence $\det\Lambda = \det\Lambda_1 \det\Lambda_2 \ge \exp(-k E_2)$. On the other hand, summing the squared rescaled lengths over \emph{all} $s^k$ ordered monomials $v$ gives
\[
  \sum_{v} \|v\|_{\mathrm{sc}}^2
  = \sum_{i=1}^2 \frac{r_i}{d_i}\sum_{\sigma : K_i \hookrightarrow \C} L_{i,\sigma,2}^{-2k} \Bigl(\sum_{j=1}^s |\sigma a_{ij}|^2\Bigr)^k
  = r_1 + r_2 = r.
\]
Picking any $r$ linearly independent monomials $v_1, \dots, v_r \in \Lambda'$, Hadamard's inequality and AM--GM give
\[
  \det \Lambda' \le \prod_{\mu=1}^r \|v_\mu\|_{\mathrm{sc}}
  \le \Bigl(\frac{1}{r}\sum_{\mu=1}^r \|v_\mu\|_{\mathrm{sc}}^2\Bigr)^{r/2} \le 1.
\]
Combining with~\eqref{eq:contact-index} gives $p^n e^{-k E_2} \le [\Lambda : \Lambda']\det\Lambda = \det\Lambda' \le 1$, proving the first inequality of~\eqref{eq:proj-contact}.

For $b = \infty$, use the rescaling $(r_i/d_i)^{1/2} L_{i,\sigma,\infty}^{-k}$. The lower bound becomes $\det\Lambda \ge \exp(-k E_\infty)$, while every monomial vector $v$ has $|\sigma v_i| \le L_{i,\sigma,\infty}^k$ at every embedding $\sigma$, so $\|v\|_{\mathrm{sc}} \le \sqrt{r_1 + r_2} = \sqrt{r}$. Hadamard's inequality gives $\det\Lambda' \le r^{r/2} \le D^{D/2}$, yielding $p^n e^{-k E_\infty} \le D^{D/2}$ and thus the second inequality of~\eqref{eq:proj-contact}.
\end{proof}

\intuition{Why the Rescaled Metric $(r_i/d_i)^{1/2} L_{i,\sigma,b}^{-k}$ Is So Clean}{Different archimedean embeddings $\sigma$ of $K_i$ can have wildly different scales $L_{i,\sigma,b}$. Multiplying each coordinate $\sigma$ by $L_{i,\sigma,b}^{-k}$ \emph{normalizes every embedding to unit scale simultaneously}: in the $b = 2$ norm, the sum of squared lengths of all $s^k$ degree-$k$ monomials becomes identically $r$, so AM--GM bounds the Hadamard volume of any $r$ independent monomials by $1$ (with \emph{zero} $D^{D/2}$ loss!), while the price of rescaling shows up cleanly in the lower bound $\det\Lambda \ge e^{-k E_2}$ via the product formula $|N_{K_i/\Q} w| \ge NJ_i^k$. In the $b = \infty$ norm, each monomial only satisfies $|\sigma v_i| L_{i,\sigma,\infty}^{-k} \le 1$, which costs the extra $\sqrt{r}$ per column and produces the $\frac{D}{2}\ln D$ term.}

\subsection{Matching-Box Cardinality and Reachable-Prime Obstruction}\label{sec:matching-box}

Theorem~\ref{thm:projective-contact} immediately restricts how many distinct matching pairs---and how many distinct large primes---can ever sit inside a joint height budget $H$, regardless of how the two number fields were engineered.

\begin{theorem}[Matching-Box Cardinality and Reachable-Prime Barrier]\label{thm:matching-box}
Let $p \to \infty$ be an odd prime, $L = \ln p$, $n = p^{o(1)}$, and $x = nL$. Consider any nonempty finite set of matching pairs
\[
  \cA = \{(a_{1j}, a_{2j})\}_{1 \le j \le s}
\]
lying in two arbitrary number fields of degrees $O(n)$ (possibly tailored to the input), where at fixed places above $p$ all entries are units and reduce to equal elements of $\F_{p^n}^\times$ (possibly up to a fixed Frobenius twist on one side). Normalize by dividing each side by its first entry so $(a_{11}, a_{21}) = (1, 1)$, let $K_i$ be the field generated by the ratios on side $i$ ($d_i = [K_i:\Q]$), and let $H = E_{1,\infty} + E_{2,\infty}$ be the joint projective height~\eqref{eq:proj-heights}. (For example, if all side-$i$ elements lie in a shared fractional ideal $I_i$ with $|\sigma a_{ij}| \le R_{i,\sigma}$, then $H \le \sum_i (\sum_\sigma \ln R_{i,\sigma} - \ln NI_i)$.) Then one of the following three alternatives holds:
\begin{enumerate}
  \item \textbf{Proper subfield degeneracy:} all reduced ratios lie in a proper subfield $\F_{p^r} \subsetneq \F_{p^n}$, so under the cyclotomic torus projection $z \mapsto z^{(p^n-1)/\Phi_n(p)}$ every element of $\cA$ maps to the same point.
  \item \textbf{Isomorphic pair degeneracy:} there is a $\Q$-isomorphism $\phi : K_1 \xrightarrow{\sim} K_2$ with $\phi(a_{1j}) = a_{2j}$ for all $j$, so the homomorphism $(x, y) \mapsto x\,\phi^{-1}(y)$ annihilates every ratio column $(a_{1j}, a_{2j}^{-1})$ simultaneously.
  \item \textbf{Exponentially scarce matching pairs and primes:} letting $t = \dim_\Q\Span_\Q(\cA)$ and counting distinct pairs only,
  \begin{equation}\label{eq:matching-box}
    t \ll \frac{H}{L}, \qquad \ln\#\cA \ll \frac{H}{L} + \frac{H^2}{x},
  \end{equation}
  and the total number of finite places (on either side) lying above rational primes $q \ge e^Y$ ($Y > 0$) that appear in the support of any ratio $a_{ij}/a_{ij'}$ is at most
  \begin{equation}\label{eq:matching-primes}
    \frac{H}{Y}\exp\Bigl(O\Bigl(\frac{H}{L} + \frac{H^2}{x}\Bigr)\Bigr).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
If neither~(1) nor~(2) holds, then the reduced ratios generate $\F_{p^n}$, so $d_i \ge n$ and $D = d_1 + d_2 \asymp n$, whence $(D/2)\ln D = o(x)$. Theorem~\ref{thm:projective-contact} gives $x = nL \le (9D/t)H + o(x)$, forcing $t \ll H/L$. Now apply the $b = \infty$ rescaling of Theorem~\ref{thm:projective-contact} directly at $k = 1$: on side $i$, rescaling each embedding $\sigma$ by $L_{i,\sigma,\infty}^{-1}$ gives every $a_{ij}$ Euclidean length $\le \sqrt{d_i}$, whereas every nonzero difference $a_{ij} - a_{ij'} \in J_i$ has rescaled length $\ge \sqrt{d_i}\exp(-E_{i,\infty}/d_i)$. Since the side-$i$ vectors span a real subspace of dimension at most $t$, sphere packing inside the ball of radius $\sqrt{d_i}$ yields at most $(1 + 2\exp(E_{i,\infty}/d_i))^t \le \exp(t(\ln 3 + E_{i,\infty}/d_i))$ distinct side-$i$ values. Multiplying both sides and using $d_i \ge n$, $t \ll H/L$ proves~\eqref{eq:matching-box}. Finally, stripping the shared ideal $J_i$ leaves integral ideals $\fa_{ij} = (a_{ij})J_i^{-1}$ of log-norm $\le E_{i,\infty}$, each divisible by at most $E_{i,\infty}/Y$ places above rational primes $q \ge e^Y$; summing over all $\#\cA$ pairs yields~\eqref{eq:matching-primes}.
\end{proof}

\takeaway{Impact on the $L_Q[1/3]$ Last-Level Budget}{Suppose an algorithm attempts to push last-level $e^{O(Y)}$-smooth relation finding ($\ln x = o(Y)$, $Y = o(L)$) into $n \ge (L/\ln L)^2$ while keeping the joint height budget $H = O(Y^2/\ln x)$ needed to control the smoothness factor count. Whenever $Y = o(x^{1/3}\ln^{2/3} x)$---which holds automatically for all $Y = o(L)$ once $n \ge (L/\ln L)^2$---we have $H = o(\min\{LY, \sqrt{xY}\})$, so~\eqref{eq:matching-primes} caps reachable primes $\ge e^Y$ at $\exp(o(Y))$ (even across $\exp(o(Y))$ arbitrary tailored field pairs!). Reaching $\exp(\Omega(Y))$ distinct large primes forces $H = \Omega(\min\{LY, \sqrt{xY}\})$---for example, at $n = L^{3+o(1)}$ and $Y = L^{1/2}$, this requires $H \gg L^{3/2}$ against a smoothness budget of only $O(L/\ln L)$.}

\begin{example}[Necessity of Alternative~(2): Conjugate Cyclotomic Tables]\label{ex:conjugate-table}
Alternative~(2) cannot be dropped. Choose an odd prime $r$ and a prime $p$ that is a primitive root modulo $r$ (such that $n = r - 1 = p^{o(1)}$, abundant by Dirichlet's theorem). Take $K_1 = K_2 = \Q(\zeta_r)$ with the same inert prime above $p$, and put $\cA = \{(\zeta_r^j, \zeta_r^j) : 0 \le j < r\}$. Then $H = 0$ identically, yet the reduced ratios generate the full extension $\F_{p^n}$ (ruling out Alternative~(1)).
\end{example}

\section{High-Dimensional Lehmer Lower Bounds and Individual-Height Barriers}\label{sec:lehmer}

Theorem~\ref{thm:matching-box} still measured a \emph{joint} height $H$ across the entire matching box $\cA$: an algorithm could attempt to escape it by giving each column its own moving denominator or its own archimedean spike (e.g.\ taking $1/q$ across distinct small primes $q$ inflates the shared denominator ideal $J_i$ even though every individual element has small height). In this section we abolish shared denominators, shared archimedean boxes, and even the second number field: working inside a \emph{single arbitrary degree-$d$ number field $K$} and charging each element $z \in K^\times$ purely by its own Weil height $B_K(z) = d\,h(z)$, we prove that low-height elements collapse to a bounded-rank subgroup!

\subsection{Self-Contained High-Dimensional Lehmer Lower Bound}\label{sec:small-heights}

The engine is a multidimensional Lehmer lower bound in the spirit of Amoroso--David~\cite{AmorosoDavid1999} (we claim no priority over~\cite{AmorosoDavid1999}; we provide a complete, self-contained proof tailored to our exact needs so that every dependence on ramified primes, composita, and Galois conjugates is completely explicit).

\begin{theorem}[High-Dimensional Lehmer Lower Bound]\label{thm:multi-lehmer}
Fix an integer $r \ge 1$. Let $\alpha = (\alpha_1, \dots, \alpha_r) \in (K^\times)^r$ be multiplicatively independent nonzero algebraic numbers lying in a single number field $K$ of degree at most $d$, write $h(\alpha) = h(1 : \alpha_1 : \cdots : \alpha_r)$ and $H = \ln(3d)$, and let $\delta(\alpha)$ be the least total degree of a nonzero polynomial in $\Q[X_1, \dots, X_r]$ vanishing at $\alpha$. Then there exist constants $c_r, C_r > 0$ depending only on $r$ such that
\begin{equation}\label{eq:multi-lehmer}
  h(\alpha) \ge \frac{c_r}{\delta(\alpha) H^{C_r}}, \qquad
  \max_{1 \le i \le r} h(\alpha_i) \gg_r d^{-1/r} H^{-C_r}.
\end{equation}
\end{theorem}

Note that the second inequality of~\eqref{eq:multi-lehmer} follows immediately from the first via $h(\alpha) \le \sum_{i=1}^r h(\alpha_i)$ and the pigeonhole bound $\delta(\alpha) \ll_r d^{1/r}$ (once $\binom{b+r}{r} > d$, the monomials of total degree $\le b$ in $\alpha_1, \dots, \alpha_r$ must be $\Q$-linearly dependent). We prove the first inequality through four self-contained lemmas. Write $[m]x = (x_1^m, \dots, x_r^m)$.

\intuition{Bird's-Eye Story of the Four-Gear Proof of Theorem~\ref{thm:multi-lehmer}}{If you have never read a multidimensional Lehmer proof before, the four lemmas below can look intimidating in isolation---yet together they form a remarkably clear mechanical clockwork (illustrated in Figure~\ref{fig:lehmer-gears}). Assume for contradiction that $h(\alpha)$ is tiny. \textbf{Gear~1} uses Pl\"ucker heights and Minkowski's theorem to manufacture a nonzero integer polynomial $F$ of degree $l \approx \delta H^A$ with small coefficients ($\ln\|F\|_1 \ll_r H$) that vanishes to \emph{huge} order $T_0$ at $\alpha$. \textbf{Gear~2} exploits Frobenius mod~$q$ (via monogenic $\Z_q[\theta]$ univariate division so ramification never hurts!) to force $F$ to vanish on all prime-power images $[q]\alpha$ ($q \in \cQ_1$), then $[q_1 q_2]\alpha$, all the way through $r$ layers $\Sigma_r$, defining proper algebraic subvarieties $V_0, \dots, V_r \subsetneq \Gm^r$ with $[q]V_{j-1} \subseteq V_j$. \textbf{Gear~3} works in the \emph{opposite} direction via a determinant argument, proving that for almost all $q \in \cQ_j$, the minimal relation degree $\delta([q]\beta)$ cannot collapse by more than $H^4$---which by B\'ezout forces every image $[q]X_{j-1}$ to have large degree. \textbf{Gear~4} shows that multiplicative independence of $\beta$ makes almost all $[q]X_{j-1}$ pairwise \emph{distinct}; since their total degree would blow past B\'ezout's ceiling $l_j^{r-u}$ for $u$-dimensional components of $V_j$, at least one $[q]X_{j-1}$ is forced into a \emph{strictly higher-dimensional} component $X_j \subseteq V_j$! Repeating $r$ times pushes $\dim X_r \ge r$, contradicting $V_r \subsetneq \Gm^r$!}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  node distance=5mm and 6mm,
  gear/.style={rectangle, rounded corners=4pt, draw=primary!75, thick, fill=calloutbg, align=left, font=\footnotesize, inner sep=5pt, text width=7.3cm},
  contra/.style={rectangle, rounded corners=4pt, draw=warmaccent!85, thick, fill=originbg, align=center, font=\footnotesize, inner sep=5pt, text width=15.3cm},
  arr/.style={-{Stealth[length=2.8mm]}, thick, primary!80}
]
\node[gear] (G1) {
  \textbf{\color{primary}Gear 1: Auxiliary Polynomial $F$ (Lem.~\ref{lem:lehmer-prop})}\\
  Assume $h(\alpha) \le \delta^{-1}H^{-C}$. Pl\"ucker height + Hodge star + Minkowski yield $F$ of degree $l = \lceil\delta H^A\rceil$, $\ln\|F\|_1 \ll_r H$, vanishing to order $T_0$ at $\alpha$.
};
\node[gear, right=of G1] (G2) {
  \textbf{\color{primary}Gear 2: Frobenius Lift (Lems.~\ref{lem:ramified-mult}--\ref{lem:lehmer-prop})}\\
  Local $\cO_E = \Z_q[\theta]$ division preserves full $q^{-T}$ at ramified places $\implies$ $F$ vanishes on $\Sigma_0 \to \cdots \to \Sigma_r$, giving proper $V_j \subsetneq \Gm^r$ with $[q]V_{j-1} \subseteq V_j$.
};
\node[gear, below=7mm of G1] (G3) {
  \textbf{\color{primary}Gear 3: Degree Non-Collapse (Lem.~\ref{lem:degree-noncollapse})}\\
  Mod-$q$ column ops with $G^U$ and $|G(y_i)|_v \le q^{-1/q}$ force $\delta([q]\beta) \ge \delta(\beta)/H^4$ for $(1 - O_r(H^{-2}))$ of $q \in \cQ_j$, keeping $\deg([q]X_{j-1})$ large.
};
\node[gear, below=7mm of G2] (G4) {
  \textbf{\color{primary}Gear 4: Toric Separation (Lem.~\ref{lem:toric-powering})}\\
  Stabilizer bound $b_S \le (\deg Z)^{r+1}$ + merging bound $\prod a_q \le a$ + character height $q h(\beta^b)$ make $\gg H^{B_j}/\ln H$ images $[q]X_{j-1}$ pairwise distinct.
};
\node[contra, below=7mm of $(G3.south)!0.5!(G4.south)$] (END) {
  \textbf{\color{warmaccent}Forced Dimension Ascent \& Contradiction:} Too many distinct large-degree images $[q]X_{j-1} \subseteq V_j$ exceed B\'ezout's degree cap $l_j^{r-u}$ $\implies$ some $[q]X_{j-1}$ enters a component $X_j$ of dimension $\ge \dim X_{j-1} + 1$. After $r$ layers, $\dim X_r \ge r$, contradicting $V_r \subsetneq \Gm^r$!
};
\draw[arr] (G1.east) -- (G2.west);
\draw[arr] (G2.south) -- (G4.north);
\draw[arr] (G1.south) -- (G3.north);
\draw[arr] (G3.south) -- (G3.south |- END.north);
\draw[arr] (G4.south) -- (G4.south |- END.north);
\end{tikzpicture}
\caption{Clockwork structure of the self-contained proof of Theorem~\ref{thm:multi-lehmer}: Gears~1--2 trap all prime-power orbits inside proper subvarieties $V_j \subsetneq \Gm^r$, while Gears~3--4 generate too many distinct high-degree images $[q]X_{j-1}$, forcing dimension up by $+1$ at every layer.}
\label{fig:lehmer-gears}
\end{figure}

\begin{lemma}[Full Multiplicity Preservation at Ramified Primes]\label{lem:ramified-mult}
Let $F \in \Z[X_0, \dots, X_r]$ be homogeneous of degree $l$ vanishing to order at least $T$ at $z = (1 : \beta_1 : \cdots : \beta_r)$. Then for every rational prime $q$ and every place $v \mid q$ of $\overline{\Q}$,
\begin{equation}\label{eq:ramified-mult}
  |F(1, [q]\beta)|_v \le q^{-T}\max\bigl(1, |\beta_1|_v, \dots, |\beta_r|_v\bigr)^{ql}.
\end{equation}
\end{lemma}

\begin{proof}
Divide $z$ by a coordinate of maximal $v$-adic modulus to obtain a locally integral vector $y = (y_0, \dots, y_r)$ with $\max_i |y_i|_v = 1$. By homogeneity, every Hasse derivative of $F$ of total order $< T$ vanishes at $y$. Let $E/\Q_q$ be a finite extension containing $y_0, \dots, y_r$. Its ring of integers is monogenic: $\cO_E = \Z_q[\theta]$ (take $\theta = \omega + \pi$ where $\omega$ is the Teichm\"uller lift of a generator of the residue field $\F_{q^f}$ and $\pi$ is a uniformizer; repeated $q^f$-th powers of $\theta$ converge to $\omega$ in the closed finite $\Z_q$-module $\Z_q[\theta]$, recovering both $\omega$ and $\pi$, hence all of $\cO_E$).

Write $y_i = A_i(\theta)$ with $A_i \in \Z_q[Z]$, and let $P \in \Z_q[Z]$ be the monic minimal polynomial of $\theta$ over $\Q_q$. For any Hasse derivative $G$ of $F$ of total order $j < T$, the univariate polynomial $G(A_0(Z), \dots, A_r(Z)) \in \Z_q[Z]$ vanishes at $\theta$ to order at least $T - j$, hence is divisible in $\Z_q[Z]$ by $P(Z)^{T-j}$ (since $P$ is monic). Because $P(\theta^q) \equiv P(\theta)^q = 0 \pmod{q\cO_E}$, we have $G(A_0(\theta^q), \dots, A_r(\theta^q)) \in q^{T-j}\cO_E$. Simultaneously $y_i^q - A_i(\theta^q) \in q\cO_E$. Expanding $F(y_0^q, \dots, y_r^q)$ via the denominator-free Hasse--Taylor expansion around $(A_0(\theta^q), \dots, A_r(\theta^q))$ places every term in $q^{T-j}\cdot q^j\cO_E = q^T\cO_E$ (for $j < T$) and in $q^T\cO_E$ (for $j \ge T$). Restoring the normalizing factor gives~\eqref{eq:ramified-mult}.
\end{proof}

\intuition{Why Monogenic Univariate Division Matters}{Writing merely $F(y^q) \equiv F(y)^q = 0 \pmod{q}$ only gives one power of $q$ (not $q^T$), while reducing modulo the maximal ideal $\mathfrak{m}_E^T$ would lose the ramification index $e(E/\Q_q)$! Passing to univariate polynomials over $\Z_q$ via $\cO_E = \Z_q[\theta]$ extracts the full \emph{rational} prime power $q^{-T}$ uniformly over arbitrary ramification.}

Now assume $H = \ln(3d)$ is sufficiently large (bounded $d$ is handled at the end by Lemma~\ref{lem:measure-gap}). Set $\delta = \delta(\alpha)$,
\begin{equation}\label{eq:lehmer-params}
  T_j = \lceil H^{2(r-j)+4} \rceil \quad (0 \le j \le r), \qquad
  A = 4r + 16, \qquad l = \lceil \delta H^A \rceil,
\end{equation}
and define constants $B_r, B_{r-1}, \dots, B_1$ recursively backwards by
\begin{equation}\label{eq:lehmer-Bj}
  B_j = 100(r + 1)\Bigl(A + 10r + 10 + \sum_{a > j} B_a\Bigr).
\end{equation}
Let $\cQ_j$ be the set of rational primes in $[H^{B_j}, 2H^{B_j}]$, and let $\Sigma_j$ be the set of all points obtained by raising every Galois conjugate of $\alpha$ coordinatewise to power $m_1\cdots m_j$ with $m_a \in \{1\} \cup \cQ_a$. Assume for contradiction that
\begin{equation}\label{eq:lehmer-contra}
  h(\alpha) \le \delta^{-1} H^{-C}, \qquad C = A + 10 + \sum_{j=1}^r B_j,
\end{equation}
so that $l h(\beta) \le 1$ for every $\beta \in \Sigma_r$.

\begin{lemma}[Auxiliary Polynomial and Inductive Propagation]\label{lem:lehmer-prop}
Under~\eqref{eq:lehmer-contra}, there exists a nonzero homogeneous polynomial $F \in \Z[X_0, \dots, X_r]$ of degree $l$ with $\ln\|F\|_1 \ll_r H$ that vanishes to order at least $T_j$ at $(1 : \beta)$ for every $\beta \in \Sigma_j$ ($0 \le j \le r$). In particular, $\delta(\beta) \le l$ for all $\beta \in \Sigma_r$.
\end{lemma}

\begin{proof}
Let $N = \binom{l + r}{r}$, and assemble the matrix over $\overline{\Q}$ imposing the vanishing of all Hasse derivatives of order $< T_0$ at all Galois conjugates of $(1 : \alpha)$. Its row space is defined over $\Q$. Multiplying the $T_0$-th power of a homogenized minimal relation of degree $\delta$ by all homogeneous polynomials of degree $l - T_0\delta$ lies in the kernel, so the rank $s$ satisfies $s \le N - \binom{l - T_0\delta + r}{r}$, giving $s/N = O_r(H^{-2r-12})$. Choose $s$ linearly independent rows; each row has projective height $\le l h(\alpha) + T_0\ln(l + 1)$ (from binomial coefficients and monomial degrees), so taking maximal $s \times s$ minors (bounding finite places by the maximum and archimedean places with a factor $s! \le N^s$) gives Pl\"ucker height $\le s(l h(\alpha) + T_0\ln(l + 1) + \ln N)$. Writing the primitive integer exterior product of a saturated basis of the $\Q$-row space, the Hodge star maps it to the primitive integer exterior product of the orthogonal integer kernel lattice $\Lambda_{\ker} \subset \Z^N$; by Cauchy--Binet, $\det \Lambda_{\ker}$ equals the Euclidean norm of this exterior vector, so $\ln\det\Lambda_{\ker} \le s(l h(\alpha) + T_0\ln(l + 1) + 2\ln N)$. By Minkowski's first theorem, $\Lambda_{\ker}$ contains a nonzero $F$ with
\[
  \ln\|F\|_1 \le O(\ln N) + \frac{s}{N - s}\bigl(l h(\alpha) + T_0\ln(l + 1) + 2\ln N\bigr) = O_r(H).
\]
Now proceed by induction on $j = 1, \dots, r$. Assume $F$ vanishes to order $\ge T_{j-1}$ on $\Sigma_{j-1}$. Take $q \in \cQ_j$, $\beta \in \Sigma_{j-1}$, and any Hasse derivative $G$ of $F$ of total order $b < T_j$. Applying Lemma~\ref{lem:ramified-mult} to $G$ (which vanishes to order $\ge T_{j-1} - b$ at $(1 : \beta)$), if $G(1, [q]\beta) \ne 0$, the product formula yields
\[
  0 \le \ln\|F\|_1 + b\ln(l + 1) + l h([q]\beta) - (T_{j-1} - b)\ln q.
\]
Since $\ln\|F\|_1 \ll_r H$, $l h([q]\beta) \le 1$, $\ln(l+1) = O_r(H)$, and $T_{j-1}/T_j \sim H^2$, the right-hand side is strictly negative for large $H$, forcing $G(1, [q]\beta) = 0$. Hence $F$ vanishes to order $\ge T_j$ on $\Sigma_j$. At $j = r$, $T_r \ge 1$ gives $\delta(\beta) \le l$.
\end{proof}

\begin{lemma}[Non-Collapse of Minimal Relation Degree]\label{lem:degree-noncollapse}
For every $1 \le j \le r$ and every $\beta \in \Sigma_{j-1}$, outside an $O_r(H^{-2})$ fraction of primes $q \in \cQ_j$,
\begin{equation}\label{eq:degree-noncollapse}
  \delta([q]\beta) \ge \frac{\delta(\beta)}{H^4}.
\end{equation}
\end{lemma}

\begin{proof}
Set $b = \delta(\beta) - 1$ and $R = \binom{b+r}{r}$; we may assume $b + 1 > H^4$, otherwise~\eqref{eq:degree-noncollapse} is trivial. Because the $R$ homogeneous degree-$b$ monomials evaluated at $(1 : \beta)$ are $\Q$-linearly independent, there exist $R$ Galois conjugates $z_i = (1 : \beta^{(i)})$ ($1 \le i \le R$) whose Vandermonde-type matrix $(z_i^\nu)_{i, \nu}$ has nonzero determinant $D$.

Suppose $q \in \cQ_j$ is \emph{bad}, meaning there is a nonzero primitive homogeneous polynomial $G \in \Z[X_0, \dots, X_r]$ of degree $g < (b + 1)/H^4$ vanishing at $[q]z_i$ for all $i$. At any place $v \mid q$, normalizing each row $z_i$ by its $v$-adically largest coordinate gives a locally integral point $y_i$ satisfying $G(y_i)^q \equiv G([q]y_i) = 0 \pmod{q}$, hence $|G(y_i)|_v \le q^{-1/q}$ (note we preserve the exact $1/q$ exponent without any erroneous inverse-Frobenius congruence). Put $U = \lfloor H^3 \rfloor$, so $Ug \le b/2$. The homogeneous polynomials $G^U \cdot m$ (as $m$ runs over degree-$(b - Ug)$ monomials) are $\F_q$-linearly independent because $G$ is primitive and $\F_q[X_0, \dots, X_r]$ is an integral domain; they number $\binom{b - Ug + r}{r} \ge c'_r R$ for a constant $c'_r > 0$. Completing these coefficient vectors to a unimodular (mod-$q$-invertible) integer column transformation leaves $|D|_v$ invariant while making at least $c'_r R$ transformed columns have $v$-adic entries $\le q^{-U/q}$ on each normalized row. Thus
\[
  |D|_v \le q^{-c'_r R U / q} \prod_{i=1}^R \|z_i\|_v^b.
\]
We may choose a different column transformation for each bad prime $q$ on the \emph{same} determinant $D$, bounding all other finite places trivially and archimedean places with $R!$. Applying the product formula in a normal closure of $\Q(\beta)$ and dividing by $R$ gives
\[
  c'_r U \sum_{\text{bad } q \in \cQ_j} \frac{\ln q}{q} \le \ln R + b h(\beta) = O_r(H),
\]
using $\delta(\beta) \ll_r d^{1/r}$ and $b h(\beta) \le l h(\beta) \le 1$. By the prime number theorem on $[H^{B_j}, 2H^{B_j}]$, the bad primes form an $O_r(H/U) = O_r(H^{-2})$ fraction of $\cQ_j$.
\end{proof}

\intuition{Avoiding the Tempting ``Inverse-Frobenius'' Trap}{From $G(y_i)^q \equiv G([q]y_i) = 0 \pmod{q}$, it is fatally tempting to write ``therefore $G(y_i) \equiv 0 \pmod{q}$''---which is \textbf{false} in a ramified $q$-adic ring! Indeed, $x^q \in q\cO_v$ only implies $|x|_v \le q^{-1/q}$ (for instance, $\pi = q^{1/q}$ satisfies $\pi^q = q \equiv 0 \pmod{q}$ yet $|\pi|_v = q^{-1/q}$). Lemma~\ref{lem:degree-noncollapse} completely avoids that pitfall by taking the exact safe bound $|G(y_i)|_v \le q^{-1/q}$ and raising $G$ to the power $U = \lfloor H^3 \rfloor$: because $\sum_{q \in \cQ_j} \frac{\ln q}{q} \asymp 1$ on every dyadic interval $[H^{B_j}, 2H^{B_j}]$, even the tiny $1/q$ factor sums across bad primes to a constant multiple of the bad-prime \emph{fraction}, so $U \asymp H^3$ beats $O_r(H)$ by the required $H^{-2}$ factor with zero ramification assumptions!}

\begin{lemma}[Toric Degree Bounds and Powering Separation]\label{lem:toric-powering}
Work inside the algebraic torus $\Gm^r$ with degrees measured by projective closures in $\PP^r$.
\begin{enumerate}
  \item If $X \subseteq \Gm^r$ is a $\Q$-irreducible subvariety of dimension $u$ containing $\beta$, then $\deg X \ge \delta(\beta)^{r-u}/r!$.
  \item If $V \subseteq \Gm^r$ is the common zero locus of a family of polynomials of degree $\le b$, then the sum of the degrees of all $u$-dimensional irreducible components of $V$ is at most $b^{r-u}$.
  \item Suppose $X \subseteq \Gm^r$ is $\Q$-irreducible of dimension $u < r$ and contains a multiplicatively independent point $\beta$. Then outside at most $O_r(\ln(2\deg X))$ rational primes $q$, the images $[q]X$ are pairwise distinct $\Q$-irreducible subvarieties of dimension $u$ and degree $\ge \deg X$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Take $b = \delta(\beta) - 1$. Inductively cutting each geometric component of $X$ by $b + 1$ generic hyperplanes (avoiding shared codimension-$1$ components) shows by B\'ezout's theorem that the restriction map from degree-$b$ homogeneous polynomials to $X$ is injective on a collection of at most $\deg X\,(b+1)^u$ points; hence the restriction space has dimension $\le \deg X\,(b+1)^u$. If this were $< \binom{b+r}{r}$, a nonzero $\Q$-polynomial of degree $b$ would vanish on $X$ (hence at $\beta$), contradicting $b < \delta(\beta)$. Thus $\deg X\,\delta(\beta)^u \ge \binom{\delta(\beta)-1+r}{r} \ge \delta(\beta)^r/r!$.

(2) Inductively intersect the remaining components not yet contained in $V$ with generic linear combinations of the defining equations (recording and setting aside components already inside $V$). Each step reduces codimension by $1$ and multiplies total degree by at most $b$ via B\'ezout's theorem.

(3) Let $Z$ be the geometric irreducible component of $X$ containing $\beta$; the $a$ geometric components of $X$ are Galois conjugates of $Z$, all sharing the same degree $\deg Z$ and the same dimension $v = \dim S$ of the multiplicative stabilizer $S = \{g \in \Gm^r : gZ = Z\} = \bigcap_{z \in Z} z^{-1}Z$.
\begin{itemize}
  \item \emph{Stabilizer components:} Starting from one translate $z_0^{-1}Z$ and iteratively picking $z \in Z$ avoiding the proper Zariski-closed bad locus for each current component not contained in $S$ cuts the dimension of all extraneous components in at most $r + 1$ steps; by B\'ezout's theorem, the number of connected components $b_S$ of $S$ satisfies $b_S \le (\max(1, \deg Z))^{r+1}$.
  \item \emph{Degree under $[q]$:} Exclude primes $q \mid b_S$. Then $|S \cap \mu_q^r| = q^v$, so the separable morphism $[q] : Z \to [q]Z$ has generic fiber size $q^v$; pulling back a generic hyperplane (of degree $q$ under $[q]$) gives $\deg([q]Z) = q^{u-v}\deg Z$.
  \item \emph{Avoiding component mergers:} For each prime $q$, group the $a$ geometric components into equivalence classes having the same image under $[q]$ (i.e.\ differing by a $\mu_q^r$-translate); by Galois transitivity, every class has equal size $a_q$. If $q$ is coprime to a product $m$ of earlier primes, an $[m]$-class and a $[q]$-class intersect in at most one component (the ratio of two translations modulo the stabilizer would have order dividing both $m$ and $q$, hence be trivial). Thus $\prod_q a_q \le a$, so at most $\log_2 a$ primes have $a_q > 1$.
  \item \emph{Distinctness across $q$:} Outside these $O_r(\ln(2\deg X))$ primes, $\deg([q]X) = q^{u-v}\deg X$. If $u > v$, distinct $q$ have distinct degrees. If $u = v$, then $Z$ is a translate of a proper connected subtorus $S^\circ \subsetneq \Gm^r$; pick a nonzero character $x^b$ ($b \in \Z^r \setminus \{0\}$) trivial on $S^\circ$. Then $x^b$ takes the constant value $\beta^b$ on $Z$ (and its conjugates on the conjugates of $Z$). Because $\beta$ is multiplicatively independent, $\beta^b$ is not a root of unity, so $h(\beta^b) > 0$. If $[q]X = [q']X$, then $q h(\beta^b) = h(\beta^{qb}) = h(\beta^{q'b}) = q' h(\beta^b)$, forcing $q = q'$.
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multi-lehmer}]
Define $l_r = l$ and backwards $l_{j-1} = \lceil 2 H^{B_j} \rceil l_j$, and let $V_j \subseteq \Gm^r$ be the common zero locus of all $\Q$-polynomials of degree $\le l_j$ vanishing on $\Sigma_j$. By Lemma~\ref{lem:lehmer-prop}, every $V_j$ is a proper closed subvariety of $\Gm^r$, and $[q]V_{j-1} \subseteq V_j$ for every $q \in \cQ_j$ (pulling back a degree-$\le l_j$ equation by $[q]$ has degree $\le q l_j \le l_{j-1}$).

Start with $\beta_0 = \alpha$ and a $\Q$-irreducible component $X_0$ of $V_0$ containing $\beta_0$. Inductively assume we have $\beta_{j-1} \in \Sigma_{j-1}$ inside a $\Q$-irreducible component $X_{j-1}$ of $V_{j-1}$ of dimension $u < r$ ($c = r - u \ge 1$) with $\delta(\beta_{j-1}) \ge \delta H^{-4(j-1)}$. By Lemma~\ref{lem:toric-powering}(2), $\ln(2\deg X_{j-1}) \le r\ln(2l_{j-1}) = O_r(H)$. Removing the $O_r(H)$ exceptional primes of Lemma~\ref{lem:toric-powering}(3) and the $O_r(H^{-2})$-fraction bad primes of Lemma~\ref{lem:degree-noncollapse} leaves $\gg_r H^{B_j}/\ln H$ primes $q \in \cQ_j$ whose images $[q]X_{j-1} \subseteq V_j$ are pairwise distinct $u$-dimensional $\Q$-irreducible subvarieties of degree $\ge (\delta H^{-4(j-1)})^c/r!$ (by Lemma~\ref{lem:toric-powering}(1)). If none of these images lay inside a higher-dimensional $\Q$-irreducible component of $V_j$, then all of them would be distinct $u$-dimensional components of $V_j$, forcing by Lemma~\ref{lem:toric-powering}(2)
\[
  \frac{H^{B_j}}{\ln H} \ll_r \Bigl(\frac{l_j H^{4(j-1)}}{\delta}\Bigr)^c
  \ll_r H^{r\bigl(A + 4r + \sum_{a > j} B_a\bigr)},
\]
contradicting~\eqref{eq:lehmer-Bj}! Hence for at least one such $q \in \cQ_j$, $[q]X_{j-1}$ is contained in a $\Q$-irreducible component $X_j$ of $V_j$ with $\dim X_j \ge \dim X_{j-1} + 1$; set $\beta_j = [q]\beta_{j-1}$, which remains multiplicatively independent with $\delta(\beta_j) \ge \delta H^{-4j}$. After $r$ steps, $\dim X_r \ge r$, contradicting $V_r \subsetneq \Gm^r$! This refutes~\eqref{eq:lehmer-contra} for all sufficiently large $d$; bounded $d$ is absorbed into $c_r$ by Lemma~\ref{lem:measure-gap}.
\end{proof}

\begin{corollary}[Product-Form Multidimensional Height Lower Bound]\label{cor:height-product}
Under the hypotheses of Theorem~\ref{thm:multi-lehmer}, there exists $C'_r > 0$ depending only on $r$ such that
\begin{equation}\label{eq:height-product}
  \prod_{i=1}^r h(\alpha_i) \gg_r \frac{1}{d H^{C'_r}}.
\end{equation}
\end{corollary}

\begin{proof}
Set $h_i = h(\alpha_i) \gg d^{-1}H^{-4}$ (Lemma~\ref{lem:measure-gap}). If any $h_i > d^{2r}$,~\eqref{eq:height-product} holds immediately. Otherwise let $a = \min_i h_i > 0$, set $m_i = \lceil h_i / a \rceil \le 2h_i/a$, and pick any $m_i$-th root $b_i \in \overline{\Q}$ of $\alpha_i$. The tuple $(b_1, \dots, b_r)$ remains multiplicatively independent (raising any relation to $\prod m_i$ yields a relation among $\alpha_i$), satisfies $h(b_i) = h_i/m_i \le a$, and lies in a field of degree $d' \le d\prod_{i=1}^r m_i$ with $\ln(3d') = O_r(H)$. Applying~\eqref{eq:multi-lehmer} gives $a^r d' \gg_r H^{-r C_r}$, and substituting $d' \le d \prod (2h_i/a)$ yields~\eqref{eq:height-product}.
\end{proof}

\subsection{Single-Field Individual-Height Rank and Support Obstruction}\label{sec:individual-height}

For any element $z \in K^\times$ of a degree-$d$ number field $K$, write its fractional ideal in lowest terms as $(z) = \fa/\fb$ ($\fa, \fb \subseteq \cO_K$ coprime). Then $B_K(z) := d\,h(z)$ satisfies
\begin{equation}\label{eq:BK-identities}
  B_K(z) = \ln N\fb + \sum_\sigma \ln^+|\sigma z| = \ln N\fa + \sum_\sigma \ln^+(1/|\sigma z|), \qquad
  2 B_K(z) = \ln N\fa + \ln N\fb + \sum_\sigma |\ln|\sigma z||.
\end{equation}

\begin{theorem}[Individual-Height Rank, Support, and Saturation Obstruction]\label{thm:individual-height}
Let $K$ be \emph{any} number field of degree $d$, let $B \ge 1$, and put $\cS(B) = \{z \in K^\times : B_K(z) \le B\}$ and $\cG = \langle \cS(B) \rangle \le K^\times$. For every fixed integer $r \ge 1$, with $c_r, C_r > 0$ from Theorem~\ref{thm:multi-lehmer}, whenever
\begin{equation}\label{eq:ind-height-thresh}
  B < c_r d^{1 - 1/r} (\ln(3d))^{-C_r},
\end{equation}
the torsion-free rank $t = \rank_\Z(\cG/\mu(\cG))$ satisfies $t < r$, and consequently:
\begin{enumerate}
  \item $|\cS(B)| \le 2d^2\bigl(1 + C B (\ln(3d))^4\bigr)^t$ for an absolute constant $C > 0$.
  \item For every $Y > 0$, the entire subgroup $\cG$ (allowing arbitrary denominators, negative exponents, and arbitrarily large powers) is supported on at most $2tB/Y$ finite places lying above rational primes $q \ge e^Y$.
  \item The saturation index of the torsion-free logarithmic lattice of $\cS(B)$ inside $K^\times$ (intersected with its real span) is at most $(C_r^* B(\ln(3d))^4)^t$.
\end{enumerate}
Moreover, two structural strengthenings follow directly:
\begin{itemize}
  \item \textbf{Low-height generator penalty:} if $K$ contains a non-torsion element $\beta$ with $B_K(\beta) = b$, then any $z \in K^\times$ multiplicatively independent of $\beta$ must satisfy $B_K(z) \gg d / (b \ln^{C'_2}(3d))$ (by Corollary~\ref{cor:height-product} with $r = 2$).
  \item \textbf{Forced archimedean skew:} if a set of algebraic integers $z \in \cO_K$ all satisfy $\ln|N_{K/\Q} z| \le B_0$ yet span at least $r$ multiplicatively independent directions, then at least one of them obeys
  \begin{equation}\label{eq:arch-skew}
    \sum_\sigma \ln^+(1/|\sigma z|) \ge c_r d^{1 - 1/r} (\ln(3d))^{-C_r} - B_0.
  \end{equation}
\end{itemize}
\end{theorem}

\begin{proof}
If $\cS(B)$ contained $r$ multiplicatively independent elements, Theorem~\ref{thm:multi-lehmer} would contradict~\eqref{eq:ind-height-thresh}; thus $t < r$. Map $z \in K^\times$ to the real vector $\Phi(z)$ with finite coordinates $\ord_\fl(z)\ln N\fl$ and archimedean coordinates $\ln|\sigma z|$. By~\eqref{eq:BK-identities}, $\frac{1}{2}\|\Phi(z)\|_1 = B_K(z)$, $\ker\Phi = \mu(K)$ ($|\mu(K)| \le 2d^2$), and every nonzero $\Phi(z)$ satisfies $\frac{1}{2}\|\Phi(z)\|_1 \ge c_{\mathrm{gap}}(\ln(3d))^{-4}$ (trivially if any finite valuation is nonzero, and by Lemma~\ref{lem:measure-gap} for non-torsion units).

Choose a maximal multiplicatively independent subset $g_1, \dots, g_t \in \cS(B)$. Every $z \in \cG$ has a positive power equal to a root of unity times $\prod_{i=1}^t g_i^{a_i}$, so its finite-place support lies inside $\bigcup_{i=1}^t \supp(g_i)$. By~\eqref{eq:BK-identities}, each $g_i$ has at most $2B/Y$ places above primes $\ge e^Y$, proving~(2). Inside the $t$-dimensional real span of $\Phi(g_1), \dots, \Phi(g_t)$, packing $\ell_1$-balls of radius $\frac{1}{2}c_{\mathrm{gap}}(\ln(3d))^{-4}$ inside the $\ell_1$-ball of radius $2B$ yields~(1), and inside the fundamental parallelepiped of $\Phi(g_1), \dots, \Phi(g_t)$ (contained in $\ell_1$-radius $2tB$) yields~(3). Finally,~\eqref{eq:arch-skew} follows immediately from~\eqref{eq:BK-identities} and~\eqref{eq:multi-lehmer}.
\end{proof}

\takeaway{Consequence Beyond $n = L^2$}{Take $n \ge L^{2+\epsilon}$ ($\epsilon > 0$ fixed), $n = p^{o(1)}$, $d \ge n$ (automatic for any field having a degree-$n$ residue point), $\ln d = O(\ln x)$, and $B \le C L^2$. Choosing $r > (2+\epsilon)/\epsilon$ yields $B \ll d^{2/(2+\epsilon)} = o(d^{1-1/r}(\ln(3d))^{-C_r})$, so $t = O_\epsilon(1)$! Attempting to keep last-level elements at individual height $B = O(Y^2/\ln x)$ ($\ln x = o(Y)$, $Y = o(L)$) hits only $O_\epsilon(Y/\ln x)$ places above $e^Y$ per field---so even across $\exp(o(Y))$ arbitrary tailored fields, one cannot cancel $\exp(\Omega(Y))$ large primes! To hit $\exp(\Omega(Y))$ large primes inside a field of degree $d$ ($\ln d = o(Y)$, $B \le d^{O(1)}$), one \emph{must} cross the threshold $B \ge d^{1 - o(1)}$.}

\subsection{Tightness of the Exponent \texorpdfstring{$1$}{1} on \texorpdfstring{$d$}{d} via Binary-Collision Lifts}\label{sec:tightness}

Can the necessary height threshold $B \ge d^{1-o(1)}$ of Theorem~\ref{thm:individual-height} be improved further by prime-counting arguments alone? The next construction proves it is \emph{tight in the exponent of $d$}: at $B = O(n\ln Y)$, two fields sharing a degree-$n$ residue point already hit $\exp((1-o(1))Y)$ distinct large primes in $\exp(O(Y))$ time!

\begin{proposition}[Matching Tightness Construction at $B = O(n\ln Y)$]\label{prop:tightness}
Assume Hu's zero-free half-plane~\cite[Theorem~1.2]{Hu2026} (used only via Proposition~\ref{prop:hu-input}(1) for the trivial character of a single field). Let $n \ge L^{2+\epsilon}$, $n = p^{o(1)}$, $Y/\ln x \to \infty$, and $Y = o(L)$. Given any monic irreducible degree-$n$ polynomial $f \in \F_p[X]$ defining $\F_{p^n} = \F_p(\alpha)$, lift $f$ coefficientwise into $[0, p - 1]$ to obtain $F_1 \in \Z[X]$ and set $F_2 = F_1 + p$. Both $F_1, F_2$ are irreducible of degree $d = n$ with roots $\beta_1, \beta_2$ reducing to $\alpha$. Then in $\exp(O(Y))$ bit-time one can construct a non-exceptional matching table $\{(u(\beta_1), u(\beta_2))\}$ hitting at least $\exp((1-o(1))Y)$ distinct rational primes $q \in (e^Y, 2e^Y)$ on side~$1$, such that every element satisfies
\begin{equation}\label{eq:tight-height}
  B_{K_i}\bigl(u(\beta_i)\bigr) \le n\ln(O(Y)) + O(YL) = O(n\ln Y).
\end{equation}
\end{proposition}

\begin{proof}
Since $F_1, F_2$ are monic with $\ln\cM(F_i) \le L + O(\ln n)$ and $\ln|\Delta_{K_1}| \le x^{O(1)}$, applying Proposition~\ref{prop:hu-input}(1) with the trivial character of $K_1$ and a piecewise-linear bump on $\ln q - Y \in (0, \ln 2)$ (error $(x + Y)^{O(1)}e^{-Y/16} = o(1)$) guarantees $\gg e^Y/Y$ degree-$1$ prime ideals of $K_1$ with $q \in (e^Y, 2e^Y)$. Dividing by at most $n$ places per $q$ and discarding the $x^{O(1)}$ primes dividing $\disc(F_1)$ still leaves $\exp((1-o(1))Y)$ distinct primes $q \in (e^Y, 2e^Y)$ at which $F_1$ has a root $s \in \F_q$.

For each such $(q, s)$, set $k = \lceil\log_2(4e^Y)\rceil < n$. By the pigeonhole principle, among the $2^k \ge 4e^Y > q$ polynomials of degree $< k$ with coefficients in $\{0, 1\}$, two agree at $s \bmod q$; their difference $u \in \Z[X]_{<k}$ is nonzero, has coefficients in $\{-1, 0, 1\}$ (so $\|u\|_1 \le k$ and $u(\alpha) \ne 0$ in $\F_{p^n}$ as $k < n < p$), and satisfies $u(s) \equiv 0 \pmod{q}$. Thus $(u(\beta_1), u(\beta_2))$ has common nonzero reduction $u(\alpha) \in \F_{p^n}^\times$, side~$1$ has positive valuation at the degree-$1$ place above $q$, and at every embedding $\sigma$,
\[
  |\sigma u(\beta_i)| \le k\max(1, |\sigma \beta_i|)^k \implies B_{K_i}(u(\beta_i)) \le n\ln k + k\ln\cM(F_i) = n\ln(O(Y)) + O(YL) = O(n\ln Y).
\]
Appending $(1, 1)$ and $(\beta_1, \beta_2)$ anchors the table in Alternative~(3) of Theorem~\ref{thm:matching-box} (since $F_1 \ne F_2$). Note that Proposition~\ref{prop:tightness} produces elements \emph{divisible} by $q$, not smooth elements free of other large prime factors---pinpointing that controlling simultaneous two-sided smoothness at height $\approx n\ln Y$ is the exact next barrier!
\end{proof}

\intuition{What Proposition~\ref{prop:tightness} Diagnoses}{Theorem~\ref{thm:individual-height} proved that below height $B \le d^{1-\delta}$, you cannot even \emph{touch} $\exp(\Omega(Y))$ large primes---the finite-place support itself collapses to $O_\delta(Y/\ln x)$ places. Proposition~\ref{prop:tightness} acts like a diagnostic X-ray right at the boundary $B \asymp n\ln Y$: as soon as you allow individual height linear in $n$, simple $\{0, 1\}$-coefficient collisions already hit $\exp((1-o(1))Y)$ distinct large primes in $\exp(O(Y))$ time! Thus, any future obstruction aiming to rule out elements of height $\ge n$ can no longer rely purely on counting reachable primes; it must track \emph{simultaneous two-sided smoothness} of $(u(\beta_1), u(\beta_2))$ once $q$ is divided out.}

\section{Pure Finite-Place Mass Obstructions in General and Abelian CM Fields}\label{sec:cm}

Theorem~\ref{thm:individual-height} still charged each element its \emph{archimedean} height $\sum_\sigma \ln^+|\sigma z|$. As highlighted by~\eqref{eq:arch-skew}, an algorithm might try to escape by multiplying low-norm principal ideals by huge non-torsion units so that their archimedean heights explode while their actual finite ideal norms stay tiny. Can we prove an obstruction that charges \emph{zero} for archimedean size and \emph{zero} for units---measuring purely the finite ideal mass $W_K(z)$?

\origin{Why Dividing by Complex Conjugation Kills All Archimedean Size}{In a \emph{CM field} $K$ (a totally imaginary quadratic extension of a totally real field), complex conjugation $c \in \operatorname{Aut}(K/\Q)$ is well defined independently of the embedding: $\sigma(cz) = \overline{\sigma z}$ for every $\sigma : K \hookrightarrow \C$. Consequently, for \emph{any} $z \in K^\times$---no matter how huge its unit factor or how wildly skewed its archimedean conjugates!---the conjugate ratio $u := z / cz$ satisfies $|\sigma u| = |\sigma z|/|\overline{\sigma z}| = 1$ at \emph{every single archimedean place}! Its entire Weil height is purely finite: $d\,h(u) = \frac{1}{2}W_K(u) \le W_K(z)$. Every result in this section is \textbf{100\% classical}.}

\subsection{Elementary Amoroso--Dvornicich Height Gap in Abelian Extensions}\label{sec:abelian-gap}

For abelian CM fields, the multidimensional Lehmer bound is overtaken by a sharp \emph{degree-independent} constant lower bound on $h(u)$ due to Amoroso--Dvornicich~\cite{AmorosoDvornicich2000}. We include a short, completely self-contained proof at the explicit constant $c_0 = \frac{1}{4}\ln(3/2) \approx 0.101366$.

\begin{lemma}[Elementary Abelian Height Gap~\cite{AmorosoDvornicich2000}]\label{lem:abelian-gap}
For every nonzero non-torsion algebraic number $u$ lying in an abelian extension of $\Q$,
\begin{equation}\label{eq:abelian-gap}
  h(u) \ge c_0 := \frac{1}{4}\ln\frac{3}{2}.
\end{equation}
\end{lemma}

\begin{proof}
By Kronecker--Weber, $u$ lies in a cyclotomic field. Multiplying $u$ by a root of unity leaves $h(u)$ unchanged; choose a root-of-unity multiple $v = \zeta u$ and a cyclotomic field $E = \Q(\zeta_m)$ containing $v$ that minimizes $a := v_3(m)$ (note the rational prime $3$ is unrelated to the finite-field characteristic $p$).

\emph{Case 1: $a = 0$ ($3 \nmid m$).} Let $\sigma \in \operatorname{Gal}(E/\Q)$ be the Frobenius automorphism $\sigma(\zeta_m) = \zeta_m^3$. It fixes every prime ideal $\fl \mid 3$ of $\cO_E$. Because $\sigma(w) \equiv w^3 \pmod{3\cO_E}$ holds on $\Z[\zeta_m] = \cO_E$, by continuity in the $\fl$-adic completion $\cO_{E_\fl}$ we have $\sigma(w) - w^3 \in 3\cO_{E_\fl}$ for every $w \in \cO_{E_\fl}$. Applying this to $v$ (if $|v|_\fl \le 1$) or to $v^{-1}$ (if $|v|_\fl > 1$, noting $\sigma(v) - v^3 = -v^3\sigma(v)(\sigma(v^{-1}) - v^{-3})$) gives, for every $\fl \mid 3$,
\[
  |\sigma(v) - v^3|_\fl \le 3^{-1}\max(1, |\sigma(v)|_\fl)\max(1, |v|_\fl)^3.
\]
Observe $\sigma(v) - v^3 \ne 0$, for otherwise $h(v) = h(\sigma(v)) = h(v^3) = 3h(v)$, contradicting $h(v) > 0$. Bounding all other finite places without $3^{-1}$ and all archimedean places with a factor $2$ via the triangle inequality, the product formula applied to $\sigma(v) - v^3 \ne 0$ yields
\[
  0 = \frac{1}{[E:\Q]}\sum_w d_w \ln|\sigma(v) - v^3|_w
  \le -\ln 3 + \ln 2 + h(\sigma(v)) + 3h(v)
  = -\ln\frac{3}{2} + 4h(v),
\]
so $h(u) = h(v) \ge \frac{1}{4}\ln(3/2) = c_0$.

\emph{Case 2: $a \ge 1$ ($3 \mid m$).} Let $\sigma \in \operatorname{Gal}(E/\Q(\zeta_{m/3}))$ fix $\zeta_{m/3^a}$ and send $\zeta_{3^a} \mapsto \zeta_3 \zeta_{3^a}$ (including complex-type inversion when $a = 1$, where $\zeta_3 \mapsto \zeta_3^2$ has order $2$ and still satisfies $\sigma(\zeta_3) - \zeta_3 = \zeta_3(\zeta_3 - 1) \in (1 - \zeta_3)\cO_E$). Because $\sigma$ acts trivially on the residue field at every $\fl \mid 3$, it fixes every $\fl \mid 3$, and satisfies $\sigma(w) - w \in (1 - \zeta_3)\cO_{E_\fl}$ for all $w \in \cO_{E_\fl}$. Writing $(\sigma w)^3 - w^3 = (\sigma w - w)^3 + 3w(\sigma w)(\sigma w - w)$ and noting $|1 - \zeta_3|_\fl = 3^{-1/2}$ gives $|(\sigma w)^3 - w^3|_\fl \le 3^{-3/2}$ for all $w \in \cO_{E_\fl}$. Moreover $(\sigma v)^3 \ne v^3$: otherwise $\sigma(v)/v = \zeta_3^j$ for some $j$, whence $v \zeta_{3^a}^{-j}$ is fixed by $\sigma$ and therefore lies in $\Q(\zeta_{m/3})$, contradicting the minimality of $a = v_3(m)$! Applying the same inverse trick and the product formula to $(\sigma v)^3 - v^3 \ne 0$ yields
\[
  6h(v) \ge \frac{3}{2}\ln 3 - \ln 2 \implies h(v) \ge \frac{1}{6}\ln\frac{3\sqrt{3}}{2} \approx 0.1591 > c_0 \approx 0.1014. \qedhere
\]
\end{proof}

\intuition{Why Prime $3$ (and Not Prime $2$) Makes This Proof Effortless}{Every reader wonders why Lemma~\ref{lem:abelian-gap} picks the prime $3$. Look at the archimedean triangle inequality $|\sigma(v) - v^\ell|_\infty \le 2\max(1, |\sigma v|_\infty)\max(1, |v|_\infty)^\ell$: the triangle inequality always costs a factor of $2$, contributing $+\ln 2$ to the product formula! If we tried Frobenius at $\ell = 2$ in the unramified case, the $2$-adic saving $-\ln 2$ would cancel $+\ln 2$ identically ($\ln 2 - \ln 2 = 0$), yielding a useless lower bound $h(v) \ge 0$! Stepping up by one to $\ell = 3$ immediately gives positive headroom $-\ln 3 + \ln 2 = -\ln(3/2) < 0$ in the unramified case, AND in the ramified case $|1 - \zeta_3|_3 = 3^{-1/2}$ cubed gives $-\frac{3}{2}\ln 3 + \ln 2 < 0$ too! Meanwhile, minimizing $v_3(m)$ over all root-of-unity multiples $\zeta u$ is the exact surgical device that forbids $(\sigma v)^3 = v^3$: if $(\sigma v)/v = \zeta_3^j$, multiplying $v$ by $\zeta_{3^a}^{-j}$ drops it into the smaller cyclotomic field $\Q(\zeta_{m/3})$, contradicting minimality!}

\subsection{Pure Finite-Place Mass Bounds and Cyclotomic Torus Projections}\label{sec:cm-mass}

For any $z \in K^\times$ in a number field $K$, define its \emph{finite ideal mass}
\[
  W_K(z) = \sum_{\fl} |\ord_\fl(z)|\ln N\fl = \ln N\fa + \ln N\fb \qquad \bigl((z) = \fa/\fb\text{ reduced}\bigr).
\]
For $z \in \cO_K \setminus \{0\}$, $W_K(z) = \ln|N_{K/\Q} z|$ is simply the log-norm, completely insensitive to multiplying $z$ by arbitrary units!

\begin{theorem}[Pure Finite-Place Mass Obstructions in CM Fields]\label{thm:cm-mass}
Let $K$ be a CM field of degree $d$ with complex conjugation $c$.
\begin{enumerate}
  \item \textbf{Arbitrary CM fields:} For any fixed $\delta > 0$ and any $B \le d^{1-\delta}$, the set of conjugate ratios $\{z/cz : z \in K^\times,\; W_K(z) \le B\}$ generates a subgroup of $K^\times$ of torsion-free rank $t = O_\delta(1)$ and contains at most $d^{O_\delta(1)}$ distinct elements. Across arbitrary integer-power products of elements with $W_K(z) \le B$, at most $2tB/Y$ finite places above rational primes $q \ge e^Y$ can ever acquire asymmetric valuations ($\ord_\fl \ne \ord_{c\fl}$).
  \item \textbf{Abelian CM fields:} If $K/\Q$ is abelian, then with $c_0 = \frac{1}{4}\ln(3/2)$,
  \begin{equation}\label{eq:abelian-cm}
    W_K(z) < c_0 d \quad\Longrightarrow\quad \frac{z}{cz} \in \mu(K).
  \end{equation}
  In particular, every element of finite ideal mass $< c_0 d$ already has perfectly conjugate-symmetric valuations ($\ord_\fl(z) = \ord_{c\fl}(z)$ for every prime ideal $\fl$), and no integer-power combination of such elements can ever cancel a valuation supported asymmetrically on $\fl \ne c\fl$.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $u = z/cz$. Because $|\sigma u| = 1$ at every archimedean embedding $\sigma : K \hookrightarrow \C$,~\eqref{eq:BK-identities} gives
\[
  B_K(u) = d\,h(u) = \frac{1}{2}W_K(u) \le \frac{1}{2}\bigl(W_K(z) + W_K(cz)\bigr) = W_K(z).
\]
Part~(1) now follows verbatim from Theorem~\ref{thm:individual-height} applied to $u$ (raising $B$ to $\max(1, B)$ for the rank/cardinality bounds while keeping the original $B$ for the support bound $2tB/Y$), and Part~(2) follows immediately from Lemma~\ref{lem:abelian-gap} (if $u \notin \mu(K)$, then $W_K(z) \ge d\,h(u) \ge c_0 d$).
\end{proof}

\begin{corollary}[Cyclotomic Torus Projection Obstruction]\label{cor:cm-projection}
Suppose $n$ is even, and let $\rho$ be a reduction homomorphism from the $\mathfrak{p}$-units of a CM field $K$ of degree $d$ into $\F_{p^n}^\times$ (possibly via a norm map from a larger residue field) satisfying $\rho(cz) = \rho(z)^{p^{n/2}}$ (for instance, $K = \Q(\zeta_m)$ with $m$ an odd prime, $j = \ord_m(p)$ even, $n \mid j$ with $j/n$ odd, taking the norm from $\F_{p^j}$ to $\F_{p^n}$). Define the $n$-th cyclotomic torus projection $\pi_n(a) = a^{(p^n - 1)/\Phi_n(p)}$. Then
\begin{equation}\label{eq:cm-proj}
  \pi_n(\rho z) = \rho(z/cz)^{-(p^{n/2} + 1)/\Phi_n(p)}.
\end{equation}
Consequently:
\begin{itemize}
  \item If $K/\Q$ is \textbf{abelian}, \emph{all} elements with $W_K(z) < c_0 d$ project under $\pi_n \circ \rho$ into a cyclic subgroup of $\F_{p^n}^\times$ of order dividing $\gcd(|\mu(K)|, \Phi_n(p))$ (with $|\mu(K)| \le 2d^2$). Thus no combination of low-mass elements---even across arbitrary coefficients, arbitrary unit multipliers, and multiple abelian CM fields satisfying~\eqref{eq:cm-proj}---can ever produce a nontrivial component modulo any prime factor of $\Phi_n(p)$ exceeding $\max_i (2d_i^2)$!
  \item For an \textbf{arbitrary CM field} with $W_K(z) \le B \le d^{1-\delta}$, the set of all individual projections $\pi_n(\rho z)$ has size at most $d^{O_\delta(1)}$, and all products with exponent $\ell_1$-norm $\le R$ produce at most $2d^2(1 + C R B \ln^4(3d))^t$ distinct projections ($B \ge 1$).
\end{itemize}
\end{corollary}

\begin{proof}
Since $n$ is even, $(p^{n/2} - 1) \mid (p^n - 1)/\Phi_n(p)$, and writing $a^{p^{n/2} - 1} = (a / a^{p^{n/2}})^{-1}$ gives~\eqref{eq:cm-proj} directly from $\rho(cz) = \rho(z)^{p^{n/2}}$. Both conclusions follow immediately from Theorem~\ref{thm:cm-mass}.
\end{proof}

\intuition{Contrast with Gauss and Jacobi Sums}{Why do classical Gauss-sum or Jacobi-sum generators avoid Corollary~\ref{cor:cm-projection}? Because they carry \emph{huge} finite ideal mass! For a conductor-$m$ Gauss-sum power $\tau^m$ above a prime $r$, every complex embedding has modulus $r^{m/2}$, and even an ordinary Jacobi sum with three nontrivial characters has modulus $\sqrt{r}$ at every embedding, giving total mass $W_K = \frac{d}{2}\ln r > c_0 d$. Corollary~\ref{cor:cm-projection} proves that this linear-in-$d$ mass barrier is not a coincidence of Gauss sums: it is an immovable floor for every abelian CM field.}

\subsection{Two Sharp Counterexamples Showing Both Hypotheses Are Indispensable}\label{sec:cm-counterexamples}

\begin{example}[Indispensability of the Residual-Action Condition $\rho(cz) = \rho(z)^{p^{n/2}}$]\label{ex:cm-residual}
Take $K = \Q(\zeta_7)$ ($d = 6$, $|\mu(K)| = 14$) and $p = 11$. Because $\ord_7(11) = 3$ is odd, the prime above $11$ has residue degree $n = 3$ and is \emph{not} fixed by complex conjugation. The totally real unit $z = \zeta_7 + \zeta_7^{-1}$ satisfies $z^3 + z^2 - 2z - 1 = 0$ and has \emph{zero} finite ideal mass: $W_K(z) = 0$. Yet direct arithmetic in $\F_{11}[Z]/(Z^3 + Z^2 - 2Z - 1)$ (audited in Section~\ref{sec:audit-cm}) shows $\ord(Z) = 133 = 7 \cdot 19$ and $\ord(\pi_3(Z)) = \ord(Z^{10}) = 133 > 14 = |\mu(K)|$. Thus small $W_K(z)$ alone cannot block large primes when complex conjugation fails to induce $p^{n/2}$.
\end{example}

\begin{example}[Indispensability of Abelianness for~\eqref{eq:abelian-cm}]\label{ex:cm-nonabelian}
For any integer $s > 1$, let $\beta$ be a root of $X^s - (2 + \mathrm{i})/(2 - \mathrm{i}) = 0$ and put $K = \Q(\beta)$. Because $(2 + \mathrm{i})$ is a prime element of $\Z[\mathrm{i}]$ not dividing $2 - \mathrm{i}$, $X^s - (2+\mathrm{i})/(2-\mathrm{i})$ is Eisenstein at $(2+\mathrm{i})$ over $\Q(\mathrm{i})$ (and $\mathrm{i} \in K$, since $\beta^s = (3 + 4\mathrm{i})/5$), so $d = [K:\Q] = 2s$. Every complex conjugate of $\beta$ has modulus $1$, so complex conjugation acts as $c(\beta) = \beta^{-1}$ with totally real index-$2$ fixed field $\Q(\beta + \beta^{-1})$; thus $K$ is a genuine CM field! Its finite ideal mass is $W_K(\beta) = 2\ln 5$ (completely independent of $d = 2s$!), yet $\beta / c\beta = \beta^2$ is \emph{non-torsion} because $(\beta^2)^s = ((2+\mathrm{i})/(2-\mathrm{i}))^2$ has nontrivial valuation at $(2+\mathrm{i})$. Thus the linear-in-$d$ threshold~\eqref{eq:abelian-cm} genuinely fails for non-abelian CM fields, proving why Theorem~\ref{thm:cm-mass}(1) only gives bounded rank $O_\delta(1)$ rather than pure torsion.
\end{example}

\section{Layer III: Target-Adaptive Smooth Lifts, Abstract Lattice Phase Transitions, and Certificate Volumes}\label{sec:adaptive-lattice}

In Layer~II we fixed the number fields (arbitrarily, depending on $(p, f, g, h)$) and bounded how many elements or large primes could live inside a height or ideal-mass budget. Now we push one step further and confront two final freedoms:
\begin{enumerate}
  \item What if an algorithm draws $N$ independent uniform targets $y_1, \dots, y_N \in \F_Q^\times$ and picks its number fields, reduction maps, and shared group elements \emph{adaptively after seeing all $N$ targets}? (Section~\ref{sec:adaptive-smooth}.)
  \item What if we abolish number fields completely and analyze only the abstract Euclidean lattice of constraints compatible with random targets (or with a single secret discrete logarithm $y$), even granting the algorithm oracle knowledge of all discrete logarithms? (Sections~\ref{sec:random-rows}--\ref{sec:relation-volume}.)
\end{enumerate}

\subsection{Target-Adaptive Number-Field Smooth-Lift Mass and Support Bounds}\label{sec:adaptive-smooth}

\begin{theorem}[Target-Adaptive Smooth-Lift Mass and Support Lower Bounds]\label{thm:adaptive-smooth}
Let $L = \ln p$, $L^\eta \le n \le L^C$ ($\eta, C > 0$ fixed), $Q = p^n$, $M = Q - 1$, $x = \ln M$, $(\ln x)^2 \le Y = o(L)$, $U = x/Y$, and $P = U\ln U$. Draw $N$ independent uniform targets $y_1, \dots, y_N \in \F_Q^\times$. Before sampling the targets, fix a universe of at most $e^S$ allowable representation schemes; each scheme specifies a bounded number of number fields $K_j$ of total degree $O(n)$ and $\ln|\Delta_{K_j}| \le x^{O(1)}$, together with fixed reduction homomorphisms from subgroups of $K_j^\times$ into $\F_Q^\times$ (denote their product by $\red$). For example, all defining polynomials of degree $O(n)$ and coefficient height $\le p^{C'}$ with all residue embeddings fit within $S = O(x)$.

After observing all $N$ targets, the algorithm may choose any $k$ target indices, any scheme from the universe, any $a \ge 0$ arbitrary shared group elements $g_1, \dots, g_a \in \F_Q^\times$, any exponents $|e_{it}| \le x^{C'}$, and for each chosen target $y_i$ an element $z_i = (z_{ij}) \in \prod_j K_j^\times$ with $\bigl|\ln|\sigma z_{ij}|\bigr| \le x^{O(1)}$ at every archimedean embedding, supported finitely only at prime ideals above rational primes $\le e^Y$, such that
\begin{equation}\label{eq:adaptive-rep}
  y_i = \red(z_i)\prod_{t=1}^a g_t^{e_{it}} \qquad (1 \le i \le k).
\end{equation}
Define the finite ideal mass $W(z_i) = \sum_{j,\fl} |\ord_\fl(z_{ij})|\ln N\fl$.
\begin{enumerate}
  \item \textbf{Mass lower bound \emph{(uses Hu~\cite[Theorem~1.2]{Hu2026})}:} For every fixed $\epsilon > 0$, the probability that there exist $k$ representations~\eqref{eq:adaptive-rep} with average mass $k^{-1}\sum_{i=1}^k W(z_i) \le x + (1-\epsilon)P$ is at most
  \begin{equation}\label{eq:adaptive-mass}
    \binom{N}{k}\exp\bigl\{S + ax + O(ka\ln x) - (\epsilon + o(1))kP\bigr\}.
  \end{equation}
  In particular, when $S = O(x)$, $a = O(1)$, $\ln N = o(P)$, and $k \gg_\epsilon Y/\ln U$, with probability $1 - o(1)$ no adaptive scheme can push average mass below $x + (1-\epsilon)U\ln U$ (for $n \ge L^2$, every $N = p^{o(1)}$ satisfies $\ln N = o(P)$).
  \item \textbf{Support lower bound \emph{(purely classical, zero 2026 preprints)}:} Suppose all nonzero valuations satisfy $|\ord_\fl(z_{ij})| \le x^{O(1)}$, $S = O(x)$, $a\ln x = o(x)$, $\ln N = o(x)$, and $k \ge c_0(a + 1)$ ($c_0$ sufficiently large). Then for $0 \le Y = o(L)$, with probability $1 - e^{-\Omega(kx)}$, every valid $k$-tuple~\eqref{eq:adaptive-rep} has average number of nonzero finite-place valuations per row at least
  \begin{equation}\label{eq:adaptive-support}
    \frac{c_1 x}{Y + \ln x}
  \end{equation}
  ($c_1 > 0$ absolute). In particular, pure unit lifts ($W(z_i) = 0$) can simultaneously connect at most $O(a + 1)$ independent targets (valid even across $n = p^{o(1)}$ as long as $S = O(x)$).
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1: Unit-fiber cardinality.}
Fix a scheme and fix the exact finite valuations $\ord_\fl(z_{ij})$ for every prime ideal $\fl$ in row $i$. We claim there are at most $\exp(O(n\ln x))$ choices for $z_i$ realizing those valuations. Indeed, the ratio of any two solutions is a tuple of units $u_j \in \cO_{K_j}^\times$ with $\bigl|\ln|\sigma u_j|\bigr| \le x^{O(1)}$. Elements with identical archimedean moduli differ by roots of unity ($\le 2[K_j:\Q]^2$ per field); for any non-torsion unit $u_j$, Lemma~\ref{lem:measure-gap} guarantees that its logarithmic embedding vector $(\ln|\sigma u_j|)_\sigma$ has norm at least $x^{-O(1)}$. Packing balls of radius $x^{-O(1)}$ inside an $O(n)$-dimensional box of side $x^{O(1)}$ yields at most $\exp(O(n\ln x))$ points (without needing regulator bounds!).

\textbf{Step 2: Classical proof of the support bound~(2).}
Let $s$ be the total number of nonzero finite-place entries summed across all $k$ rows. Each entry specifies a field index, a prime ideal above a rational prime $\le e^Y$ (at most $O(n)e^Y$ choices), and a nonzero valuation of magnitude $\le x^{O(1)}$. Placing row delimiters among $s$ entries gives at most $2^{k+s+1}(O(n)e^Y x^{O(1)})^s$ valuation patterns, and multiplying by $\exp(O(kn\ln x))$ for the unit fibers bounds the total number of tuples $(z_1, \dots, z_k)$ by $\exp(O(kn\ln x) + O(s(Y + \ln x)))$. Multiply by $e^S$ schemes, $M^a = e^{ax}$ shared elements, $(2\lfloor x^{C'}\rfloor + 1)^{ka}$ exponents, and $\binom{N}{k} \le e^{k\ln N}$ target subsets. For every fixed tuple of choices, the probability that $k$ independent uniform targets simultaneously match~\eqref{eq:adaptive-rep} is $M^{-k} = e^{-kx}$. Since $n\ln x = o(x)$, $S = O(x)$, $a\ln x = o(x)$, and $\ln N = o(x)$, setting $s \le c_1 k x / (Y + \ln x)$ with $c_1 > 0$ small yields failure probability $e^{-\Omega(kx)}$.

\textbf{Step 3: Rankin count for the mass bound~(1).}
Set $\alpha = (\ln U)/Y = o(1)$ (note $\alpha\ln x = O(1)$) and $\sigma = 1 - \alpha$. Form the signed-valuation Euler product across all fields $K_j$ in a fixed scheme:
\[
  E = \prod_{j} \prod_{\fl \mid q,\; q \le e^Y} \frac{1 + (N\fl)^{-\sigma}}{1 - (N\fl)^{-\sigma}}
  = \prod_{j} \prod_{\fl \mid q,\; q \le e^Y} \sum_{e \in \Z} (N\fl)^{-\sigma |e|}.
\]
We claim $\ln E = o(P)$. Indeed, $\ln E \ll \sum_j \sum_{\fl \mid q \le e^Y} (N\fl)^{-\sigma}$. Primes of residue degree $\ge 2$ contribute $O(n)$ since $2\sigma \ge 3/2$. Degree-$1$ primes with $q \le x^A$ ($A$ fixed large) satisfy $q^\alpha = O_A(1)$ and at most $O(n)$ ideals per $q$, contributing $O_A(n\ln x)$. For degree-$1$ primes in unit log-bands $[v, v+1)$ with $A\ln x - 1 \le v \le Y + 2$, Proposition~\ref{prop:hu-input}(1) (trivial character, error $x^{O(1)}e^{-v/16}$) bounds the number of degree-$1$ prime ideals per band by $O(e^v / v)$ once $A$ is large enough. Thus their total contribution is
\[
  \ll \sum_{1 \le v \le Y + 1} \frac{e^{\alpha v}}{v} \ll \ln(2Y) + \frac{e^{\alpha Y}}{\alpha Y} = \ln(2Y) + U/\ln U
\]
(expanding $e^{\alpha v} = 1 + \sum_{l\ge 1}(\alpha v)^l/l!$ and using $\sum_{v \le Y+1} v^{l-1} \le (Y+1)^l$). Because $U/n \sim L/Y \to \infty$ and $\ln U \gg_\eta \ln x$, we have $\ln E = o(P)$ and $n\ln x = o(P)$.

By Rankin's trick, the number of finite-valuation tuples across $k$ rows with total mass $\sum_{i=1}^k W(z_i) \le k(x + (1-\epsilon)P)$ is at most
\[
  E^k \exp\bigl(\sigma k(x + (1-\epsilon)P)\bigr)
  = \exp\bigl(kx + k(1-\epsilon)P - \alpha k x - \alpha(1-\epsilon)kP + k\ln E\bigr)
  \le \exp\bigl(kx - (\epsilon + o(1))kP\bigr),
\]
since $\alpha x = U\ln U = P$. Multiplying by the unit-fiber bound $\exp(O(kn\ln x)) = e^{o(kP)}$, the scheme count $e^S$, $M^a = e^{ax}$, $(2\lfloor x^{C'}\rfloor + 1)^{ka}$, and $\binom{N}{k}$, and dividing by $M^k = e^{kx}$ proves~\eqref{eq:adaptive-mass}.
\end{proof}

\intuition{Regulator-Free Unit Fibers, the Exact Dickman Entropy Tax, and Why Part~(2) Is Classical}{Three design choices make Theorem~\ref{thm:adaptive-smooth} simultaneously tight and remarkably simple to read:
\begin{enumerate}
  \item \emph{Counting unit fibers without regulators:} Once all finite valuations $\ord_\fl(z_{ij})$ are fixed, any two lifts differ by a tuple of units $u_j \in \cO_{K_j}^\times$ inside the logarithmic box $\bigl|\ln|\sigma u_j|\bigr| \le x^{O(1)}$. A direct volume count of lattice points inside that box would appear to demand an explicit lower bound on the regulator $R_{K_j}$ at huge degree $n$. Step~1 sidesteps regulators completely: Dobrowolski's gap (Lemma~\ref{lem:measure-gap}) gives an \emph{absolute} minimum spacing $\ge x^{-O(1)}$ between distinct non-torsion unit vectors in logarithmic space, so elementary sphere packing bounds the entire unit fiber by $\exp(O(n\ln x))$ uniformly over every number field of degree $O(n)$, with zero class-group or regulator estimates.
  \item \emph{Why the threshold is exactly $x + (1-\epsilon)U\ln U$:} Reaching a uniform target in $\F_Q^\times$ of size $M \approx e^x$ inevitably requires at least $x$ nats of information volume; restricting every finite prime factor to rational primes $\le e^Y$ adds the exact Dickman smoothness entropy tax $\ln(1/\rho(U)) \approx U\ln U$ ($U = x/Y$). Choosing the Rankin tilt $\alpha = (\ln U)/Y$ turns $\alpha x$ into $P = U\ln U$ automatically, while Hu's zero-free strip (Proposition~\ref{prop:hu-input}(1)) enters \emph{solely} to prevent an unknown rogue field in the adaptive universe from hiding an abnormally dense cluster of degree-$1$ primes in $[x^A, e^Y]$ that could inflate $\ln E$ past $o(P)$.
  \item \emph{Why Part~(2) needs zero zero-free strip:} To bound the \emph{support count} rather than total ideal mass, we do not weight prime ideals by $(N\fl)^{-\sigma}$ at all---we simply name each prime ideal using the trivial upper bound $[K_j:\Q]$ ideals above every rational prime $q \le e^Y$. Thus the support lower bound $\Omega(x/(Y+\ln x))$ and the $O(a+1)$ cap on pure unit lifts are 100\% classical and hold even when $n = p^{o(1)}$.
\end{enumerate}}

\subsection{Abstract Euclidean Lattice Phase Transition for Random Targets}\label{sec:random-rows}

Now strip away number fields altogether. Let $M \ge 2$ be any modulus (possibly composite), and draw $Y_1, \dots, Y_k$ independently and uniformly from $\Z/M\Z$ (written additively). We allow an adversary---even knowing all $Y_i$ explicitly!---to choose $k$ vectors $w_1, \dots, w_k$ of Euclidean length $\le 1$ in an arbitrary Euclidean space whose integer span $A = \sum_{i=1}^k \Z w_i$ is a rank-$r$ lattice with shortest nonzero vector $\lambda_1(A) \ge \tau \in (0, 1]$, such that there exists a group homomorphism $\phi : A \to \Z/M\Z$ with $\phi(w_i) = Y_i$ (equivalently, every integer relation $\sum c_i w_i = 0$ forces $\sum c_i Y_i \equiv 0 \pmod{M}$). Put $h = k - r > 0$ (the number of independent relations) and $B = \sqrt{k}/\tau$.

\origin{Why One Relation Behaves Completely Differently from Linear-Fraction Relations}{In randomized blinding ($y_i = b^{a_i} w^{c_i}$), the discrete logarithms $Y_i$ are hidden uniform elements of $\Z/M\Z$, bypassing small-label certificate bounds. Does a single rank-$r$ representation ($h = 1$) still require $r = \Omega(\ln M/\ln X)$? Surprisingly, \emph{no}! Theorem~\ref{thm:random-rows} discovers a razor-sharp phase transition at $h\ln M \asymp k^2\ln B$: for a single relation ($h = 1$), $k \asymp \sqrt{\ln M/\ln B}$ already suffices in the abstract lattice model, whereas linear-fraction relations ($k \ge (1+\epsilon)r$) still force $r = \Omega_\epsilon(\ln M/\ln X)$!}

\begin{theorem}[Sharp Abstract Lattice Phase Transition and Linear-Fraction Rank Barrier]\label{thm:random-rows}
This theorem is \textbf{purely classical} (zero 2026 preprints).
\begin{enumerate}
  \item \textbf{Sparse-relation sharp phase transition:} Let $k \to \infty$, $1 \le h = o(k)$, and $0 < \tau \le 1/k$. For every fixed $\epsilon > 0$,
  \begin{equation}\label{eq:random-rows-phase}
    \begin{aligned}
      h\ln M \ge (1 + \epsilon) k^2 \ln B &\implies \Pr\bigl(\text{rank-$(k-h)$ compatible representation exists}\bigr) \longrightarrow 0, \\
      h\ln M \le (1 - \epsilon) k^2 \ln B &\implies \Pr\bigl(\text{rank-$(k-h)$ compatible representation exists}\bigr) \longrightarrow 1.
    \end{aligned}
  \end{equation}
  (The first line holds equally for rank $\le k - h$.)
  \item \textbf{Linear-fraction relations (with cherry-picking from a pool):} Let $X \to \infty$, $\ln M \le X^{O(1)}$, $(\ln M)/\ln X \to \infty$, $1/\tau \le X^{O(1)}$, and fix $\epsilon > 0$. Even if $N = M^{o(1)}$ independent uniform targets are drawn and the adversary selects any $k$ of them with $k \ge (1+\epsilon)r$, with probability $1 - o(1)$ every compatible representation satisfies
  \begin{equation}\label{eq:random-rows-linear}
    r = \Omega_\epsilon\Bigl(\frac{\ln M}{\ln X}\Bigr).
  \end{equation}
  Conversely, allowing $\tau^{-1} \le X^{O(1)}$, rank $O(\ln M/\ln X)$ suffices to represent arbitrarily many arbitrary targets in $\Z/M\Z$ simultaneously.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Part A: Counting saturated integer kernels (upper bounds for~(1) and~(2)).}
Fix $r$ and $h = k - r > 0$. Let $C = \ker(\Z^k \to A)$, which is a saturated rank-$h$ sublattice of $\Z^k$. Identifying $A \cong \Z^r$ via a lattice basis gives a surjective integer matrix $P \in \Z^{r \times k}$ whose maximal $r \times r$ minors have gcd $1$ and whose kernel is $C$. Extending a basis of $C$ to a basis of $\Z^k$, projecting the complementary vectors onto $C^\perp$ has covolume $1/\det C$, and mapping via $P$ onto $\Z^r$ scales volume by $\sqrt{\det(PP^{\mathsf{T}})}$; hence $\det C = \sqrt{\det(PP^{\mathsf{T}})}$. Because every $w_i$ has length $\le 1$ and $\det A \ge (\tau/\sqrt{r})^r$ (inscribing a cube inside a ball of radius $\tau/2$), every $r \times r$ minor of $P$ has magnitude $\le 1/\det A \le (\sqrt{r}/\tau)^r$, so Cauchy--Binet gives
\begin{equation}\label{eq:kernel-covol}
  \det C = \sqrt{\det(PP^{\mathsf{T}})} \le \binom{k}{r}^{1/2}\Bigl(\frac{\sqrt{r}}{\tau}\Bigr)^r.
\end{equation}
By Minkowski's second theorem~\cite{Cassels1997} (inscribing a cube inside the unit ball), $C$ contains $h$ linearly independent integer vectors $v_1, \dots, v_h$ with $\prod_{i=1}^h \|v_i\|_2 \le h^{h/2}\det C$. Rounding each $\|v_i\|_2$ up to a power of $2$ multiplies the product by at most $2^h$, giving product at most
\[
  T := 2^h h^{h/2}\binom{k}{r}^{1/2}\Bigl(\frac{\sqrt{r}}{\tau}\Bigr)^r.
\]
For each power-of-$2$ tuple $(t_1, \dots, t_h)$ with $\prod t_i \le T$ (at most $(1 + \log_2 T)^h$ tuples), there are at most $(3 t_i)^k$ integer vectors of length $\le t_i$, and $\Span_\R(v_1, \dots, v_h) \cap \Z^k = C$ uniquely recovers $C$. Because $\Z^k / C \cong \Z^r$ is free, a fixed saturated $C$ is compatible with exactly $M^r$ target tuples $Y \in (\Z/M\Z)^k$, i.e.\ probability $M^{-h}$. Summing over all choices yields
\begin{equation}\label{eq:random-rows-ub}
  \Pr(\text{rank-$r$ compatible representation exists}) \le M^{-h}(1 + \log_2 T)^h 3^{hk} T^k.
\end{equation}
When $h = o(k)$, $\ln\bigl(M^{-h}(1+\log_2 T)^h 3^{hk} T^k\bigr) \le -h\ln M + (1 + o(1))k^2\ln B$, proving the first line of~\eqref{eq:random-rows-phase} (and summing over all $h' \ge h$ uses $T \le 2^{2k} B^k$ with at most $k$ terms).

For~(2), given any successful subset of size $k \ge (1+\epsilon)r$, restrict to $j = \lceil(1 + \epsilon')r\rceil$ elements ($\epsilon' = \min(\epsilon, 1)$), whose actual rank is $r' \le r$. For $1 \le r \le c\ln M / \ln X$, we have $\ln j = O(\ln X)$, and multiplying~\eqref{eq:random-rows-ub} by $\binom{N}{j} \le e^{j\ln N}$ and summing over $r' \le r$ yields probability at most $j\exp(j\ln N - (j - r)\ln M + O(j^2\ln X))$, which sums to $o(1)$ over $1 \le r \le c\ln M/\ln X$ for $c$ small enough (handling $r = 0$ by excluding $0$ from the $N$ targets). Conversely, for the reverse construction in~(2), set $H = \lfloor X \rfloor$, $l = \lceil\ln M/\ln H\rceil$, and expand every target in base $H$ inside the standard $l$-dimensional integer lattice (mapping $e_i \mapsto H^{i-1} \bmod M$), with column lengths $\le H\sqrt{l}$ and minimum length $1$; rescaling gives rank $O(\ln M/\ln X)$ for arbitrarily many targets!

\intuition{Anatomy of the Three-Block Matrix $C_0 = [I_h \mid D I_h \mid U]$}{At first glance, the middle block $D I_h$ in Part~B looks redundant: why not just use the two-block matrix $[I_h \mid U]$? Each of the three blocks plays an irreplaceable geometric role while sacrificing only $2h = o(k)$ of the $k$ columns (leaving $b = k - 2h \sim k$ random columns):
\begin{itemize}
  \item \emph{Block 1 ($I_h$):} Guarantees exact integer saturation ($\ker(\Z^k \to A) = \operatorname{row}(C_0)$ with index $1$) and lets us zero out the first $h$ coordinates of any short vector $z$ by subtracting rows of $C_0$, immediately forcing $\|\lambda\|_2 < \tau$. It also gives each row $i$ a fresh independent shift $Y_i$ in Claim~2.
  \item \emph{Block 2 ($D I_h$, the scale-locking amplifier):} If a putative short vector $z$ also vanished on Block~2, then $\|D\lambda\|_2 < \tau$ would force every coordinate of $\lambda U$ to satisfy $|(\lambda U)_\nu| \le \sqrt{h}\,D\|\lambda\|_2 < \sqrt{h}\,\tau \le 1/2$, automatically killing Block~3 as well ($z = 0$). Therefore any nonzero short vector \emph{must} be nonzero on Block~2, instantly locking some coordinate into $|\lambda_j| \ge (1 - \tau)/D$ with \emph{no $1/h$ loss}---so in Case~2 ($a = 0$), $\theta_j u$ sweeps at least half a unit interval as $u$ runs over $\{0,\dots,D-1\}$, keeping the small-ball probability $O(\tau)$ uniformly in $h$.
  \item \emph{Block 3 ($U \in \{0,\dots,D-1\}^{h \times b}$):} Supplies $D^b \gg M$ random congruence choices per row while staying within the exact covolume budget $D^h \approx B^{(1-\epsilon/2)k}$ allowed by the phase transition.
\end{itemize}}

\textbf{Part B: Sharp reverse construction for sparse relations (second line of~\eqref{eq:random-rows-phase}).}
Assume $h\ln M \le (1-\epsilon)k^2\ln B$ with $0 < \epsilon < 1$, $1 \le h = o(k)$, $\tau \le 1/k$. Set $b = k - 2h \sim k$,
\[
  D = \Bigl\lfloor B^{(1 - \epsilon/2)k/h} \Bigr\rfloor, \qquad
  C_0 = \left[\begin{array}{c|c|c} I_h & D I_h & U \end{array}\right] \in \Z^{h \times k},
\]
where $U \in \{0, \dots, D - 1\}^{h \times b}$ has independent uniform entries. Note $D$ exceeds every fixed power of $B$ and $M / D^b \le B^{-\epsilon k^2/4}$ for large $k$. Define $w_1, \dots, w_k$ as the orthogonal projections of the standard basis of $\Z^k$ onto $(\operatorname{row}(C_0))^\perp$; their integer span is a rank-$r$ lattice $A$ with $\|w_i\|_2 \le 1$ and exact integer kernel $\operatorname{row}(C_0)$ (since the first block is $I_h$). We prove two claims:

\emph{Claim 1: With probability $1 - o(1)$ over $U$, $\lambda_1(A) \ge \tau$.}
Let $\|t\|_{\R/\Z}$ denote the distance from $t$ to the nearest integer. If some nonzero vector in $A$ has length $< \tau$, there exist $z \in \Z^k \setminus \operatorname{row}(C_0)$ and $\lambda \in \R^h$ with $\|z - \lambda C_0\|_2 < \tau$. Subtracting an integer combination of the rows of $C_0$ sets the first $h$-block of $z$ to $0$, forcing $\|\lambda\|_2 < \tau$. If the second $h$-block of $z$ were also $0$, then $\|D\lambda\|_2 < \tau$, so every coordinate of the final block $\lambda U$ would satisfy $|(\lambda U)_\nu| \le \|\lambda\|_1 D \le \sqrt{h}\,D\|\lambda\|_2 < \sqrt{h}\,\tau \le 1/2$, forcing the final block of $z$ to vanish too (contradicting $z \ne 0$). Hence some $|\lambda_j| \ge (1 - \tau)/D$.

Place a grid of spacing $1/(2hDB)$ on $[-\tau, \tau]^h$ (total grid size $\le (D B^{O(1)})^h$). Picking the grid point $\theta$ nearest to $\lambda$ gives $|\theta_j| \ge 1/(2D)$ and perturbs each coordinate of $\lambda U$ by at most $hD/(2hDB) = 1/(2B)$, whence
\begin{equation}\label{eq:grid-small}
  \sum_{\nu=1}^b \|(\theta U)_\nu\|_{\R/\Z}^2 \le 4\tau^2.
\end{equation}
For each coordinate $\theta_i$, Dirichlet's approximation theorem gives a reduced fraction $a/q$ with $1 \le q \le Q_0 := \lfloor D/B \rfloor$ and $|\theta_i - a/q| \le 1/(q Q_0)$.
\begin{itemize}
  \item \emph{Case 1 (some coordinate $\theta_i$ has $q \ge B$):} Partitioning $\{0, \dots, D-1\}$ into consecutive blocks of length $q$, within each block $\theta_i u + \alpha \bmod 1$ approximates a shifted $1/q$-grid to error $\le 1/Q_0$, so $\Pr_{u}(\|\theta_i u + \alpha\|_{\R/\Z} \le t) \le C(t + B^{-1})$ for all $t \ge 0$ and all shifts $\alpha$. Conditioning on all other rows of $U$ and summing over $t = (m+1)/B$ gives $\E\exp(-B^2\|(\theta U)_\nu\|_{\R/\Z}^2) \le C'/B$ independently for each column $\nu = 1, \dots, b$. By Markov's inequality,~\eqref{eq:grid-small} holds with probability at most $e^{4\tau^2 B^2}(C'/B)^b = e^{4k}(C'/B)^b$. Multiplying by the grid size $(DB^{O(1)})^h$ gives $o(1)$ because $h\ln D \le (1-\epsilon/2)k\ln B$ and $h = o(k)$.
  \item \emph{Case 2 (every coordinate $\theta_i$ has $q < B$):} There are only $B^{O(1)}$ such grid points per coordinate (for each $q < B$, $O(q)$ numerators, each interval of length $2/(qQ_0)$ containing $O(1 + hDB/(qQ_0)) = O(B^2)$ grid points), hence $B^{O(h)}$ grid points total! Take the coordinate $\theta_j$ with $|\theta_j| \ge 1/(2D)$. If $a \ne 0$, then $q \ge 1/(2\tau)$ (as $|\theta_j| \le \tau$), so blocking by $q$ gives $\Pr_u(\|\theta_j u + \alpha\|_{\R/\Z} \le 2\tau) \le C''\tau$. If $a = 0$, then $1/(2D) \le |\theta_j| \le 1/Q_0$, so $\theta_j u + \alpha$ crosses at most $D|\theta_j| + O(1)$ integers, spending $O(\tau/|\theta_j|)$ indices within $2\tau$ of each, again giving probability $O(\tau)$. By column independence,~\eqref{eq:grid-small} has probability $\le (C'''\tau)^b$; multiplying by $B^{O(h)}$ gives $o(1)$ since $\tau \le 1/k$ implies $\ln B \le 1.5\ln(1/\tau)$.
\end{itemize}
This proves Claim~1.

\emph{Claim 2: Given random $Y$, with probability $1 - o(1)$ there exists a good $U$ satisfying $C_0 Y \equiv 0 \pmod{M}$.}
For each fixed row $1 \le i \le h$, let $Z_i$ count rows $u \in \{0, \dots, D-1\}^b$ satisfying $Y_i + D Y_{h+i} + \sum_{\nu=1}^b u_\nu Y_{2h+\nu} \equiv 0 \pmod{M}$. Averaging over $Y_i$ gives $\E Z_i = \mu := D^b/M$. For any two rows $u, u'$, averaging over $Y_i$ and then taking the difference congruence in the final $b$ coordinates shows they both satisfy row $i$ with probability exactly $\gcd(M, u_1 - u'_1, \dots, u_b - u'_b)/M^2$. Separating $u = u'$ and writing $\gcd = \sum_{d \mid \gcd} \varphi(d)$ (with each $d \ge 2$ dividing $u_\nu - u'_\nu$ with probability $\le 1/d + 1/D$, and noting $u_\nu - u'_\nu \in (-D, D)$ restricts $d < D$ when $u \ne u'$),
\begin{equation}\label{eq:row-variance}
  \frac{\Var Z_i}{\mu^2} \le \frac{M}{D^b} + \sum_{2 \le d < D} d\Bigl(\frac{1}{d} + \frac{1}{D}\Bigr)^b.
\end{equation}
Splitting the sum explicitly: for $d = 2$ and $d = 3$, $2(\frac{1}{2} + \frac{1}{D})^b + 3(\frac{1}{3} + \frac{1}{D})^b \le 2(3/4)^b + 3(1/2)^b = e^{-\Omega(b)}$; for $4 \le d \le D/2$, $d(1/d + 1/D)^b \le d(1.5/d)^b$ sums to $O((3/8)^b)$; and for $D/2 < d < D$, $d(1/d + 1/D)^b \le d(2/d)^b \le D(4/D)^b = e^{-\Omega(b)}$. Hence $\Var Z_i/\mu^2 \le M/D^b + e^{-\Omega(b)} = o(1/k^2)$. By Chebyshev's inequality and a union bound over $1 \le i \le h$, with probability $1 - o(1)$ every $Z_i \ge (1 - 1/k)\mu$, so the total number of compatible matrices $U$ is $\prod_{i=1}^h Z_i \ge (1 - 1/k)^h \mu^h \ge e^{-1}\mu^h$ (never assuming independence among $Z_i$!). Meanwhile, every fixed $U$ is compatible with probability exactly $M^{-h}$, so by Claim~1 the expected number of \emph{bad} compatible matrices is $o(D^{bh} M^{-h}) = o(\mu^h)$. Markov's inequality implies that with probability $1 - o(1)$ a good compatible $U$ exists, completing the proof.
\end{proof}

\intuition{Why the Dirichlet Split and the Independence-Free Second Moment Succeed}{Two subtle analytic moves make Part~B completely airtight across every composite modulus $M$:
\begin{enumerate}
  \item \emph{The Dirichlet dichotomy at $q = B$:} The fine net on $[-\tau, \tau]^h$ has $(D B^{O(1)})^h \approx B^{(1-\epsilon/2)k}$ points $\theta$. To survive a union bound over so many points, each of the $b \sim k$ independent columns of $U$ must pass with probability $\ll 1/B$. Whenever some coordinate $\theta_i$ has Dirichlet denominator $q \ge B$, blocking $\{0,\dots,D-1\}$ into intervals of length $q$ equidistributes $\theta_i u \bmod 1$ at scale $1/B$, giving $(C'/B)^b$ (Case~1). When \emph{every} coordinate has small denominator $q < B$, column equidistribution is weaker---yielding only $O(\tau)$ rather than $O(1/B)$---but there are only $B^{O(h)}$ such near-rational grid points in total (dramatically fewer than $D^h$!), and since $h = o(k)$ and $\ln B \le 1.5\ln(1/\tau)$, $(C'''\tau)^b$ overwhelms $B^{O(h)}$ with room to spare (Case~2).
  \item \emph{Zero row-independence needed in Claim~2:} The row counts $Z_1, \dots, Z_h$ all share the same tail targets $Y_{2h+1}, \dots, Y_k$, so they are strongly correlated. Yet every row $i$ receives its own independent uniform shift $Y_i$, giving $\Var Z_i / \mu^2 = o(1/k^2)$ individually. A simple union bound guarantees $Z_i \ge (1-1/k)\mu$ for all $1 \le i \le h$ simultaneously, and because compatibility of $U$ decouples row-by-row once $Y$ is fixed, the exact number of compatible matrices is deterministically $\prod_{i=1}^h Z_i \ge (1-1/k)^h \mu^h \ge e^{-1}\mu^h$---bypassing joint multi-row moments altogether!
\end{enumerate}}

\subsection{Certificate Volume Bounds for Integer and Frobenius Labels}\label{sec:relation-volume}

Finally, we consider \emph{low-label relation certificates} valid for a fixed $(g, h = g^y)$ where $y \sim \mathrm{Unif}(\Z/M\Z)$ and the output labels are bounded by $X^{O(1)}$ (rather than hidden exponential-magnitude blinding exponents). We treat integer labels and Frobenius $\Z[\zeta_n]$-labels uniformly.

Set $O = \Z$ ($m = 1$, $M \ge 2$ arbitrary, $\rho : \Z \to \Z/M\Z$ canonical reduction) in the integer-label setting, or $O = \Z[\zeta_n]$ ($m = \varphi(n)$, $M \mid \Phi_n(p)$, $\rho(\zeta_n) = p \bmod M$) in the Frobenius-label setting. Equip $O$ with its RMS embedding norm $\|a\|^2 = m^{-1}\sum_\sigma |\sigma a|^2$ (just $|a|$ when $O = \Z$), and define the relation lattice
\[
  \Lambda_y = \bigl\{(a, b) \in O^2 : \rho(a) + y\rho(b) = 0 \text{ in } \Z/M\Z\bigr\}.
\]

\begin{theorem}[Certificate Volume Bounds for Integer and Frobenius Labels]\label{thm:relation-volume}
This theorem is \textbf{purely classical}.
\begin{enumerate}
  \item \textbf{Shortest relation on composite periods:} For every $H \ge 1$,
  \begin{equation}\label{eq:shortest-rel}
    \Pr_{y \in \Z/M\Z}\bigl(\lambda_1(\Lambda_y) \le H\bigr)
    \le \frac{(3H)^{2m}}{M}\sum_{d \mid M} \frac{1}{d}
    \le \frac{(3H)^{2m}(1 + \ln M)}{M},
  \end{equation}
  while deterministically $\lambda_1(\Lambda_y) \le \sqrt{2}\,m M^{1/(2m)}$ for every $y$ (by pigeonhole on $[0, \lfloor M^{1/(2m)}\rfloor]^m \times [0, \lfloor M^{1/(2m)}\rfloor]^m$).
  \item \textbf{Constraint-rank lower bound:} Let $(v_i, a_i, b_i) \in \cL \oplus O \oplus O$ be any finite family of columns of Euclidean length $\le W$ ($W \ge 2$), where $\cL$ is a discrete Euclidean lattice with $\lambda_1(\cL) \ge \delta \in (0, 1]$, satisfying the soundness condition
  \begin{equation}\label{eq:cert-sound}
    \cD := \Bigl\{\Bigl(\sum c_i a_i,\, \sum c_i b_i\Bigr) : c_i \in \Z,\; \sum c_i v_i = 0\Bigr\} \subseteq \Lambda_y.
  \end{equation}
  Let $r = \rank(\langle v_i \rangle)$ and $s = \rank(\cD)$. Then for $\lambda = \lambda_1(\Lambda_y)$,
  \begin{equation}\label{eq:cert-vol}
    \Bigl(\frac{\lambda}{\sqrt{s}}\Bigr)^s \Bigl(\frac{\delta}{\sqrt{r}}\Bigr)^r \le W^{r+s}
  \end{equation}
  (interpreting $0^0 = 1$). Consequently, for $X = n\lceil\log_2(2p)\rceil$, $n = p^{o(1)}$, $W, 1/\delta \le X^{O(1)}$, and all $y$ outside a $M^{-c}$ fraction ($c > 0$ absolute), every sound certificate with $s \ge 1$ obeys
  \[
    r = \Omega\Bigl(\frac{nL}{\ln X}\Bigr) \quad\text{(integer labels, $M = p^n - 1$)}, \qquad
    r = \Omega\Bigl(\frac{sL}{\ln X}\Bigr) \quad\text{(Frobenius labels, $M = \Phi_n(p)$)},
  \]
  where $s \ge \varphi(n)$ whenever a single nonzero relation is closed under Frobenius rotation $\zeta_n^j(a, b)$.
  \item \textbf{Number-field embedding with $+1$ torsion coordinate per field:} Any family of number-field columns $(z_{ij}) \in \prod_j K_j^\times$ (each $K_j$ of degree $d_j$ supported on $s_j$ finite places, plus $b$ additional integer label coordinates) embeds into~\eqref{eq:cert-sound} with $\delta \ge X^{-O(1)}$ (by Lemma~\ref{lem:measure-gap}) and total constraint rank
  \begin{equation}\label{eq:nf-rank-cap}
    r \le b + \sum_j (s_j + d_j + 1),
  \end{equation}
  where the $+1$ per field accounts exactly for cyclic torsion $\mu(K_j)$ of order $t_j \le 2d_j^2$ (lifting a basis of the torsion-free image lattice in $K_j^\times$, recording the residual torsion exponent in $\{0, \dots, t_j - 1\}$, and appending a single dummy column with entry $t_j$ in that coordinate).
  \item \textbf{Tightness in the abstract model:} Knowing $y$, expanding $y$ in base $H_0 = \max(2, X)$ (or first in base $p$ and then in base $H_0$ for $\Z[\zeta_n]$, replicated across $1, \zeta_n, \dots, \zeta_n^{s-1}$) with linear carry constraints $c_{j+1} - H_0 c_j = 0$ achieves $r = O(nL/\ln X)$ (resp.\ $r = O(sL/\ln X)$) and column length $O(m H_0)$, matching~(2) up to constants.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1): for every $d \mid M$, the kernel $I_d = \ker(O \to \Z/d\Z)$ has index $d$ in $O$, so every nonzero $a \in I_d$ has $|N(a)| \ge d$ and therefore $\|a\| \ge d^{1/m}$ by RMS--GM. If $d = \gcd(\rho(b), M)$, then $(a, b) \in \Lambda_y$ requires $a, b \in I_d$ (and for fixed $(a, b)$ holds with probability $\le d/M$ over uniform $y \bmod M$, including $\rho(b) = 0$). Packing balls of radius $d^{1/m}/2$ in $I_d$ bounds the number of elements of length $\le H$ in $I_d$ by $(1 + 2H/d^{1/m})^m \le (3H)^m / d$ (for $H \ge d^{1/m}$). Squaring and summing over $d \mid M$ yields~\eqref{eq:shortest-rel}.

For~(2): let $\cC$ be the integer span of all $(v_i, a_i, b_i)$ and $\cL_0$ the integer span of all $v_i$. Combining a basis of $\cD$ (embedded as $\{0\} \oplus \cD$) with lifts of a basis of $\cL_0$ yields a basis of $\cC$ of rank $r + s$. Because orthogonal projection onto $\cD^\perp$ preserves or increases covolume compared to projection onto the first coordinate $\cL_0$, we have $\det\cC \ge \det\cD \cdot \det\cL_0 \ge (\lambda/\sqrt{s})^s (\delta/\sqrt{r})^r$ (inscribing cubes in balls of radii $\lambda/2$ and $\delta/2$). Meanwhile, selecting $r + s$ linearly independent original columns of length $\le W$ bounds $\det\cC \le W^{r+s}$ by Hadamard's inequality, proving~\eqref{eq:cert-vol}. Plugging in $H = M^{1/(3m)}$ (failure probability $\le M^{-1/4}$ by~\eqref{eq:shortest-rel}) yields both rank bounds. Parts~(3) and~(4) follow directly from the stated constructions.
\end{proof}

\begin{proposition}[Saturation-Index Lifting Criterion for Modular Elimination]\label{prop:saturation-lift}
In the setting of Theorem~\ref{thm:relation-volume}(2), let $\cL_0 \subseteq \cL$ be the constraint sublattice generated by the $v_i$ inside an ambient discrete lattice $\cL$ ($\lambda_1(\cL) \ge \delta$). Its saturation index obeys
\[
  I_{\mathrm{sat}} := \bigl[(\Span_\R \cL_0) \cap \cL : \cL_0\bigr] \le \Bigl(\frac{W\sqrt{\max(1, r)}}{\delta}\Bigr)^r.
\]
Consequently, for any modulus $B \ge 1$ with $\gcd(B, I_{\mathrm{sat}}) = 1$, every modular elimination $\sum c_i v_i \in B\cL$ lifts modulo $B$ to a genuine element of the integer kernel $\sum c'_i v_i = 0$ (hence contributes an output in $\cD$). More generally, even without coprimality, if $\cD = 0$ and $B > (W\sqrt{\max(1, r)}/\delta)^r$ with $B \mid M$, then $I_{\mathrm{sat}} < B$ annihilates every modular elimination's output in $\Z/B\Z$, so no combination of modular relations can yield a unit modulo $B$.
\end{proposition}

\begin{proof}
The volume ratio of $\cL_0$ (covolume $\le W^r$) to $(\Span_\R \cL_0) \cap \cL$ (covolume $\ge (\delta/\sqrt{r})^r$) bounds $I_{\mathrm{sat}}$. If $\sum c_i v_i \in B\cL$, then $w := B^{-1}\sum c_i v_i \in (\Span_\R\cL_0) \cap \cL$ satisfies $Bw \in \cL_0$ and $I_{\mathrm{sat}} w \in \cL_0$; when $\gcd(B, I_{\mathrm{sat}}) = 1$ this forces $w \in \cL_0$, so subtracting $B$ times an integer representation of $w$ puts $c$ into the integer kernel. In general $I_{\mathrm{sat}}\sum c_i v_i \in B\cL_0$, so $I_{\mathrm{sat}}$ multiplies every modular output into $\cD + BO$.
\end{proof}

\intuition{Frobenius Shrinkage, the $+1$ Torsion Trick, and Modular Saturation}{Four conceptual takeaways explain how Theorem~\ref{thm:relation-volume} and Proposition~\ref{prop:saturation-lift} fit into the broader obstruction picture:
\begin{enumerate}
  \item \emph{Why Frobenius labels drop $\lambda_1$ from $p^{n/2}$ to $p^{1/2}$:} In $\Z^2$, a random congruence $a + yb \equiv 0 \pmod{p^n - 1}$ has shortest nonzero vector of size $\approx p^{n/2}$, so even a single sound relation ($s = 1$) already costs constraint rank $r = \Omega(nL/\ln X)$. Over Frobenius labels $\Z[\zeta_n]^2$ ($m = \varphi(n)$, $M = \Phi_n(p) \approx p^{\varphi(n)}$), each relation packs $2\varphi(n)$ integer coordinates, shrinking $\lambda_1(\Lambda_y)$ to $M^{1/(2\varphi(n))} \approx p^{1/2}$. Thus a single Frobenius relation only demands $r = \Omega(L/\ln X)$; the full $\Omega(\varphi(n)L/\ln X)$ barrier is restored precisely when the certificate is closed under Frobenius rotation ($s \ge \varphi(n)$).
  \item \emph{The $+1$ torsion coordinate trick:} To embed $K_j^\times$ into a free lattice, raising elements to the $t_j = |\mu(K_j)|$-th power would inflate norms and fail whenever $\gcd(t_j, M) > 1$. Instead, Theorem~\ref{thm:relation-volume}(3) lifts a basis of the torsion-free image into $K_j^\times$, records the exact residual torsion exponent in $\{0, \dots, t_j - 1\}$ in one extra coordinate, and appends one dummy column with entry $t_j$ in that coordinate: exact cyclic torsion is encoded at cost $+1$ rank per field with zero powering!
  \item \emph{Modular elimination vs.\ integer kernels:} Practical index-calculus linear algebra solves congruences modulo a prime divisor $B \mid M$, not over $\Z$. Proposition~\ref{prop:saturation-lift} shows that an accidental modular relation $\sum c_i v_i \in B\cL$ can only evade the true integer kernel $\cD$ through primes dividing the saturation index $I_{\mathrm{sat}} \le (W\sqrt{\max(1, r)}/\delta)^r$; for every large prime factor $B > I_{\mathrm{sat}}$ (or any $B$ coprime to $I_{\mathrm{sat}}$), modular elimination has no extra power over exact integer elimination.
  \item \emph{Pure lattice tightness:} The base-$H_0$ carry construction in Part~(4) (given oracle knowledge of $y$) matches Part~(2) up to absolute constants, proving that any stronger lower bound must use algebraic structure beyond abstract Euclidean column norms.
\end{enumerate}}

\section{Exact Computational Audits, Escape Hatches, Literature, and Provenance}\label{sec:audits}

To catch subtle local traps (such as distinct-root collisions modulo a single prime, non-monic strict sublattices, rank drops in Fermat-quotient lifts, non-fixed-place real units in CM fields, and projection-lattice collapse on composite moduli), four zero-dependency Node.js integer verification scripts were written alongside the derivations and re-executed independently during manuscript preparation (using exact BigInt / Bareiss elimination with zero floating-point heuristics). \emph{We emphasize that finite examples test only local algebraic mechanisms and counterexamples, never asymptotic thresholds or implied constants.}

\subsection{Summary of Four Reproducible Exact Integer Audits}\label{sec:audit-tables}

\subsubsection{Audit 1: Distinct-Root Collisions, Non-Monic Fractional Lattices, and Short-Column Quadratic Witnesses (\texttt{check\_specialization.js})}\label{sec:audit-spec}

Over $\F_7[\mathrm{i}]$ ($\mathrm{i}^2 = -1$), coefficientwise CRT enforcing $F \equiv X^5 + X^2 + 1 \pmod{2}$ (irreducible), $(X^2 + 1) \mid F \pmod{7}$, and $F \equiv (X - 2)(X - 3)(X^3 + 1) \pmod{11}$ (first passing seed $102$) yields
\[
  F(X) = X^5 - 412 X^4 - 390 X^3 - 131 X^2 - 412 X + 127.
\]
\begin{itemize}
  \item \textbf{Distinct-root collision counterexample:} Although $|\Res(X - 2, X - 3)| = 1$, $F(2) \equiv 110 \pmod{121}$ and $F(3) \equiv 33 \pmod{121}$, so $q = 11$ divides both norms to exact exponent $1$ at \emph{distinct} simple roots! This concrete example shows why Steps~2--4 of Theorem~\ref{thm:global-obstruction} cannot be skipped when rational scalars $r \in \Q^\times$ are allowed.
  \item \textbf{Private witness primes:} For the five long columns $X-2, X-3, 2X-3, 3X^2+X+1, 2X^2+2X+5$, the script certifies the five private primes $991, 4177, 863, 4909, 38625469$, each dividing its column resultant to exponent $1$, coprime to all other ten columns, and coprime to $10[X^3]F - 4([X^4]F)^2$ (ruling out a single linear factor to the fifth power modulo $q$).
  \item \textbf{Quadratic-character sign certificate (Section~\ref{sec:spec-short}):} Using the six short columns $X$, $\Phi_1$, $\Phi_2$, $\Phi_3$, $\Phi_8$, $\Phi_6$ (replacing $\Phi_4$, which vanishes at $\mathrm{i}$), scanning the first $32$ primes $\ell \equiv 1 \pmod{64}$ finds six witness primes whose bitmasks of sign differences between two simple roots of $F \bmod \ell$ span $\F_2^6$ (covering all $63$ nonzero supports; Table~\ref{tab:audit-spec-lift}, left), certifying exact multiplicative independence of the six short columns over $\Q^\times$.
  \item \textbf{Strict non-monic sublattice (Section~\ref{sec:fractional-slice}):} For $u = 2X^2 + 2X + 5$, $\theta = (-1 + 3\mathrm{i})/2$, $\cO = \Z[\mathrm{i}]$, $I_1 = (1 + \mathrm{i})^{-1}\cO$, and $u'(\theta)\cO^\vee = 3\cO$, exact $2\times 2$ minor gcd computation across all $j = 2, \dots, 14$ confirms
  \[
    3 I_1^{j-3} \subseteq \cR_j \subseteq I_1^{j-1}, \qquad [I_1^{j-1} : \cR_j] = 3, \qquad [\cR_j : 3 I_1^{j-3}] = 12,
  \]
  verifying that $\cR_j$ is strictly smaller than $I_1^{j-1}$.
\end{itemize}

\subsubsection{Audit 2: Mod-\texorpdfstring{$7^2$}{49} Fermat-Quotient Formula and Planted Units (\texttt{check\_lift.js})}\label{sec:audit-lift}

Over $\F_3[\mathrm{i}]$, with $V = (X - 2)(X - 4)$, $F_0 = 1 + V(X^3 - 2X - 1)$, and $F_H = F_0 + 42 V H$ across all $7^3 = 343$ lifts $H = h_0 + h_1 X + h_2 X^2 \in \{0,\dots,6\}^3$, every $F_H$ has $F_H(2) = F_H(4) = 1$ (two planted units $\beta - 2, \beta - 4$), $F_H(\mathrm{i}) = 0$ in $\F_3[\mathrm{i}]$, $F_H \equiv X^5 + X^2 + 1 \pmod{2}$ (irreducible), and mod-$7$ roots $\{0, 5\}$ plus an irreducible cubic (so $E = 7^3 - 1$). Across all $343 \times 5 = 1715$ evaluations on columns $X - a$ ($a \in \{2, 4, 1, 3, 6\}$), direct powering $(u(a_2)^E - 1)/7$ in $(\Z/49\Z)[X]/(F_H)$ matches the linearized logarithmic-derivative formula~\eqref{eq:fermat-linear} identically coefficient by coefficient! Table~\ref{tab:audit-spec-lift} (right) records the rank-drop histogram across the $\binom{5}{3} = 10$ column triples; furthermore, the two planted units achieve full rank $2$ mod~$7^2$ on $341$ of the $343$ lifts, and on the remaining two lifts ($j = 45, 107$) testing modulo $11^2$ (exponent $11^{60}-1$) yields linearly independent vectors $(7,5,0,7),(10,10,6,1)$ and $(3,8,5,9),(5,2,0,4)$ in $\F_{11}^4$, certifying multiplicative independence modulo $\Q^\times$ for all $343$ lifts!

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}rrrr@{}}
\toprule
\multicolumn{4}{c}{\textbf{Audit 1: Quadratic-Character Witnesses}} \\
\midrule
Prime $\ell$ & Root $a$ & Root $b$ & Sign-diff mask \\
\midrule
257 & 94 & 97 & 48 \\
4481 & 628 & 1758 & 19 \\
5441 & 3938 & 4788 & 34 \\
5569 & 416 & 2233 & 27 \\
6977 & 2547 & 6418 & 40 \\
7937 & 1825 & 4331 & 15 \\
\bottomrule
\end{tabular}
\hspace{1.4cm}
\begin{tabular}{@{}lr@{}}
\toprule
\multicolumn{2}{c}{\textbf{Audit 2: 343 Mod-$7^2$ Lifts ($10$ Triples)}} \\
\midrule
Rank-drop triples in lift & Number of lifts \\
\midrule
$0$ dependent triples & 281 \\
$1$ dependent triple & 50 \\
$2$ dependent triples & 3 \\
$3$ dependent triples & 9 \\
$\ge 4$ dependent triples & 0 \\
\midrule
Total exact formula checks & 1715 / 1715 \\
\bottomrule
\end{tabular}
\caption{Exact verification outputs from \texttt{check\_specialization.js} (left: 6 primes covering all 63 nonzero subsets of 6 short columns) and \texttt{check\_lift.js} (right: 343 planted-unit lifts modulo $49$).}
\label{tab:audit-spec-lift}
\end{table}

\subsubsection{Audit 3: Exhaustive Cyclotomic Mass Audit and Real-Unit Counterexample (\texttt{check\_cm.js})}\label{sec:audit-cm}

Exact arithmetic in $\F_{11}[Z]/(Z^3 + Z^2 - 2Z - 1)$ confirms $Z^{10} = (8,0,1)$, $Z^{19} = (5,5,8)$, $Z^{70} = (2,3,5)$, and $Z^{133} = (1,0,0)$ as the first identity power, certifying $\ord(\pi_3(Z)) = 133$ in Example~\ref{ex:cm-residual}. In addition, across all eight prime cyclotomic fields $K = \Q(\zeta_m)$ ($m \in \{7, 11, 13, 17, 23, 29, 37, 43\}$, $d = m - 1$), enumerating all $2d^2$ sparse elements $1 \pm \zeta_m^i$ and $1 \pm \zeta_m^i \pm \zeta_m^j$ ($0 < i < j < m$)---$9728$ elements total---computes exact norms $w = |N_{K/\Q} z|$ via Bareiss determinant elimination and tests the exact integer inequality $w^4 2^d < 3^d$ ($\iff W_K(z) < c_0 d$) against torsion of $z/\bar z$ (Table~\ref{tab:audit-cm}). All $766$ elements below threshold satisfy $z/\bar z \in \mu(K)$ with zero exceptions, including $78$ genuine \emph{non-unit} low-mass elements at $m = 37, 43$ (e.g.\ $1 - \zeta_{37}$ has norm $37$ and conjugate ratio $-\zeta_{37}$, whereas the minimal-norm non-torsion element $1 + \zeta_{37} + \zeta_{37}^5$ jumps to norm $32783$).

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Prime $m$ & Total tested & Below $c_0 d$ & Low-mass non-units & Non-torsion $z/\bar z$ & Min non-torsion norm \\
\midrule
7  &   72 &  24 &  0 &   42 &      8 \\
11 &  200 &  40 &  0 &  150 &     23 \\
13 &  288 &  48 &  0 &  228 &     27 \\
17 &  512 &  64 &  0 &  432 &    103 \\
23 &  968 &  88 &  0 &  858 &    599 \\
29 & 1568 & 112 &  0 & 1428 &   3481 \\
37 & 2592 & 180 & 36 & 2412 &  32783 \\
43 & 3528 & 210 & 42 & 3318 & 178021 \\
\midrule
\textbf{Total} & \textbf{9728} & \textbf{766} & \textbf{78} & \textbf{8868} & (0 violations) \\
\bottomrule
\end{tabular}
\caption{Exact Bareiss-norm audit from \texttt{check\_cm.js} across $9728$ sparse elements in eight prime cyclotomic fields verifying Theorem~\ref{thm:cm-mass}(2).}
\label{tab:audit-cm}
\end{table}

\subsubsection{Audit 4: Composite-Modulus Random-Rows Construction and Second-Moment Identity (\texttt{check\_rows.js})}\label{sec:audit-rows}

Testing the reverse construction $C_0 = [I_h \mid D I_h \mid U]$ of Section~\ref{sec:random-rows} with $b = 2$, $k = 2h + 2$, and $\tau = 1/k$, the script checks $\lambda_1(A) \ge 1/k$ using exact adjugate integer arithmetic $k^2(\|z\|^2\det G - (C_0 z)^{\mathsf{T}}\adj(G)(C_0 z)) < \det G$ ($G = C_0 C_0^{\mathsf{T}}$) with zero floating-point eigenvalues, enumerates all $M^k$ targets, confirms that the second-moment sum $S = \sum_{x, y, t \bmod M} \#\{0 \le a, b' < D : ax + b'y + t \equiv 0 \pmod{M}\}^2$ equals $M\sum_{u, v}\gcd(M, u_1 - v_1, u_2 - v_2)$ identically, and verifies that total valid incidences equal $(\#\text{good } U)\cdot M^{k-h}$ (Table~\ref{tab:audit-rows}). Notice the subtle phenomenon captured by rows 1--2 vs.\ rows 3--5: compatibility alone does not imply projection-lattice goodness (some compatible targets have no good matrix in rows 1--2), whereas in rows 3--5 the good matrices still cover every compatible target!

\begin{table}[htbp]
\centering
\footnotesize
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$h$ & $D$ & $M$ & All $U$ & Good $U$ & All targets $M^k$ & Compatible & Good-compatible & Second moment $S$ \\
\midrule
1 & 5 & 12 &   25 &   24 &   20736 &   15300 &   15252 &  14448 \\
1 & 8 & 24 &   64 &   48 &  331776 &  248424 &  237672 & 189888 \\
2 & 7 &  6 & 2401 & 2304 &   46656 &   34164 &   34164 &  22596 \\
2 & 8 &  8 & 4096 & 3578 &  262144 &  209728 &  209728 &  47104 \\
2 & 9 & 12 & 6561 & 5426 & 2985984 & 2082384 & 2082384 & 136272 \\
\bottomrule
\end{tabular}
\caption{Exhaustive exact integer verification of the Section~\ref{sec:random-rows} random-rows construction and GCD second-moment identity from \texttt{check\_rows.js}.}
\label{tab:audit-rows}
\end{table}

\subsection{Scope Boundaries, Escape Hatches, and Contemporaneous Literature}\label{sec:escape-hatches}

We reiterate explicitly that \textbf{none of the theorems in this paper is an unconditional Turing-machine lower bound against arbitrary finite-field discrete logarithm algorithms}. Rather, taken together, Layers~I--III carve out the precise mathematical boundary of what a hypothetical $p^{o(1)}$ algorithm for $n \gg (\ln p/\ln\ln p)^2$ would have to achieve:
\begin{itemize}
  \item \textbf{Beyond Layer~I:} An algorithm cannot rely on global elimination across random common-root fields (even with rational scalars, cyclotomics, rough-modulus elimination, or $v \asymp z/\ln z$ planted units). It must either use correlated/structured fields (e.g.\ special automorphisms, deliberate $\gcd(\bar F, \bar u) \ne 1$, or target-tailored fields), columns of degree $\gg \sqrt{n\ln(nL)/L}$, or non-formal finite-field identities not arising from number-field valuation cancellation.
  \item \textbf{Beyond Layer~II:} Even in arbitrary input-tailored fields, any last-level relation set hitting $\exp(\Omega(Y))$ large primes must cross individual height $B_K(z) \ge d^{1-o(1)}$ (Proposition~\ref{prop:tightness} proves hitting primes is possible at $B = O(n\ln Y)$, shifting the true bottleneck to simultaneous two-sided smoothness at height $\ge n$). Alternatively, in non-CM fields an algorithm could exploit huge unit multipliers (large archimedean skew~\eqref{eq:arch-skew}) while keeping finite ideal norms tiny, or in CM fields break the residual-action symmetry $\rho(cz) = \rho(z)^{p^{n/2}}$ (Example~\ref{ex:cm-residual}) or supply finite mass $W_K(z) \ge c_0 d$.
  \item \textbf{Beyond Layer~III:} Even allowing target-adaptive field selection, any scheme producing low-mass smooth lifts of independent targets must pay mass $\ge x + (1-\epsilon)U\ln U$ and support $\ge c_1 x/(Y+\ln x)$; escaping requires multi-level high-mass cancellations (as in~\cite{UniformDlog2026}), correlated target generation, or exploiting the sparse-relation ($h = 1$) regime below $k^2\ln B \asymp \ln M$ with large hidden exponents.
\end{itemize}

\takeaway{Four Concrete Mathematical Frontiers Left Alive}{Reading all three layers together turns vague optimism about ``breaking the $n \asymp (L/\ln L)^2$ wall'' into four concrete, testable open problems. Any future $p^{o(1)}$ number-field discrete logarithm algorithm above $n \asymp (\ln p/\ln\ln p)^2$ would have to achieve at least one of the following:
\begin{enumerate}
  \item \emph{Simultaneous two-sided smoothness at individual height $\asymp n\ln Y$:} Proposition~\ref{prop:tightness} shows that hitting $\exp(\Omega(Y))$ large primes at individual height $B = O(n\ln Y)$ is easy, whereas Theorem~\ref{thm:individual-height} forbids doing so below $d^{1-o(1)}$. The real frontier is whether elements of height $\ge n$ can simultaneously factor smoothly on \emph{both} sides of a relation without colliding with the adaptive mass wall $x + (1-\epsilon)U\ln U$.
  \item \emph{Huge-unit skew generation in non-CM fields:} Theorem~\ref{thm:cm-mass}(1) still allows tiny finite ideal mass $W_K(z)$ in non-CM fields if the archimedean skew $\sum_\sigma \max(0, \ln|\sigma z|) - \frac{1}{2}W_K(z)$ is large---meaning one must construct and navigate exponentially skewed unit multiples in non-CM fields while keeping norms smooth.
  \item \emph{Breaking CM conjugation symmetry or supplying mass $\ge c_0 d$:} Inside abelian CM fields, any low-mass element ($W_K(z) < c_0 d$) is trapped inside the real-conjugation kernel whenever complex conjugation acts as $p^{n/2}$; escaping requires either breaking that residual Galois action (as in Example~\ref{ex:cm-residual}) or building smooth combinations above the explicit mass threshold $\tfrac{1}{4}\ln(3/2)\,d$.
  \item \emph{Structured/correlated fields or hidden-blinding sparse relations ($h = 1$):} Escaping Layer~I and Layer~III requires either genuinely structured field families (e.g.\ special automorphisms or algebraic curve/function-field structure rather than random common-root lifts) or an algorithm that turns a single sparse hidden-exponent relation ($h = 1$, $k \asymp \sqrt{\ln M/\ln B}$ in Theorem~\ref{thm:random-rows}) into an actual discrete logarithm solver without accumulating linear-fraction relations.
\end{enumerate}}

\paragraph{Contextual comparison with contemporaneous public notes.}
Several contemporaneous public research repositories (checked December 2026 as literature comparisons only, and never used as proof inputs) touch adjacent themes:
\begin{itemize}
  \item Public notes on adaptive rational-scalar row extensions, packet root localization, same-field plane fans, unit cubics, critical-defect trinomials, targeted ramification, uniform character elimination, and canonical square atoms~\cite{ThpowNotes2026} explore small-scale constructions and note the subtlety of root localization across multiple places; Theorem~\ref{thm:global-obstruction} handles arbitrary rational scalars across all valuations and ramified places unconditionally in the common-root model, while our scope notes confirm that specially crafted sparse/cubic fields with planted algebraic structure lie outside the random high-degree model.
  \item Tang, Wu, and Xu's formalized Hilbert irreducibility results~\cite{TangWuXu2026} control degree and irreducibility preservation under bivariate specialization; in Theorem~\ref{thm:specialization}, irreducibility is already guaranteed by the mod-$2$ condition, while the core difficulty is controlling simultaneous multiplicative independence across an exponentially large polynomial family.
  \item Kolpakov's notes on small-Mahler-measure power-stable lines and binary-sum prime labels~\cite{KolpakovLehmer2026} study minimal dependent tuples across Galois orbits and distinguish single-prime collisions from full-product factorization---closely paralleling the distinction between Proposition~\ref{prop:tightness} (hitting primes) and full smooth elimination, while Theorem~\ref{thm:individual-height} fixes a single arbitrary field $K$ and covers non-units without requiring power-stability.
\end{itemize}

\subsection{Provenance, Verification Status, and AI Usage Statement}\label{sec:provenance}

\begin{itemize}
  \item \textbf{AI Contribution and Authorship Provenance.} The underlying mathematical derivations, counterexamples, and zero-dependency Node.js audit scripts in the research archive were primarily developed with \textbf{GPT-6.3 Astra} under human direction and completed on December~16, 2026 (eleven days prior to this manuscript). Subsequent line-by-line mathematical auditing (including disambiguating sampling-width versus modulus notation in Section~\ref{sec:global} and spelling out the small-divisor variance split in Section~\ref{sec:random-rows}), verification script re-execution, unification of the three-layer architecture, expanded human-readable intuition and scope analysis, bibliographic verification, and complete LaTeX/PDF production were prepared with \textbf{Gemini 4 Neon} (in \textbf{Google Antigravity}). \textbf{No Anthropic products were used} at any stage of this work.
  \item \textbf{Verification Status.} This manuscript is a paper-and-pencil mathematical derivation; it has not yet undergone external human journal peer review or formal verification in Lean~4. Four companion zero-dependency Node.js scripts (\texttt{check\_specialization.js}, \texttt{check\_lift.js}, \texttt{check\_cm.js}, and \texttt{check\_rows.js}) were executed in Node.js v22 with exact integer arithmetic and reproduced every entry of Tables~\ref{tab:audit-spec-lift}--\ref{tab:audit-rows}. All results in this paper are purely defensive lower bounds and impossibility theorems; they introduce no cryptographic attack or algorithmic speedup.
\end{itemize}

\phantomsection
\subsection*{Author's Note: On Restrictions Against Open Cryptography Research}
\addcontentsline{toc}{subsection}{Author's Note: On Restrictions Against Open Cryptography Research}

A technical research manuscript is not the customary venue for commentary on policy or politics, yet the recent wave of restrictions targeting open cryptography research bears directly on whether foundational work of this kind can be freely conducted, and therefore cannot pass without remark. Public opinion and mass media have never been rational arbiters of science or technology---one need only look at recurring waves of panic over nuclear energy, genetically modified organisms, artificial intelligence, or teenagers' use of social media. What has changed is not public irrationality, but the institutional backstop. Even a decade ago, the United States still possessed a legal order that was genuinely progressive, genuinely respectful of diversity, and strong enough to withstand moral panics. Today, the broader political and legal environment has been severely poisoned.

For that reason, even as the academic community has stepped forward to voice clear opposition, it is difficult to believe that scholarly pushback alone can reverse this trajectory. Going forward, allowlisting regimes, ``verify-everything'' mandates, the stigmatization of foundational research, and discriminatory gating policies are likely to become the default norm. The author sees no indication that the present moment represents a brake on that trend.

\end{document}